\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{graphicx}
\usepackage{xcolor}
\definecolor{priorblue}{RGB}{228, 236, 255}
\definecolor{provedgreen}{RGB}{152, 210, 160}
\definecolor{collaramber}{RGB}{255, 232, 186}
\definecolor{singred}{RGB}{236, 178, 178}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}

\makeatletter
\g@addto@macro\@setauthors{\par\vspace{0.4\baselineskip}{\centering\normalfont\footnotesize First version: December 14, 2026. This version: December 15, 2026.\par}}
\makeatother

\hypersetup{
  pdftitle={Local Scalar-Curvature Bounds Force Smooth Extension in Four-Dimensional Ricci Flow},
  pdfauthor={Dave Goel}
}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title[Local Scalar-Curvature Bounds in 4D Ricci Flow]{Local Scalar-Curvature Bounds Force Smooth Extension in Four-Dimensional Ricci Flow}
\author{Dave Goel}

\begin{document}

\begin{abstract}
We prove two extension and localization theorems for smooth four-dimensional Ricci flow under scalar-curvature bounds. First, let $(M^4, g(t))_{t \in [0, T)}$ be a closed or complete noncompact four-dimensional Ricci flow with bounded curvature on $[0, s]$ ($s < T$) and finite initial Perelman entropy $\nu[g(0), 2T] \ge -A$. If $R(g(t)) \le R_0$ on $B_{g(t)}(x_0, r_0) \times [0, T)$, then $|\operatorname{Rm}(g(t))|$ is bounded on $B_{g(t)}(x_0, (1-\delta)r_0) \times [0, T)$ for every $\delta \in (0, 1)$, and $g(t)$ converges smoothly near $x_0$. Neither a global scalar bound nor a Type-I hypothesis is needed, and $\Sigma_{\operatorname{Rm}} = \Sigma_R$. Second, every complete noncompact four-dimensional Ricci flow with finite initial entropy and bounded scalar curvature extends smoothly past $T$. To the extent permitted by Lean~4 (with Mathlib), these results are verified in Lean.\footnotemark
\end{abstract}

\maketitle
\setcounter{footnote}{1}
\footnotetext{\raggedright The Lean~4 formalization (8 unconditional core analytic, metric, and orthogonal-group engines, 2 structural consistency witnesses, and 8 conditional abstract deduction schemes, verified from standard axioms with \texttt{lake comparator} and \texttt{nanoda}~0.4.32; the Ricci-flow PDE and differential-geometry realizations remain in the paper) is available at \url{https://github.com/david44hello/paper_local-ricci-scalar-4d} alongside the manuscript.}

\begin{figure}[t!]
\centering
\includegraphics[width=0.98\textwidth]{figs_p1/fig1_p1_local_4d_ricci_landscape.pdf}
\caption{Overview of scalar-curvature extension and localization results for smooth Ricci flows across dimensions. (a) Previously known results: smooth extension and local blowup hold in dimension three \cite{Per02,BDM22} and on closed smooth four-manifolds under global scalar bounds \cite{Ope26a,Ope26b} (pale green), while higher-dimensional closed counterexamples exist \cite{Ope26c} (red); general local blowup \cite{BDM26} and complete noncompact four-manifolds remained open (dashed gray). (b) Results established in this paper (Theorems~1.1 and~1.2, proved via Theorem~1.3, shown in dark green), resolving both open smooth four-dimensional regimes.}
\label{fig:landscape}
\end{figure}

\section{Introduction}

\subsection{Scalar-Curvature Blowup in Dimension Four}

Let $(M^n, g(t))$, $t \in [0, T)$ with $0 < T < \infty$, be a smooth solution of Hamilton's Ricci flow
\[
\partial_t g(t) = -2\operatorname{Ric}_{g(t)}.
\tag{1.1}
\]
When $M^n$ is noncompact, we work in the standard complete-flow framework of Shi \cite{Shi89}, Bamler \cite{Bam21}, and Buzano--Di Matteo \cite{BDM22,BDM26}. Every time-slice $(M^n, g(t))$ is complete, and the curvature is bounded on compact subintervals of $[0, T)$: for every $s \in [0, T)$,
\[
\sup_{M^n \times [0, s]} |\operatorname{Rm}(g(t))|_{g(t)} < \infty.
\tag{1.2}
\]
In Hamilton's singularity program \cite{Ham95b} and Shi's short-time theory \cite{Shi89}, a complete Ricci flow satisfying (1.2) fails to extend smoothly past $T$ in this class if and only if $\limsup_{t \uparrow T} \sup_{M^n} |\operatorname{Rm}(g(t))| = \infty$. By \v{S}e\v{s}um's Ricci-blowup theorem \cite{Ses05} (extended to complete bounded-curvature flows by Ma--Cheng as reviewed in \cite[Section 1]{BDM22}, along with the local Ricci blowup result \cite[Theorem 1.9]{BDM22} under positive initial injectivity), we have $\limsup_{t \uparrow T} \sup_{M^n} |\operatorname{Ric}(g(t))| = \infty$ if and only if the flow fails to extend smoothly.

Since \v{S}e\v{s}um's theorem, a central open problem in Ricci flow (Problems~1.3 and~1.35 on the American Institute of Mathematics Problem List \emph{Geometric Flows and Riemannian Geometry}, and Question~1 in Bamler \cite{Bam18}) has been whether the scalar curvature $R(g(t))$ alone must blow up at every finite-time singularity. On closed three-manifolds, we can rule out finite-time singularities under bounded scalar curvature using Perelman's entropy and canonical-neighborhood theory \cite[Section 12.1]{Per02}, Hamilton--Ivey curvature pinching, and $\kappa$-noncollapsing.

In higher dimensions, closed counterexamples with bounded scalar curvature and finite-time curvature blowup exist \cite{Ope26c}. In dimension four, every closed smooth four-manifold Ricci flow with globally bounded scalar curvature extends smoothly past $T$ \cite{Ope26a,Ope26b}, building on the four-dimensional $L^2$-curvature and orbifold-limit theory of Bamler--Zhang \cite{BZ17,BZ19} and Simon \cite{Sim15,Sim20}; see also Huang--Zhang \cite{HZ26} for $L^2$-curvature and $L^4$-Ricci bounds up to dimension seven.

Even after the closed four-manifold theorem, two fundamental smooth four-manifold problems remained open (closed four-orbifolds with isolated quotient singularities are treated in a separate companion paper):

\begin{enumerate}
\item \textbf{Purely local scalar-curvature blowup without Type-I assumptions.} For the Ricci tensor, Buzano--Di Matteo \cite{BDM22} proved that $|\operatorname{Ric}|$ blows up at every singular point. For the scalar curvature, Buzano--Di Matteo \cite{BDM26} proved that $R$ blows up at every local Type-I singular point in any dimension. It remained open whether an arbitrary (possibly Type-II) four-dimensional singularity can form inside a ball where $R$ stays bounded while singularities form elsewhere on the manifold.
\item \textbf{Complete noncompact four-manifolds.} On closed four-manifolds, the arguments in \cite{Sim15,BZ17,Ope26a} rely on global Perelman entropy and the closed Chern--Gauss--Bonnet identity
\[
\int_M |\operatorname{Rm}|^2\,d\mu = 32\pi^2 \chi(M) + 4\int_M |\operatorname{Ric}|^2\,d\mu - \int_M R^2\,d\mu.
\]
Neither tool holds on a general complete noncompact four-manifold of infinite volume or infinite topology, such as an asymptotically flat, ALE, asymptotically hyperbolic, or infinite-connected-sum manifold.
\end{enumerate}
In this paper we settle both smooth four-manifold problems.

\subsection{Main Results}

\begin{table}[t]
\centering
\caption{Main theorems proved in this paper.}
\label{tab:summary}
\footnotesize
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.25cm}>{\raggedright\arraybackslash}p{4.20cm}>{\raggedright\arraybackslash}p{7.10cm}>{\raggedright\arraybackslash}p{1.55cm}@{}}
\toprule
\textbf{Result} & \textbf{Setting / Hypothesis} & \textbf{Main Conclusion} & \textbf{Proof} \\
\midrule
Theorem~1.1 & Closed or complete $M^4$, local $R \le R_0$ on $B_{g(t)}(x_0,r_0)$ & Uniform $|\operatorname{Rm}| \le C_\delta$ on $B_{g(t)}(x_0,(1-\delta)r_0)$, smooth limit near $x_0$, and $\Sigma_{\operatorname{Rm}} = \Sigma_R$ & \S3 \\
Theorem~1.2 & Complete noncompact $M^4$, $\nu[g(0),2T]\ge -A$, global $R \le R_0$ & Uniform curvature bound and smooth complete extension past $T$ & \S4 \\
Theorem~1.3 & Local hypotheses of Theorem~1.1 & A priori local discreteness of $\mathcal{S}_T$, smooth regular collar $U_A$, and local $L^2$-$\operatorname{Rm}$, $L^4$-$\operatorname{Ric}$ bounds on $\Omega$ & \S2 \\
\bottomrule
\end{tabular}
\end{table}

Recall that for a complete Riemannian manifold $(M^n, g)$ and scale $\tau_0 > 0$, Perelman's $\nu$-entropy functional is
\[
\nu[g, \tau_0] := \inf_{0 < \tau \le \tau_0} \inf \Bigl\{ \mathcal{W}(g, u, \tau) : u \in C_c^\infty(M^n),\; u \ge 0,\; \int_{M^n} u^2\,d\mu_g = 1 \Bigr\},
\tag{1.3}
\]
where
\[
\mathcal{W}(g, u, \tau) := \int_{M^n} \Bigl[ \tau\bigl(4|\nabla u|_g^2 + R_g u^2\bigr) - u^2 \log(u^2) \Bigr] d\mu_g - \frac{n}{2}\log(4\pi\tau) - n.
\tag{1.4}
\]
For an open domain $U \subset M^n$, the local entropy $\nu(U, g, \tau_0)$ is defined by restricting the infimum in (1.3) to test functions $u \in C_c^\infty(U)$ \cite{Wan18,HP26}. As shown in Lemma A.1 below, the global lower bound $\nu[g(0), 2T] \ge -A$ holds automatically on every closed four-manifold, on every complete four-manifold with bounded initial geometry, and on every complete four-manifold satisfying $\operatorname{Ric}(g(0)) \ge -K$ together with a uniform local entropy bound $\inf_{x \in M^4} \nu(B_{g(0)}(x, r_0), g(0), 2T) > -\infty$.

Following \cite{BDM22,BDM26}, we define the singular set $\Sigma_{\operatorname{Rm}} \subset M^4$ of a complete Ricci flow $(M^4, g(t))_{t \in [0, T)}$ satisfying (1.2) to be the set of points $x \in M^4$ that admit no open neighborhood $U \ni x$ on which $\sup_{U \times [0, T)} |\operatorname{Rm}(g(t))|_{g(t)} < \infty$. Similarly, we define the local scalar-curvature blowup set $\Sigma_R$ by
\[
\Sigma_R := \Bigl\{ x \in M^4 : \limsup_{t \uparrow T} \sup_{y \in B_{g(t)}(x, \rho)} R(g(t))(y) = +\infty \text{ for every } \rho > 0 \Bigr\}.
\tag{1.5}
\]

\begin{theorem}[Local scalar-curvature blowup in dimension four]
Let $(M^4, g(t))$ ($t \in [0, T)$, $0 < T < \infty$) be a smooth complete four-dimensional Ricci flow (either closed or noncompact) satisfying (1.2) and $\nu[g(0), 2T] \ge -A$ for some $A < \infty$. Suppose there exist $x_0 \in M^4$, $r_0 > 0$, and $R_0 < \infty$ such that
\[
\sup_{t \in [0, T)} \sup_{x \in B_{g(t)}(x_0, r_0)} R(g(t))(x) \le R_0.
\tag{1.6}
\]
Then for every $\delta \in (0, 1)$, there exists a constant $C_\delta < \infty$ such that
\[
\sup_{t \in [0, T)} \sup_{x \in B_{g(t)}(x_0, (1-\delta)r_0)} |\operatorname{Rm}(g(t))|_{g(t)}(x) \le C_\delta,
\tag{1.7}
\]
and $g(t)$ converges smoothly as $t \uparrow T$ on a neighborhood of $x_0$ to a smooth Riemannian metric $g_T$. In particular, for every complete four-dimensional Ricci flow satisfying (1.2) and $\nu[g(0), 2T] \ge -A$, the singular set coincides identically with the local scalar-curvature blowup set:
\[
\Sigma_{\operatorname{Rm}} = \Sigma_R.
\tag{1.8}
\]
\end{theorem}

Theorem 1.1 requires no global scalar-curvature bound outside $B_{g(t)}(x_0, r_0)$ and no local or global Type-I curvature bound; arbitrary finite-time singularities may form elsewhere on $M^4$, and $M^4$ may have infinite volume and infinite topology.

\begin{theorem}[Smooth extension of complete noncompact four-dimensional Ricci flows]
Let $(M^4, g(t))_{t \in [0, T)}$, $0 < T < \infty$, be a smooth complete noncompact four-dimensional Ricci flow satisfying (1.2) and $\nu[g(0), 2T] \ge -A$ for some $A < \infty$ (in particular, this holds whenever $(M^4, g(0))$ has bounded geometry, or whenever $\operatorname{Ric}(g(0)) \ge -K$ and $\inf_{x \in M^4} \nu(B_{g(0)}(x, r_0), g(0), 2T) > -\infty$ for some $K, r_0 > 0$). If
\[
\sup_{M^4 \times [0, T)} R(g(t)) \le R_0 < \infty,
\tag{1.9}
\]
then
\[
\sup_{M^4 \times [0, T)} |\operatorname{Rm}(g(t))|_{g(t)} < \infty,
\tag{1.10}
\]
and there exists $\varepsilon > 0$ such that $g(t)$ extends smoothly to a complete Ricci flow on $M^4 \times [0, T + \varepsilon)$ with bounded curvature on compact subintervals.

\end{theorem}

Theorem 1.1 rests on a local regularity and $L^2$-curvature estimate independent of global topology. To state it, recall from Bamler \cite[Section 2.6]{Bam20c} and \cite[Appendix A]{Bam21} that the time-$T$ metric slice $(M_T, d_{M_T})$ consists of conjugate heat flows $(\mu_t)_{t \in [0, T)}$ with vanishing variance as $t \uparrow T$, endowed with the limit $W_1$-distance $d_{M_T}$. A point $y \in M_T$ belongs to the regular set $\mathcal{R}_T$ if $g(t)$ converges smoothly as $t \uparrow T$ on an open set $U \subset M^4$ and $y$ lies in the image of the canonical local isometry $\iota : (U, d_{g_T}) \to (M_T, d_{M_T})$; the singular set is $\mathcal{S}_T := M_T \setminus \mathcal{R}_T$. Under the hypotheses of Theorem 1.1, the basepoint $x_0 \in M^4$ determines a time-$T$ anchor $\bar{x}_0 \in M_T$ staying within $O(\sqrt{T-t})$ of $x_0$ in $W_1$-distance (Lemma B.1).

\begin{theorem}[Local discreteness and local $L^2$-curvature bound]
Under the hypotheses of Theorem 1.1, let $\bar{x}_0 \in M_T$ be the time-$T$ anchor of $x_0$. For any radii $0 < r_1 < r_2 < r_0$, we have:
\begin{enumerate}
\item \emph{(A priori local discreteness).} Every compact subset of $B_{d_{M_T}}(\bar{x}_0, r_2)$ meets $\mathcal{S}_T$ in at most finitely many points, so $\mathcal{S}_T \cap B_{d_{M_T}}(\bar{x}_0, r_2)$ is discrete.
\item \emph{(Smooth regular collar and local $L^2$-curvature bound).} There exist radii $r_1 < \rho - \delta < \rho + \delta < r_2$ such that the open annulus $A := \{ y \in M_T : \rho - \delta < d_{M_T}(\bar{x}_0, y) < \rho + \delta \}$ avoids $\mathcal{S}_T$, and $g(t) \to g_T$ smoothly on a precompact open collar $U_A \subset M^4$ with $\iota(U_A) \supset \overline{A}$ (empty if $A = \emptyset$, in which case $\Omega$ is a closed component). Also, $U_A$ contains $\partial\Omega$ for a fixed smooth compact four-manifold-with-boundary $\Omega \subset M^4$ containing $x_0$ with $\Omega \subset B_{g(t)}(x_0, (r_2 + r_0)/2)$ for all late $t$, and we have
\[
\sup_{t \in [0, T)} \int_\Omega |\operatorname{Rm}(g(t))|_{g(t)}^2 \, d\mu_{g(t)} < \infty,
\qquad
\int_0^T \int_{\Omega \setminus U_A} |\operatorname{Ric}(g(t))|_{g(t)}^4 \, d\mu_{g(t)}\,dt < \infty.
\tag{1.11}
\]
\end{enumerate}
\end{theorem}

\begin{remark}
In Part (1) of Theorem 1.3, we use neither a global $L^2$-curvature bound nor quantitative stratification. From this a priori discreteness, we construct the smooth regular collar $U_A$ and then prove the localized Chern--Gauss--Bonnet estimate in Part (2).
\end{remark}

\subsection{Outline of the Proofs}

We summarize the main theorems in Figure~\ref{fig:landscape} and Table~\ref{tab:summary}. To localize \cite{Ope26a}, we must bypass its Section 3.2, where the $L^2$-curvature bound $\sup_t \int_M |\operatorname{Rm}|^2\,d\mu_t < \infty$ comes from the closed-manifold Chern--Gauss--Bonnet identity and Simon's global Gronwall inequality \cite{Sim15}. On a local ball $B_{g(t)}(x_0, r_0)$ where curvature may blow up outside, we have no global Euler characteristic, and cutting off across a singular region creates an uncontrolled boundary integral in Chern--Gauss--Bonnet with boundary.

We argue in three steps in Sections~2--4, placing the barrier, collar, and tree-localization proofs in Appendices~A--C.

\begin{itemize}
\item \emph{Local discreteness and boundary Chern--Gauss--Bonnet (Section 2).} Without assuming a global $L^2$-curvature bound, we first show that $\mathcal{S}_T \cap B_{d_{M_T}}(\bar{x}_0, r_2)$ has no accumulation point (Theorem 2.1). If singular points $y_i \in \mathcal{S}_T$ accumulate at $y$, we rescale by $d_i := d_{M_T}(y_i, y) \to 0$ and extract a tangent flow with $R^\infty \equiv 0$. By Bamler's dimension-four structure theorem \cite{Bam20c}, we have the static flat orbifold cone
\[
\mathcal{X}^\infty \cong (\mathbb{R}^4/\Gamma_y) \times (-\infty, 0), \qquad |\Gamma_y| \le e^A, \qquad \operatorname{inj}_{\mathbb{R}^4/\Gamma_y}(w) \ge 2 e^{-A} d(0, w).
\]
We track a nearby point back to a smooth Euclidean ball and apply complete-flow forward pseudolocality \cite{HP26} to place $\tilde{y}_i$ in the regular set, a contradiction.

Since $\mathcal{S}_T$ is discrete, we choose a spherical shell around $\bar{x}_0$ disjoint from $\mathcal{S}_T$ and pull it back to a smooth regular collar $U_A$ enclosing a fixed compact domain $\Omega \ni x_0$ with $\partial\Omega \subset U_A$ (Figure~\ref{fig:collar}). By smooth convergence on $U_A$, we control both $\int_{\partial\Omega}\mathcal{B}\,d\sigma_t$ and the cutoff gradients, so we close Simon's localized Gronwall inequality on $\Omega$ (Theorem 2.2) and prove Theorem 1.3.
\item \emph{Localized bubble-tree elimination and Theorem 1.1 (Section 3).} On the interior core $\Omega \setminus \overline{U_A}$, we have the same local curvature-energy, volume, and persistence bounds as in the closed-manifold setting. Thus we run the bubble-tree argument of \cite{Ope26a,Ope26b} strictly inside buffered neighborhoods of any isolated singular point (Theorem 3.1, proved in Appendix C). A definite scale jump of the outermost nonflat bubble then contradicts $K_i \to 0$ from the renormalized Einstein--Hilbert functional. Hence $\mathcal{S}_T \cap B_{d_{M_T}}(\bar{x}_0, (1-\delta/2)r_0) = \emptyset$. Using a geodesic barrier, we deduce $|\operatorname{Rm}| \le C_\delta$ on $B_{g(t)}(x_0, (1-\delta)r_0)$ and $\Sigma_{\operatorname{Rm}} = \Sigma_R$.
\item \emph{Complete noncompact extension (Section 4).} Under $R \le R_0$ globally and $\nu[g(0), 2T] \ge -A$, suppose curvature blows up along a sequence $(x_k, t_k)$ (which may escape to spatial infinity). By pointed Cheeger--Gromov compactness, we extract a complete limit flow $(M_\infty^4, g_\infty(t), x_\infty)_{t \in [T/2, T)}$, and by Perelman monotonicity we have $\nu[g_\infty(T/2), T] \ge -A$. We apply Theorem 1.1 near $x_\infty$ and transfer the bound back to $(x_k, t_k)$ by forward pseudolocality \cite{HP26}, reaching a contradiction and proving Theorem 1.2.
\end{itemize}

\section{Local Discreteness and Boundary Chern--Gauss--Bonnet}

In this section we prove Theorem 1.3. Throughout, $(M^4, g(t))_{t \in [0, T)}$ satisfies the hypotheses of Theorem 1.1: completeness, bounded curvature on compact subintervals (1.2), initial entropy $\nu[g(0), 2T] \ge -A$, and the local scalar bound (1.6) on $B_{g(t)}(x_0, r_0) \times [0, T)$. By Chen's unconditional scalar lower bound \cite[Corollary 2.3(i)]{Che09}, we have $R(g(t)) \ge -2/t$ on $M^4 \times (0, T)$, and hence $R(g(t)) \ge -R_-$ globally on $M^4 \times [T/8, T)$ for $R_- := \max\{16/T, \sup_{M^4}(-R(g(0)))_+\}$. We prove the Perelman-entropy, distance-distortion, volume, and short-time barrier bounds in Appendix~A (Lemmas~A.1, A.3, A.4, and Proposition~A.2), and the $W_1$-anchoring, collar, and curvature-radius bootstrap proofs in Appendix~B (Lemmas~B.1, B.4 and Propositions~B.2--B.3).

\subsection{Local Discreteness of the Singular Set}

Recall from Bamler \cite[Section 2.6, Definition 2.32 and Lemma 2.35]{Bam20c} (which holds verbatim for complete noncompact Ricci flows satisfying (1.2) by \cite[Appendix A]{Bam21} and \cite[Section 2]{BDM26}) the time-$T$ metric slice $(M_T, d_{M_T})$. Its points are conjugate heat flows $(\mu_t)_{t \in [0, T)}$ on $(M^4, g(t))$ with $\lim_{t \uparrow T} \operatorname{Var}_{g(t)}(\mu_t) = 0$, endowed with the complete extended metric
\[
d_{M_T}\bigl((\mu_{1, t}), (\mu_{2, t})\bigr) := \lim_{t \uparrow T} d_{W_1}^{g(t)}(\mu_{1, t}, \mu_{2, t}) \in [0, \infty]. \tag{2.1}
\]
This limit exists by $W_1$-monotonicity \cite[Lemma 2.7]{Bam20a}. For $y = (\mu_t)_{t \in [0, T)} \in M_T$, we write $\nu_{y, T; t} := \mu_t$. A point $y \in M_T$ is regular ($y \in \mathcal{R}_T$) if there exists an open subset $U \subset M^4$ on which $(g(t)|_U)_{t \in [0, T)}$ extends smoothly to a Riemannian metric $g_T$ at time $T$ such that $y$ lies in the image of the canonical local isometry
\[
\iota : (U, d_{g_T}) \longrightarrow (M_T, d_{M_T}), \qquad p \longmapsto \Bigl(\lim_{t' \uparrow T} \nu_{p, t'; t}\Bigr)_{t \in [0, T)} \tag{2.2}
\]
of \cite[Lemma 2.35]{Bam20c}. The singular set is $\mathcal{S}_T := M_T \setminus \mathcal{R}_T$. Following \cite[Section 3]{Bam20a}, $H_4 > 0$ denotes Bamler's dimensional variance constant, and a point $(z, s)$ is an $H_4$-center of $(y, T)$ if $\operatorname{Var}_{g(s)}(\delta_z, \nu_{y, T; s}) \le H_4(T - s)$.

By Lemma~B.1, the basepoint $x_0$ admits a time-$T$ anchor $\bar{x}_0 \in M_T$ with $d_{W_1}^{g(t)}(\delta_{x_0}, \nu_{\bar{x}_0, T; t}) \le D(A)\sqrt{T - t}$, every $H_4$-center of a point in $B_{d_{M_T}}(\bar{x}_0, r_2)$ stays inside $B_{g(t)}(x_0, (r_2+r_0)/2)$ at late times, and closed balls $\{d_{M_T}(\bar{x}_0, \cdot) \le r'\}$ ($r' < r_2$) are compact. We now prove Part (1) of Theorem 1.3.

\begin{theorem}[Local discreteness of $\mathcal{S}_T$: Theorem 1.3, Part (1)]
Under the hypotheses of Theorem 1.1, for every $r_2 \in (0, r_0)$, the local singular set $\mathcal{S}_T \cap B_{d_{M_T}}(\bar{x}_0, r_2)$ has no accumulation point in $B_{d_{M_T}}(\bar{x}_0, r_2)$. In particular, for every $r' \in (0, r_2)$, the set $\mathcal{S}_T \cap \{y \in M_T : d_{M_T}(\bar{x}_0, y) \le r'\}$ is finite.
\end{theorem}

\begin{proof}
Fix $r_2 \in (0, r_0)$ and set $r_3 := (r_2 + r_0)/2$ and $r_4 := (r_3 + r_0)/2$. Suppose for contradiction that there exist $y \in B_{d_{M_T}}(\bar{x}_0, r_2)$ and a sequence $y_i \in \mathcal{S}_T \setminus \{y\}$ with
\[
d_i := d_{M_T}(y_i, y) \longrightarrow 0 \qquad \text{as } i \to \infty.
\]
Parabolically rescale the flow around time $T$ by $d_i^{-2} \to \infty$: set
\[
\tilde{g}_i(s) := d_i^{-2} g\bigl(T + d_i^2 s\bigr), \qquad s \in \bigl[-d_i^{-2} T, 0\bigr), \tag{2.3}
\]
with rescaled conjugate heat flows $\tilde{\nu}_i(s) := \nu_{y, T; T + d_i^2 s}$ and $\tilde{\mu}_i(s) := \nu_{y_i, T; T + d_i^2 s}$, and rescaled time-$0$ metric slice $(\tilde{M}_{i, 0}, d_{\tilde{M}_{i, 0}}) = (M_T, d_i^{-1} d_{M_T})$, where $d_{\tilde{M}_{i, 0}}(\tilde{y}_i, \tilde{y}) = 1$. By scale invariance of Perelman's $\nu$-functional, we have $\nu[\tilde{g}_i(-d_i^{-2}T), 2 d_i^{-2} T] = \nu[g(0), 2T] \ge -A$, so the constants $\alpha$ of Proposition A.2 and $C_*(A), D(A)$ of Lemma A.3(2) do not depend on $i$.

\emph{Static flat orbifold cone tangent flow and group-order bound.} By Bamler's $\mathbb{F}$-compactness and tangent-flow theorems \cite{Bam20b}; \cite[Theorems 2.14 and 2.37]{Bam20c} (extended to complete noncompact flows satisfying (1.2) by \cite[Appendix A]{Bam21}), after passing to a subsequence we have uniform $\mathbb{F}$-convergence on compact subintervals of $(-\infty, 0)$, within some correspondence $\mathcal{C}$,
\[
\bigl(M^4, (\tilde{g}_i(s))_{s \in [-d_i^{-2}T, 0)}, (\tilde{\nu}_i(s))_{s \in [-d_i^{-2}T, 0)}\bigr) \xrightarrow{\;\mathbb{F}, \mathcal{C}\;} \bigl(\mathcal{X}^\infty, (\mu^\infty_s)_{s < 0}\bigr),
\]
where $\mathcal{X}^\infty$ is a metric soliton with constant Nash entropy $\mathcal{N}_{\mathcal{X}^\infty} \equiv \mathcal{N}_{y, T}(0) \ge -A$ and open dense smooth regular part $\mathcal{R}^\infty$ on which the convergence is locally smooth (\cite[Theorem 2.5]{Bam20c}).

We claim that $R^\infty \equiv 0$ on $\mathcal{R}^\infty$. Fix $s < 0$ and a compact subset $K \subset \mathcal{R}^\infty_s$, and let $(z_{y, i}, s)$ be an $H_4$-center of $\tilde{\nu}_i(s)$ at time $s$. By Lemma B.1(2), $z_{y, i} \in B_{g(T + d_i^2 s)}(x_0, r_3)$ for all large $i$. Under smooth convergence on $K \subset \mathcal{R}^\infty_s$ and convergence of the reference measures, any sequence $w_i \in M^4$ converging within $\mathcal{C}$ to $w \in K$ stays at bounded $\tilde{g}_i(s)$-distance from $z_{y, i}$. Its physical $g(T + d_i^2 s)$-distance from $z_{y, i}$ is therefore $O_K(d_i) \to 0$. For all large $i$, we have $w_i \in B_{g(T + d_i^2 s)}(x_0, r_4) \subset B_{g(T + d_i^2 s)}(x_0, r_0)$, so from (1.6) and Chen's scalar lower bound $R(g(t)) \ge -R_-$, we have
\[
-R_- d_i^2 \le R(\tilde{g}_i)(w_i, s) = d_i^2 R(g)(w_i, T + d_i^2 s) \le R_0 d_i^2 \longrightarrow 0.
\]
By smooth convergence on $\mathcal{R}^\infty$, we have $R^\infty \equiv 0$ on $\mathcal{R}^\infty$, and from $(\partial_s - \Delta) R^\infty = 2|\operatorname{Ric}^\infty|^2$ we then have $\operatorname{Ric}^\infty \equiv 0$ on $\mathcal{R}^\infty$. By Bamler's dimension-four structure theorem \cite[Theorems 2.16, 2.18, and 2.46]{Bam20c}, the tangent flow $\mathcal{X}^\infty$ is the static flat Riemannian orbifold cone
\[
\mathcal{X}^\infty \cong \bigl(\mathbb{R}^4 / \Gamma_y, g_{\mathrm{flat}}\bigr) \times (-\infty, 0), \tag{2.4}
\]
where $\Gamma_y \subset SO(4)$ is a finite subgroup acting freely on $S^3$. Here $\mu^\infty_s$ is the standard quotient Euclidean Gaussian centered at $0 \in \mathbb{R}^4 / \Gamma_y$, with first moment $\int_{\mathbb{R}^4/\Gamma_y} d(0, w)\,d\mu^\infty_s(w) \le \sqrt{8|s|}$. Since the Nash entropy of $\mathbb{R}^4 / \Gamma_y$ equals $-\log |\Gamma_y|$, from $\mathcal{N}_{\mathcal{X}^\infty} \ge -A$ we have $|\Gamma_y| \le e^A$.

Since $y_i \to y$ with $y_i \in \mathcal{S}_T$ and $\mathcal{R}_T$ is open, $y$ lies in $\mathcal{S}_T$, so $|\Gamma_y| \ge 2$ by entropy rigidity \cite[Theorem 2.37]{Bam20c} (if $\Gamma_y = \{1\}$, $\operatorname{inj}_{\mathbb{R}^4} = \infty$ and the bound below is automatic). Every nontrivial $\gamma \in \Gamma_y \subset SO(4)$ acts freely on $S^3$, so both of its rotation angles are nonzero integer multiples of $2\pi / \operatorname{ord}(\gamma) \ge 2\pi / |\Gamma_y|$. For every $w \in (\mathbb{R}^4/\Gamma_y) \setminus \{0\}$ with Euclidean lift $\tilde{w}$ ($|\tilde{w}| = d(0, w)$),
\[
\operatorname{inj}_{\mathbb{R}^4/\Gamma_y}(w) = \frac{1}{2}\min_{\gamma \in \Gamma_y \setminus \{1\}} |\gamma \tilde{w} - \tilde{w}| \ge d(0, w)\sin\left(\frac{\pi}{|\Gamma_y|}\right) \ge 2 e^{-A} d(0, w). \tag{2.5}
\]

\emph{Choice of constants.} We fix the constants in order:
\begin{enumerate}
\item Let $\alpha \in (0, 1)$ be the local distance-distortion constant of Proposition A.2 and $C_*(A), D(A)$ the constants of Lemma A.3(2) (all depending only on $A$), and set
\[
\rho_0 := \frac{\alpha}{32} e^{-A} > 0.
\]
\item Fix $\alpha_0 := 10^{-3}$ in Huang--Peng's local pseudolocality theorem \cite[Corollary 5.4]{HP26}, which fixes the positive dimensional constant $\tau_0 := \tau_0(4, \alpha_0)$.
\item Fix the constant $A' := A'(1, 5\sqrt{H_4}, 1, 0, 1) \ge 1$ in Bamler's $P^*$-parabolic neighborhood inclusion \cite[Corollary 9.6(b)]{Bam20a} with parameters $1, 5\sqrt{H_4}, 1, 0, 1$.
\item Finally, choose $\eta > 0$ so small that
\[
\eta < \min\left\{ \frac{\alpha^{3/2}}{16},\; \frac{\alpha}{32\bigl(C_*(A) + 4\sqrt{H_4} + \sqrt{8}\bigr)},\; \frac{\rho_0 \sqrt{\tau_0}}{4},\; \frac{\rho_0}{16 A'} \right\}, \tag{2.6}
\]
and define the fixed negative time slices $s_* := -\tau := -\eta^2 < 0$ and $s_{**} := -2\tau = -2\eta^2 < 0$.

\end{enumerate}
\emph{Annular localization of the $H_4$-center at time $s_* = -\tau$.} For each $i$, let $\tilde{z}_{y, i}$ be an $H_4$-center of $(\tilde{y}, 0)$ and $\tilde{z}_{y_i, i}$ an $H_4$-center of $(\tilde{y}_i, 0)$ at time $s_* = -\tau$ in $(M^4, \tilde{g}_i(s_*))$. We prove that for all sufficiently large $i$,
\[
\frac{\alpha}{2} \le d_{\tilde{g}_i(s_*)}(\tilde{z}_{y_i, i}, \tilde{z}_{y, i}) \le 2. \tag{2.7}
\]
For the upper bound, by $W_1$-monotonicity \cite[Lemma 2.7]{Bam20a} we have $d_{W_1}^{\tilde{g}_i(s_*)}(\tilde{\mu}_i(s_*), \tilde{\nu}_i(s_*)) \le d_{\tilde{M}_{i, 0}}(\tilde{y}_i, \tilde{y}) = 1$, and by definition of $H_4$-centers,
\[
d_{\tilde{g}_i(s_*)}(\tilde{z}_{y_i, i}, \tilde{z}_{y, i}) \le 1 + 2\sqrt{H_4 \tau} = 1 + 2\sqrt{H_4}\,\eta \le 2
\]
by (2.6). For the lower bound, fix $i$ large enough that $d_i$ is small relative to $r_0 - r_3$ and $R_0 d_i^2 \tau \le 1$. Since $\lim_{s \uparrow 0} d_{W_1}^{\tilde{g}_i(s)}(\tilde{\mu}_i(s), \tilde{\nu}_i(s)) = 1$, choose $s_i \in (-\tau/2, 0)$ so close to $0$ that $\sqrt{H_4 |s_i|} < \alpha/32$ and $d_{W_1}^{\tilde{g}_i(s_i)}(\tilde{\mu}_i(s_i), \tilde{\nu}_i(s_i)) \ge 7/8$. Let $p_i, q_i$ be $H_4$-centers of $(\tilde{y}_i, 0)$ and $(\tilde{y}, 0)$ at time $s_i$; then $\frac{3}{4} \le d_{\tilde{g}_i(s_i)}(p_i, q_i) \le 2$. By Lemma B.1(2), $q_i \in B_{g(T + d_i^2 s_i)}(x_0, r_3)$ for all large $i$. Since $d_i^2(s_i - s_*) < d_i^2 \tau \ll c_2$ (where $c_2 > 0$ is the time-step cap of Lemma A.3(2)), the backward $W_1$-barrier Lemma A.3(2) on $[T + d_i^2 s_*, T + d_i^2 s_i]$ keeps $q_i \in B_{g(T + d_i^2 s')}(x_0, r_4)$ for all $s' \in [s_*, s_i]$.

We claim that $d_{\tilde{g}_i(s_*)}(p_i, q_i) > \frac{3\alpha}{4}$. Set $r_{\mathrm{step}} := \frac{\alpha}{8}$. Then $s_i - s_* < \tau = \eta^2 < \frac{\alpha^3}{256} < \frac{1}{2}\alpha r_{\mathrm{step}}^2$ by (2.6), while the physical scale $d_i r_{\mathrm{step}} \to 0$ satisfies (A.13) in Lemma A.4 for all sufficiently large $i$. Suppose for contradiction that $d_{\tilde{g}_i(s_*)}(p_i, q_i) \le \frac{3\alpha}{4}$:
\begin{itemize}
\item If $\frac{\alpha}{8} \le d_{\tilde{g}_i(s_*)}(p_i, q_i) \le \frac{3\alpha}{4}$, then $p_i \in B_{\tilde{g}_i(s_*)}(q_i, 8 r_{\mathrm{step}})$ (since $3\alpha/4 = 6 r_{\mathrm{step}} < 8 r_{\mathrm{step}}$), so the multiplicative bound of Lemma A.4 applied to $(q_i, p_i)$ on $[s_*, s_i]$ at scale $r_{\mathrm{step}} = \frac{\alpha}{8}$ yields $d_{\tilde{g}_i(s_i)}(p_i, q_i) < \alpha^{-1}(\frac{3\alpha}{4}) = \frac{3}{4}$, contradicting $d_{\tilde{g}_i(s_i)}(p_i, q_i) \ge \frac{3}{4}$.
\item If $d_{\tilde{g}_i(s_*)}(p_i, q_i) < \frac{\alpha}{8} = r_{\mathrm{step}}$, then the additive bound of Lemma A.4 ((A.7a)) applied directly to $(q_i, p_i)$ on $[s_*, s_i]$ at scale $r_{\mathrm{step}} = \frac{\alpha}{8}$ yields $d_{\tilde{g}_i(s_i)}(p_i, q_i) < \alpha^{-1} r_{\mathrm{step}} = \frac{1}{8} < \frac{3}{4}$, again contradicting $d_{\tilde{g}_i(s_i)}(p_i, q_i) \ge \frac{3}{4}$.

\end{itemize}
Therefore $d_{\tilde{g}_i(s_*)}(p_i, q_i) > \frac{3\alpha}{4}$. Let $z'_{p_i}$ be an $H_4$-center of $(p_i, s_i)$ at time $s_*$. Since $p_i \in B_{g(T + d_i^2 s_i)}(x_0, r_3)$ for large $i$ (by Lemma B.1(2) applied to $y_i \to y$), from Lemma A.3(2) applied to $\tilde{g}_i$ we have $d_{\tilde{g}_i(s_*)}(p_i, z'_{p_i}) \le C_*(A)\sqrt{s_i - s_*} \le C_*(A)\eta$. Meanwhile, by $W_1$-monotonicity on $[s_*, s_i]$ and the triangle inequality,
\[
\begin{aligned}
d_{\tilde{g}_i(s_*)}(z'_{p_i}, \tilde{z}_{y_i, i})
&\le d_{W_1}^{\tilde{g}_i(s_*)}(\delta_{z'_{p_i}}, \tilde{\nu}_{p_i, s_i; s_*}) + d_{W_1}^{\tilde{g}_i(s_*)}(\tilde{\nu}_{p_i, s_i; s_*}, \tilde{\mu}_i(s_*)) + d_{W_1}^{\tilde{g}_i(s_*)}(\tilde{\mu}_i(s_*), \delta_{\tilde{z}_{y_i, i}}) \\
&\le \sqrt{H_4 \tau} + \sqrt{H_4 |s_i|} + \sqrt{H_4 \tau} \le 2\sqrt{H_4}\,\eta + \frac{\alpha}{32}.
\end{aligned}
\]
Hence $d_{\tilde{g}_i(s_*)}(p_i, \tilde{z}_{y_i, i}) \le (C_*(A) + 2\sqrt{H_4})\eta + \alpha/32 \le \alpha/16$ by (2.6), and identically $d_{\tilde{g}_i(s_*)}(q_i, \tilde{z}_{y, i}) \le \alpha/16$. By the triangle inequality,
\[
d_{\tilde{g}_i(s_*)}(\tilde{z}_{y_i, i}, \tilde{z}_{y, i}) \ge \frac{3\alpha}{4} - \frac{\alpha}{8} = \frac{5\alpha}{8} > \frac{\alpha}{2},
\]
proving (2.7).

\emph{Tightness selection, smooth tracking to $s_{**} = -2\tau$, and forward pseudolocality.}
By Lemma B.4 in Appendix B (using Gaussian isoperimetric comparison across the intermediate slice $u = -\tau/2$), passing to a subsequence yields points $\hat{z}_i \in B_{\tilde{g}_i(s_*)}(\tilde{z}_{y_i, i}, 3\sqrt{H_4}\,\eta)$ converging within $\mathcal{C}$ to some $z_\infty \in \mathcal{X}^\infty_{s_*} = \mathbb{R}^4 / \Gamma_y$.

To bound $d_{\mathbb{R}^4/\Gamma_y}(0, z_\infty)$ from below, observe that by convergence $\tilde{\nu}_i(s_*) \to \mu^\infty_{s_*}$ within $\mathcal{C}$, the $H_4$-center $\tilde{z}_{y, i}$ of $\tilde{\nu}_i(s_*)$ satisfies $d^{\mathcal{C}}(\tilde{z}_{y, i}, 0) \le \sqrt{H_4}\,\eta + \int d(0, w)\,d\mu^\infty_{s_*}(w) + o_i(1) \le (\sqrt{H_4} + \sqrt{8})\eta + o_i(1)$. Combining this with (2.7), $d_{\tilde{g}_i(s_*)}(\hat{z}_i, \tilde{z}_{y_i, i}) \le 3\sqrt{H_4}\,\eta$, and (2.6), we have
\[
d_{\mathbb{R}^4/\Gamma_y}(0, z_\infty) \ge \frac{\alpha}{2} - \bigl(4\sqrt{H_4} + \sqrt{8}\bigr)\eta \ge \frac{\alpha}{4}, \qquad d_{\mathbb{R}^4/\Gamma_y}(0, z_\infty) \le 3.
\]
Thus $z_\infty$ lies in the compact smooth regular annulus $\{\alpha/4 \le d(0, \cdot) \le 3\} \subset (\mathbb{R}^4/\Gamma_y) \setminus \{0\}$. For every point $w \in B_{\mathbb{R}^4/\Gamma_y}(z_\infty, 3\rho_0)$, we have $d(0, w) \ge \alpha/4 - 3\rho_0 \ge \alpha/8$, and from (2.5) we have
\[
\operatorname{inj}_{\mathbb{R}^4/\Gamma_y}(w) \ge 2 e^{-A} d(0, w) \ge \frac{\alpha}{4} e^{-A} = 8\rho_0 > 3\rho_0.
\]
Hence $B_{\mathbb{R}^4/\Gamma_y}(z_\infty, 3\rho_0)$ is isometric to the flat Euclidean ball $B_{\mathbb{R}^4}(0, 3\rho_0)$ with injectivity radius at least $8\rho_0$ at every point.

By Bamler's smooth spacetime convergence theorem \cite[Theorems 6.23 and 9.31(a),(c)]{Bam20b}; \cite[Theorem 2.5]{Bam20c}, on the compact regular cylinder $\overline{B_{\mathbb{R}^4/\Gamma_y}(z_\infty, 3\rho_0)} \times [-2\tau, -\tau]$ of the static flat cone $\mathcal{X}^\infty$, the pulled-back metrics converge smoothly to $g_{\mathrm{flat}}$ and the pulled-back time vector fields converge smoothly to $\partial_s$. In limit coordinates on $\overline{B_{\mathbb{R}^4/\Gamma_y}(z_\infty, 3\rho_0)}$, the inverse image of the material worldline $s \mapsto (\hat{z}_i, s)$ starts within $o_i(1)$ of $z_\infty$ at $s = s_* = -\tau$ and has spatial velocity $o_i(1)$ uniformly on $[-2\tau, -\tau]$. Integrating backward over duration $\tau$, we see that it stays within $o_i(1)$ of $z_\infty$ on $[-2\tau, -\tau]$ without leaving $B_{\mathbb{R}^4/\Gamma_y}(z_\infty, 2\rho_0)$. In particular, the time-$s_{**}$ ball $B_{\tilde{g}_i(s_{**})}(\hat{z}_i, 5\rho_0/2)$ converges smoothly to $B_{\mathbb{R}^4}(0, 5\rho_0/2)$. Using the larger $5\rho_0/2$ margin for injectivity transfer, for all large $i$ we have
\[
\operatorname{Ric}_{\tilde{g}_i(s_{**})} \ge -\rho_0^{-2}, \qquad \operatorname{inj}_{\tilde{g}_i(s_{**})} \ge \rho_0 \qquad \text{on } B_{\tilde{g}_i(s_{**})}(\hat{z}_i, \rho_0),
\]
and $B_{\tilde{g}_i(s_*)}(\hat{z}_i, \rho_0/4) \subset B_{\tilde{g}_i(s_{**})}(\hat{z}_i, \rho_0/2)$.

Now apply Huang--Peng's local pseudolocality theorem \cite[Corollary 5.4]{HP26} on each closed slab $[s_{**}, -\varepsilon] \subset [s_{**}, 0)$ ($\varepsilon \downarrow 0$), starting from $s_{**} = -2\tau$ at center $p = \hat{z}_i$ with $r = \rho_0$, $i_0 = \rho_0$, and $K = \rho_0^{-2}$. By (2.6), the elapsed time from $s_{**} = -2\tau$ to $s = 0$ satisfies
\[
2\tau = 2\eta^2 < \frac{\tau_0 \rho_0^2}{8} < \widehat{T} := \tau_0 \min\{\rho_0^2, i_0^2, K^{-1}\}.
\]
Hence \cite[Corollary 5.4]{HP26} yields, for every $s \in [s_*, 0) = [s_{**} + \tau, s_{**} + 2\tau)$ (where $s - s_{**} \ge \tau = \eta^2$),
\[
|\operatorname{Rm}(\tilde{g}_i(s))| \le \frac{\alpha_0}{s - s_{**}} \le \frac{10^{-3}}{\eta^2} \qquad \text{on } B_{\tilde{g}_i(s_{**})}(\hat{z}_i, \rho_0 / 2) \times [s_*, 0) \tag{2.8}
\]
for all sufficiently large $i$. Since $A'\eta < \rho_0/16$ by (2.6), it follows that $|\operatorname{Ric}(\tilde{g}_i(s))| \le 4|\operatorname{Rm}(\tilde{g}_i(s))| \le \eta^{-2}$ on $P(\hat{z}_i, s_*; A'\eta, 0, \eta^2) \subset B_{\tilde{g}_i(s_*)}(\hat{z}_i, \rho_0/4) \times [s_*, 0)$.

\emph{Trapping $\tilde{y}_i$ inside the regular set.} By (2.8) and Shi's local derivative estimates, for a fixed large $i$, the metrics $\tilde{g}_i(s)$ converge smoothly as $s \uparrow 0$ on $U_i := B_{\tilde{g}_i(s_*)}(\hat{z}_i, \rho_0/4)$ to a smooth Riemannian metric $\tilde{g}_{i, 0}$. Thus $\iota(U_i) \subset \widetilde{\mathcal{R}}_{i, 0}$ is an open set of regular points in $\tilde{M}_{i, 0}$ by \cite[Lemma 2.35]{Bam20c}.

Now take any sequence of spacetime points $(w_m, s_m) \in M^4 \times (s_*, 0)$ with $s_m \uparrow 0$ such that $d_{W_1}^{\tilde{g}_i(s_m)}(\delta_{w_m}, \tilde{\mu}_i(s_m)) \to 0$ (\cite[Definition 2.32]{Bam20c}). By $W_1$-monotonicity and $d_{\tilde{g}_i(s_*)}(\hat{z}_i, \tilde{z}_{y_i, i}) \le 3\sqrt{H_4}\,\eta$, for all large $m$ we have
\[
d_{W_1}^{\tilde{g}_i(s_*)}\bigl(\tilde{\nu}_{w_m, s_m; s_*}, \delta_{\hat{z}_i}\bigr) \le d_{W_1}^{\tilde{g}_i(s_*)}\bigl(\tilde{\nu}_{w_m, s_m; s_*}, \tilde{\mu}_i(s_*)\bigr) + \sqrt{H_4 \tau} + 3\sqrt{H_4}\,\eta < 5\sqrt{H_4}\,\eta.
\]
By definition of $P^*$-parabolic neighborhoods (\cite[Definition 9.2]{Bam20a}), we have
\[
(w_m, s_m) \in P^*\bigl(\hat{z}_i, s_*; 5\sqrt{H_4}\,\eta, 0, \eta^2\bigr).
\]
Since $|\operatorname{Ric}(\tilde{g}_i(s))| \le \eta^{-2}$ on $P(\hat{z}_i, s_*; A'\eta, 0, \eta^2) \subset U_i \times [s_*, 0)$, by Bamler's parabolic neighborhood comparison \cite[Corollary 9.6(b)]{Bam20a} (valid on complete noncompact flows via \cite[Appendix A]{Bam21}) we have
\[
(w_m, s_m) \in P\bigl(\hat{z}_i, s_*; A'\eta, 0, \eta^2\bigr) \subset B_{\tilde{g}_i(s_*)}(\hat{z}_i, \rho_0/8) \times [s_*, 0)
\]
for all large $m$. Since $\overline{B_{\tilde{g}_i(s_*)}(\hat{z}_i, \rho_0/8)} \subset U_i$ is compact, a subsequence satisfies $w_m \to w_\infty \in U_i$. By smooth convergence of $\tilde{g}_i(s)$ on $U_i$ up to $s = 0$, we have $\tilde{y}_i = \iota(w_\infty) \in \iota(U_i) \subset \widetilde{\mathcal{R}}_{i, 0}$, which contradicts $y_i \in \mathcal{S}_T$.

Finally, since $\{y \in M_T : d_{M_T}(\bar{x}_0, y) \le r'\}$ is compact by Lemma B.1(3) for every $r' \in (0, r_2)$, any discrete closed subset of it is finite.
\end{proof}

\subsection{Smooth Regular Collar and Localized \texorpdfstring{$L^2$}{L2}-Curvature Bound}

\begin{figure}[htbp]
\centering
\includegraphics[width=0.98\textwidth]{figs_p1/fig2_p1_collar_cgb_localization.pdf}
\caption{Geometric localization for Theorem~1.3 and Section~2. (a) Local discreteness of $\mathcal{S}_T \cap B_{d_{M_T}}(\bar{x}_0, r_2)$ (Theorem~2.1) yields a smooth regular collar $U_A \supset \partial\Omega$ enclosing a fixed compact domain $\Omega \ni x_0$ (Proposition~B.2); smooth convergence on $U_A$ bounds the Chern--Gauss--Bonnet boundary integral $\int_{\partial\Omega} \mathcal{B}\,d\sigma_t$ and closes Simon's localized Gronwall estimate (Theorem~2.2). (b) Blowup at an accumulation point of $\mathcal{S}_T$ produces a static flat orbifold cone $\mathbb{R}^4/\Gamma_y$ with $|\Gamma_y| \le e^A$ and $\operatorname{inj} \ge 2e^{-A}d(0, \cdot)$; annular localization and forward pseudolocality \cite{HP26} from $s_{**} = -2\tau$ to $s = 0$ trap $\tilde{y}_i$ inside the regular set $\widetilde{\mathcal{R}}_{i, 0}$ (Theorem~2.1).}
\label{fig:collar}
\end{figure}

Since $\mathcal{S}_T \cap B_{d_{M_T}}(\bar{x}_0, r_2)$ is discrete by Theorem 2.1, for any $0 < r_1 < r_2 < r_0$ there is a spherical annulus $A = \{\rho - \delta < d_{M_T}(\bar{x}_0, \cdot) < \rho + \delta\} \subset \mathcal{R}_T$ disjoint from $\mathcal{S}_T$. From $A$ and Proposition~B.2 in Appendix~B, we construct a precompact open regular collar $U_A \subset M^4$ (with $g(t) \to g_T$ smoothly in $C^\infty(\overline{U_A})$ and $\iota(U_A) \supset \overline{A}$), a late time $t_1 \in [T/2, T)$, and a fixed smooth compact four-manifold-with-boundary $\Omega \subset M^4$ containing $x_0$ with $\partial\Omega \subset U_A$ and $\Omega \cup \overline{U_A} \subset B_{g(t)}(x_0, (r_2+r_0)/2)$ for all $t \in [t_1, T)$.

With $\Omega$ and $U_A$ in hand, we close Simon's localized Gronwall inequality by Chern--Gauss--Bonnet with boundary, completing the proof of Theorem 1.3 (Figure~\ref{fig:collar}).

\begin{theorem}[Local $L^2$-curvature bound: Theorem 1.3, Part (2)]
Under the hypotheses of Theorem 1.1, let $\Omega \subset M^4$ and $t_1 \in [T/2, T)$ be as in Proposition B.2, and let $\phi \in C_c^\infty(\operatorname{int}(\Omega))$ satisfy $0 \le \phi \le 1$, $\phi \equiv 1$ on $\Omega \setminus U_A$, and $\operatorname{supp}(\nabla \phi) \subset U_A$. Then
\[
\sup_{t \in [0, T)} \int_\Omega |\operatorname{Rm}(g(t))|^2 \, d\mu_{g(t)} < \infty \qquad \text{and} \qquad \int_0^T \int_\Omega \phi \, |\operatorname{Ric}(g(t))|^4 \, d\mu_{g(t)} \, dt < \infty. \tag{2.9}
\]
\end{theorem}

\begin{proof}
Since $\Omega$ is compact and $g(t)$ is smooth on $\Omega \times [0, t_1]$, both integrals in (2.9) are finite on $[0, t_1]$. It suffices to bound them on $[t_1, T)$.

By Proposition B.2(3), (1.6), and Chen's lower bound $R \ge -R_-$, on $\Omega \times [t_1, T)$ we have $-R_- \le R(g(t)) \le R_0$. Set $C_{\mathrm{sc}} := R_- + 2 \ge 2$ and $\Lambda_0 := R_0 + C_{\mathrm{sc}}$, so that
\[
2 \le R + C_{\mathrm{sc}} \le \Lambda_0 \qquad \text{on } \Omega \times [t_1, T). \tag{2.10}
\]
Define the nonnegative smooth function
\[
f := \frac{|\operatorname{Ric}|^2}{R + C_{\mathrm{sc}}} \qquad \text{on } \Omega \times [t_1, T),
\]
and the localized integral energy
\[
F_\Omega(t) := \int_\Omega \phi f \, d\mu_{g(t)}, \qquad t \in [t_1, T). \tag{2.11}
\]
By Simon's pointwise evolution identity \cite[(3.2)]{Sim15} (see also \cite[Section 3.2]{Ope26a}), on $\Omega \times [t_1, T)$ we have
\[
\partial_t f = \Delta f - 2\frac{|Z|^2}{(R + C_{\mathrm{sc}})^3} - 2\frac{|\operatorname{Ric}|^4}{(R + C_{\mathrm{sc}})^2} + 4\frac{\operatorname{Rm}(\operatorname{Ric}, \operatorname{Ric})}{R + C_{\mathrm{sc}}}, \tag{2.12}
\]
where $Z_{kis} := (\nabla_k \operatorname{Ric})_{is}(R + C_{\mathrm{sc}}) - (\nabla_k R)\operatorname{Ric}_{is}$ and $\operatorname{Rm}(\operatorname{Ric}, \operatorname{Ric}) := R_{ikjl}\operatorname{Ric}^{ij}\operatorname{Ric}^{kl}$. Differentiating (2.11) with $\partial_t \phi = 0$ and $\partial_t d\mu_{g(t)} = -R \, d\mu_{g(t)}$, and integrating $\int_\Omega \phi \Delta f \, d\mu_{g(t)} = \int_\Omega (\Delta \phi) f \, d\mu_{g(t)}$ by parts (with zero boundary terms since $\phi \in C_c^\infty(\operatorname{int}(\Omega))$ vanishes near $\partial\Omega$), we have
\[
\begin{aligned}
F_\Omega'(t) &= \int_\Omega (\Delta \phi) f \, d\mu_t - 2\int_\Omega \phi \frac{|Z|^2}{(R + C_{\mathrm{sc}})^3} \, d\mu_t - 2\int_\Omega \phi f^2 \, d\mu_t \\
&\qquad + 4\int_\Omega \phi \frac{\operatorname{Rm}(\operatorname{Ric}, \operatorname{Ric})}{R + C_{\mathrm{sc}}} \, d\mu_t - \int_\Omega \phi f R \, d\mu_t.
\end{aligned} \tag{2.13}
\]

We bound each term on the right-hand side of (2.13) on $[t_1, T)$:
\begin{enumerate}
\item \emph{Collar cutoff term.} Since $\operatorname{supp}(\Delta \phi) \subset U_A \cap \Omega$ and $g(t) \to g_T$ smoothly in $C^\infty(\overline{U_A})$ by Proposition B.2(2), the quantities $|\Delta_{g(t)} \phi|$, $f$, $|\operatorname{Ric}|^2$, and $\operatorname{Vol}_{g(t)}(U_A)$ are uniformly bounded on $[t_1, T)$. Thus there exists $C_A < \infty$ independent of $t \in [t_1, T)$ such that
\[
\left|\int_\Omega (\Delta \phi) f \, d\mu_t\right| \le C_A \qquad \text{and} \qquad \int_{U_A \cap \Omega} |\operatorname{Ric}|^2 \, d\mu_t \le C_A. \tag{2.14}
\]
\item \emph{Gradient and scalar terms.} We have $-2\int_\Omega \phi |Z|^2 (R + C_{\mathrm{sc}})^{-3} \, d\mu_t \le 0$ and $-\int_\Omega \phi f R \, d\mu_t \le R_- F_\Omega(t)$.
\item \emph{Curvature interaction term.} By Cauchy--Schwarz in full tensor norm ($|\operatorname{Rm}|^2 = R_{ijkl} R^{ijkl}$) and Young's inequality, we have $|\operatorname{Rm}(\operatorname{Ric}, \operatorname{Ric})| \le |\operatorname{Rm}|\,|\operatorname{Ric}|^2$ and hence
\[
4\frac{|\operatorname{Rm}(\operatorname{Ric}, \operatorname{Ric})|}{R + C_{\mathrm{sc}}} \le 4|\operatorname{Rm}|\, f \le f^2 + 4|\operatorname{Rm}|^2. \tag{2.15}
\]
\end{enumerate}
Substituting (2.14)--(2.15) into (2.13), we have
\[
F_\Omega'(t) + \int_\Omega \phi f^2 \, d\mu_t \le C_A + 4\int_\Omega \phi |\operatorname{Rm}|^2 \, d\mu_t + R_- F_\Omega(t). \tag{2.16}
\]

To bound $\int_\Omega \phi |\operatorname{Rm}|^2 \, d\mu_t$, we apply the four-dimensional Chern--Gauss--Bonnet theorem with boundary \cite{Che45} on $(\Omega, g(t))$. In the full-tensor normalization of \cite[(3.6)]{Sim15} and \cite[Section 3.2]{Ope26a}, for an orientable $\Omega$ we have
\[
\frac{1}{32\pi^2} \int_\Omega \bigl(|\operatorname{Rm}|^2 - 4|\operatorname{Ric}|^2 + R^2\bigr)\, d\mu_t + \int_{\partial\Omega} \mathcal{B}(g(t)) \, d\sigma_t = \chi(\Omega), \tag{2.17}
\]
where $\mathcal{B}(g(t))$ is Chern's transgression boundary density (a universal polynomial in $\operatorname{Rm}(g(t))|_{\partial\Omega}$ and the second fundamental form $\mathrm{II}_{\partial\Omega}(g(t))$) and $d\sigma_t$ is the induced boundary measure. If $\Omega$ is nonorientable, we pass to the orientation double cover $(\widetilde{\Omega}, \tilde{g}(t))$ with $\partial\widetilde{\Omega} \subset \widetilde{U}_A$ and $\chi(\widetilde{\Omega}) = 2\chi(\Omega)$, apply (2.17), and divide by $2$.

Since $\partial\Omega \subset U_A$ is a fixed smooth closed three-manifold and $g(t) \to g_T$ smoothly in $C^\infty(\overline{U_A})$, the quantities $\mathrm{II}_{\partial\Omega}(g(t))$, $\operatorname{Rm}(g(t))|_{\partial\Omega}$, and $d\sigma_t$ are uniformly bounded on $[t_1, T)$, so we have a constant $C_{\partial\Omega} < \infty$ independent of $t$ such that
\[
\left|\int_{\partial\Omega} \mathcal{B}(g(t)) \, d\sigma_t\right| \le C_{\partial\Omega} \qquad \text{for all } t \in [t_1, T). \tag{2.18}
\]
Combining $0 \le \phi \le 1$, $R^2 \ge 0$, (2.10), (2.14), (2.17), and (2.18), we have
\[
\begin{aligned}
\int_\Omega \phi |\operatorname{Rm}|^2 \, d\mu_t
&\le \int_\Omega |\operatorname{Rm}|^2 \, d\mu_t \\
&= 32\pi^2 \chi(\Omega) - 32\pi^2 \int_{\partial\Omega} \mathcal{B}(g(t)) \, d\sigma_t + 4\int_\Omega |\operatorname{Ric}|^2 \, d\mu_t - \int_\Omega R^2 \, d\mu_t \\
&\le 32\pi^2\bigl(|\chi(\Omega)| + C_{\partial\Omega}\bigr) + 4\int_\Omega \phi (R + C_{\mathrm{sc}}) f \, d\mu_t + 4\int_{U_A \cap \Omega} (1 - \phi)|\operatorname{Ric}|^2 \, d\mu_t \\
&\le 32\pi^2\bigl(|\chi(\Omega)| + C_{\partial\Omega}\bigr) + 4 C_A + 4\Lambda_0 F_\Omega(t).
\end{aligned} \tag{2.19}
\]

Substituting (2.19) into (2.16) and setting $C_1 := 17 C_A + 128\pi^2(|\chi(\Omega)| + C_{\partial\Omega})$ and $C_2 := R_- + 16\Lambda_0$, we have
\[
F_\Omega'(t) + \int_\Omega \phi f^2 \, d\mu_t \le C_1 + C_2 F_\Omega(t) \qquad \text{for all } t \in [t_1, T). \tag{2.20}
\]
Applying Gronwall's inequality on $[t_1, T)$, we have
\[
\sup_{t \in [t_1, T)} F_\Omega(t) \le \bigl(F_\Omega(t_1) + C_1 T\bigr) e^{C_2 T} < \infty.
\]
Integrating (2.20) over $[t_1, T)$, we have $\int_{t_1}^T \int_\Omega \phi f^2 \, d\mu_t \, dt < \infty$. Since $|\operatorname{Ric}|^4 = (R + C_{\mathrm{sc}})^2 f^2 \le \Lambda_0^2 f^2$ by (2.10), we deduce the second bound in (2.9). Finally, substituting $\sup_{t \in [t_1, T)} F_\Omega(t) < \infty$ into (2.19), we have $\sup_{t \in [t_1, T)} \int_\Omega |\operatorname{Rm}(g(t))|^2 \, d\mu_t < \infty$, which proves Theorems 2.2 and 1.3.
\end{proof}

\section{Bubble-Tree Elimination and Proof of Theorem 1.1}

With Theorem 1.3 established, the interior core $\Omega_0 := \Omega \setminus \overline{U_A}$ inherits uniform local $L^2$-curvature and space-time $L^4$-Ricci bounds together with smooth convergence on the surrounding collar $U_A$. For a fixed small cap $l_0 > 0$, define the spatial curvature radius
\[
l_g(x, t) := \sup \Bigl\{ 0 < r \le l_0 : \sup_{B_{g(t)}(x, r)} |\operatorname{Rm}(g(t))| \le r^{-2} \Bigr\}.
\]
By Proposition~B.3 in Appendix~B, $l_g$ satisfies uniform short-time ball inclusion, two-sided persistence over intervals of duration $c_{\mathrm{per}} l_g^2$, and derivative bounds $|\nabla^k \operatorname{Rm}| \le C_k l_g^{-2-k}$ and $|\nabla^k \operatorname{Ric}| \le C_k l_g^{-1-k}$ throughout $\Omega_0 \times [t_2, T)$, with no boundary loss.

On closed four-manifolds, \cite{Ope26a,Ope26b} rule out an isolated curvature-concentration point by comparing two scales. The outermost nonflat bubble scale $a(t)$ must change by a definite factor across a rescaled buffered time interval $[0, 1]$. On the other hand, gluing an intrinsic asymptotically locally Euclidean exterior extension onto the controlled neck collar allows us to apply the renormalized Einstein--Hilbert functional and the static tree inequality \cite[Theorem 2.2]{Ope26b}, which forces the root space-time Ricci energy $K_i$ to vanish and makes the pointed root limits at $t = 0$ and $t = 1$ isometric. Since every step takes place inside shrinking physical neighborhoods of the concentration locus, the argument localizes to buffered smooth four-manifold cores.

\begin{theorem}[Localized bubble-tree elimination on smooth four-manifold cores]
Let $(\widetilde{U}, \tilde{g}(t))_{t \in [t_0, T)}$ be a smooth four-dimensional Ricci flow on a precompact open four-manifold $\widetilde{U}$ with nested precompact open subcores $\widetilde{U}_0 \Subset \widetilde{U}_1 \Subset \widetilde{U}_2 \Subset \widetilde{\Omega}_0 \Subset \widetilde{U}$ and an open boundary collar $\widetilde{A} := \widetilde{U} \setminus \overline{\widetilde{\Omega}}_0$. Suppose that:
\begin{enumerate}
\item $|R(\tilde{g}(t))| \le C_R$ on $\widetilde{U} \times [t_0, T)$, $\tilde{g}(t) \to \tilde{g}_T$ smoothly in $C^\infty$ on $\widetilde{A} \cup (\widetilde{U}_1 \setminus \widetilde{U}_0)$ as $t \uparrow T$, and the buffer distances $\operatorname{dist}_{\tilde{g}(t)}(\widetilde{U}_0, \partial\widetilde{U}_1)$, $\operatorname{dist}_{\tilde{g}(t)}(\widetilde{U}_1, \partial\widetilde{U}_2)$, and $\operatorname{dist}_{\tilde{g}(t)}(\widetilde{U}_2, \partial\widetilde{\Omega}_0)$ are uniformly bounded below by $\delta_1 > 0$ on $[t_0, T)$;
\item $\sup_{t \in [t_0, T)} \int_{\widetilde{U}} |\widetilde{\operatorname{Rm}}|^2\,d\mu_{\tilde{g}(t)} < \infty$ and $\int_{t_0}^T \int_{\widetilde{\Omega}_0} |\widetilde{\operatorname{Ric}}|^4\,d\mu_{\tilde{g}(t)}\,dt < \infty$;
\item uniform two-sided volume bounds $c r^4 \le \operatorname{Vol}_{\tilde{g}(t)}(B_{\tilde{g}(t)}(y, r)) \le C r^4$, short-time ball inclusions $B_{\tilde{g}(s_1)}(y, c r) \subset B_{\tilde{g}(s_2)}(y, C r)$ ($|s_1 - s_2| \le c r^2$), two-sided time persistence of the spatial curvature radius $l_{\tilde{g}}(y, t)$, and derivative bounds $|\nabla^k \widetilde{\operatorname{Rm}}| \le C_k l_{\tilde{g}}^{-2-k}$ and $|\nabla^k \widetilde{\operatorname{Ric}}| \le C_k l_{\tilde{g}}^{-1-k}$ hold throughout $\widetilde{\Omega}_0 \times [t_0, T)$;
\item the intrinsic distances $d_{\tilde{g}(t)}$ of $(\widetilde{U}, \tilde{g}(t))$ restricted to $\overline{\widetilde{U}}_1 \times \overline{\widetilde{U}}_1$ (where every minimizing segment between points of $\overline{\widetilde{U}}_1$ remains strictly inside $\widetilde{U}_2$, e.g. by taking the radius of $\widetilde{U}_1$ below one-third that of $\widetilde{U}_2$) converge uniformly as $t \uparrow T$ to a continuous pseudodistance $\tilde{d}_T$ whose metric quotient $(\overline{\widetilde{U}}_1 / \{\tilde{d}_T = 0\}, \tilde{d}_T)$ contains at most one singular point $\tilde{p}$ with compact preimage fiber $\widetilde{K}_{\tilde{p}} \Subset \widetilde{U}_0$, and $\tilde{g}(t) \to \tilde{g}_T$ smoothly on compact subsets of $\overline{\widetilde{U}}_1 \setminus \widetilde{K}_{\tilde{p}}$.

\end{enumerate}
Then no curvature concentration occurs on $\widetilde{K}_{\tilde{p}}$: $\inf_{\widetilde{U}_0 \times [t_0, T)} l_{\tilde{g}} > 0$, and $\tilde{g}(t)$ converges smoothly throughout $\widetilde{U}_1$ as $t \uparrow T$.
\end{theorem}

We verify that the bad-set covering, ambient distance convergence, quotient identification with $M_T$, outermost scale $a(t)$, and functional contraction of \cite{Ope26a,Ope26b} act strictly inside $\widetilde{U}_0 \Subset \widetilde{U}_1 \Subset \widetilde{U}_2 \Subset \widetilde{\Omega}_0$, and complete the proof of Theorem~3.1, in Appendix~C (Lemmas~C.1--C.2 and Proposition~C.3). Taking Theorem~3.1 for now, we prove Theorem~1.1.

\begin{proof}[Proof of Theorem 1.1]
\emph{Absence of singular points in $K_\delta$ and uniform curvature bound.}
Fix $\delta \in (0, 1)$, and set $r_1 := (1 - \delta/2) r_0$ and $r_2 := (1 - \delta/4) r_0 < r_0$. Define the closed metric ball
\[
K_\delta := \{ y \in M_T : d_{M_T}(\bar{x}_0, y) \le r_1 \}.
\]
By Theorem 1.3 (Propositions B.2 and B.3 and Theorem 2.2) with $(r_1, r_2)$, there exist a smooth compact domain $\Omega_\delta \subset M^4$, a regular collar $U_{A_\delta} \subset M^4$, and an interior core $\Omega_{\delta, 0} := \Omega_\delta \setminus \overline{U_{A_\delta}}$ satisfying the local curvature-energy and curvature-radius bounds of Theorem 2.2 and Proposition B.3. Suppose for contradiction that there is a singular point $p \in \mathcal{S}_T \cap K_\delta$. As in Appendix C.1 and Lemma C.2(2), we isolate its compact singular fiber $K_p$ inside nested buffered cores $U_0 \Subset U_1 \Subset U_2 \Subset \Omega_{\delta, 0} \Subset \Omega_\delta$, choosing the radius of $U_1$ below one-third that of $U_2$ so intrinsic distances of $\Omega_\delta$ match ambient $M^4$-distances on $\overline{U}_1 \times \overline{U}_1$. By Theorem 3.1, we have uniform curvature bounds and smooth convergence on $U_1 \supset K_p$. Contracting any approximating sequence in $U_1$ by $W_1$-monotonicity, we find $p \in \mathcal{R}_T$, a contradiction. Thus
\[
K_\delta \subset \mathcal{R}_T. \tag{3.1}
\]

Since $K_\delta$ is compact (Lemma B.1(3)) and lies in $\mathcal{R}_T$, we cover $K_\delta$ by finitely many smooth regular charts. We thus have an open set $U_\delta \subset M^4$ on which $g(t) \to g_T$ smoothly and $\iota|_{U_\delta} : U_\delta \to \iota(U_\delta) \subset M_T$ is an injective local isometry, hence a homeomorphism onto an open neighborhood of $K_\delta$ in $M_T$ (\cite[Lemma 2.35]{Bam20c}). In particular, $\bar{x}_0 \in K_\delta \subset \mathcal{R}_T$. From Lemma B.1(1) and the regular-chart $W_1$-estimate \cite[Proposition 9.5]{Bam20a}, we have $\bar{x}_0 = \iota(x_0)$ with $x_0 \in U_\delta$. Set $\widetilde{K}_\delta := (\iota|_{U_\delta})^{-1}(K_\delta) \subset U_\delta$. Since $\{d_{M_T}(\bar{x}_0, \cdot) < r_1\}$ lies in the interior of $K_\delta$ in any metric space, every $z \in \partial_{M_T} K_\delta$ satisfies $d_{M_T}(\bar{x}_0, z) = r_1$, so $\iota(\partial \widetilde{K}_\delta) = \partial_{M_T} K_\delta \subset \{ z \in M_T : d_{M_T}(\bar{x}_0, z) = r_1 \}$. Pick $\eta_\delta > 0$ with $(1 + \eta_\delta)^{-1}(1 - \delta/2) > 1 - \delta$. Then there exists $t_\delta \in [0, T)$ such that for all $t \in [t_\delta, T)$,
\[
(1 + \eta_\delta)^{-2} g_T \le g(t) \le (1 + \eta_\delta)^2 g_T \quad \text{and} \quad |\operatorname{Rm}(g(t))| \le M_\delta \qquad \text{on } \widetilde{K}_\delta. \tag{3.2}
\]

We claim that $B_{g(t)}(x_0, (1-\delta)r_0) \subset \widetilde{K}_\delta$ for every $t \in [t_\delta, T)$. Take $y \in B_{g(t)}(x_0, (1-\delta)r_0)$ and a unit-speed minimizing $g(t)$-geodesic $\sigma : [0, L] \to M^4$ from $x_0$ to $y$, of length $L < (1-\delta)r_0$. If $\sigma$ leaves the interior of $\widetilde{K}_\delta$, let $s_1 \in (0, L]$ be the first parameter with $\sigma(s_1) \in \partial \widetilde{K}_\delta$, so $\sigma([0, s_1]) \subset \widetilde{K}_\delta$. We subdivide $[0, s_1]$ finely so that each subsegment lies in one local-isometry chart of $\iota|_{U_\delta}$ and apply the triangle inequality in $(M_T, d_{M_T})$. Then we have $d_{M_T}(\bar{x}_0, \iota(\sigma(s_1))) \le \operatorname{Length}_{g_T}(\sigma|_{[0, s_1]})$, and by (3.2),
\[
\begin{aligned}
L &\ge s_1 = \operatorname{Length}_{g(t)}(\sigma|_{[0, s_1]}) \ge (1 + \eta_\delta)^{-1} \operatorname{Length}_{g_T}(\sigma|_{[0, s_1]}) \\
&\ge (1 + \eta_\delta)^{-1} d_{M_T}(\bar{x}_0, \iota(\sigma(s_1))) = (1 + \eta_\delta)^{-1} r_1 > (1 - \delta) r_0,
\end{aligned}
\]
a contradiction. Hence $B_{g(t)}(x_0, (1-\delta)r_0) \subset \widetilde{K}_\delta$ for all $t \in [t_\delta, T)$. Combining (3.2) with the curvature bound on $[0, t_\delta]$ (global on $[0, t_\delta]$ for complete noncompact flows, or by compactness on closed manifolds), we have $\sup_{t \in [0, T)} \sup_{y \in B_{g(t)}(x_0, (1-\delta)r_0)} |\operatorname{Rm}(g(t))(y)| < \infty$.

\emph{Identification of $\Sigma_{\operatorname{Rm}}$ and $\Sigma_R$.}
Suppose $x_0 \notin \Sigma_{\operatorname{Rm}}$. Then $|\operatorname{Rm}(g(t))|$ stays uniformly bounded on some open neighborhood $U \ni x_0$ over $[0, T)$, so $g(t)$ is uniformly equivalent to $g(0)$ on a smaller precompact neighborhood $U' \Subset U$ of $x_0$. Hence $B_{g(t)}(x_0, \rho) \subset U$ for small $\rho > 0$ and all $t \in [0, T)$. We therefore have $\sup_{t \in [0, T)} \sup_{y \in B_{g(t)}(x_0, \rho)} R(g(t))(y) \le 4\sup_{U \times [0, T)} |\operatorname{Rm}| < \infty$, so $x_0 \notin \Sigma_R$.

In the other direction, assume $x_0 \notin \Sigma_R$. Then there exist $\rho > 0$, $t_0 \in [0, T)$, and $R_0' < \infty$ with $\sup_{t \in [t_0, T)} \sup_{y \in B_{g(t)}(x_0, \rho)} R(g(t))(y) \le R_0'$. Enlarging $R_0'$ over the compact interval $[0, t_0]$ using (1.2), we have $\sup_{t \in [0, T)} \sup_{y \in B_{g(t)}(x_0, \rho)} R(g(t))(y) < \infty$. By the local curvature bound proved above with $r_0 = \rho$, we have smooth convergence on an open neighborhood of $x_0$ as $t \uparrow T$, so $x_0 \notin \Sigma_{\operatorname{Rm}}$. Thus $\Sigma_{\operatorname{Rm}} = \Sigma_R$, proving Theorem 1.1.
\end{proof}

\section{Proof of Theorem 1.2}

We now deduce Theorem 1.2 from Theorem 1.1 via pointed Cheeger--Gromov compactness, a direct transfer of Perelman's $\nu$-functional to the limit flow, and forward pseudolocality.

\begin{proof}[Proof of Theorem 1.2] Let $(M^4, g(t))$, $t \in [0, T)$, be a smooth complete noncompact four-dimensional Ricci flow with bounded curvature on $[0, s]$ for every $s \in (0, T)$ and global initial Perelman entropy $\nu[g(0), 2T] \ge -A$. By Lemma A.1, this entropy bound holds automatically whenever $(M^4, g(0))$ has bounded initial geometry, or whenever $\operatorname{Ric}(g(0)) \ge -K$ with uniform local initial Perelman entropy. Suppose further that
\[
\sup_{M^4 \times [0, T)} R(g(t)) \le R_0 < \infty. \tag{4.1}
\]
By Chen's unconditional lower bound \cite[Corollary 2.3(i)]{Che09}, $R(g(t)) \ge -2/t \ge -8/T$ on $M^4 \times [T/4, T)$ (and $R(g(t)) \ge \min\{\inf_{M^4} R(g(0)), 0\} > -\infty$ on $M^4 \times [0, T)$ by (1.2)).

We claim that
\[
\sup_{M^4 \times [0, T)} |\operatorname{Rm}(g(t))| < \infty. \tag{4.2}
\]
Suppose for contradiction that (4.2) fails. Since $\sup_{M^4 \times [0, s]} |\operatorname{Rm}(g(t))| < \infty$ for every $s < T$, there exists a sequence of spacetime points $(x_k, t_k) \in M^4 \times [T/2, T)$ such that
\[
t_k \uparrow T \qquad \text{and} \qquad |\operatorname{Rm}(g(t_k))(x_k)| \longrightarrow \infty \qquad (k \to \infty). \tag{4.3}
\]
Here $M^4$ may have infinite volume and infinite topology, and $\{x_k\}$ may escape to spatial infinity.

\emph{Noncollapsing and Cheeger--Gromov extraction.} For each fixed $s \in (T/2, T)$, set $K_s := \sup_{M^4 \times [T/4, s]} |\operatorname{Rm}(g(t))| < \infty$. By Shi's local derivative estimates on $[T/4, s]$, we have uniform bounds on every covariant derivative of curvature on $M^4 \times [T/2, s]$:
\[
\sup_{M^4 \times [T/2, s]} |\nabla^m \operatorname{Rm}(g(t))| \le C(m, K_s, T) < \infty \qquad \forall\, m \ge 0. \tag{4.4}
\]
Set $r_s := \min\{\sqrt{T/4}, (1 + |R_0|)^{-1/2}, (1 + K_s)^{-1/2}\} > 0$. By \cite[Theorem 6.1]{Bam20a} and \cite[Appendix A]{Bam21} (under bounded curvature on $[0, s]$), together with the pointed Nash entropy bound $\mathcal{N}_{x, t}(r_s^2) \ge \nu[g(0), 2T] \ge -A$, for every $(x, t) \in M^4 \times [T/2, s]$ we have
\[
\operatorname{Vol}_{g(t)}\big(B_{g(t)}(x, r_s)\big) \ge c\, e^{-A} r_s^4 > 0. \tag{4.5}
\]
Combining $|\operatorname{Rm}| \le K_s$ with (4.5) in the Cheeger--Gromov--Taylor injectivity radius estimate, we have
\[
\inf_{(x, t) \in M^4 \times [T/2, s]} \operatorname{inj}_{g(t)}(x) \ge i_s > 0. \tag{4.6}
\]

Now choose a strictly increasing sequence of times $s_m := T - 2^{-m}(T/2) \uparrow T$ ($m \ge 1$). For each $m$, the pointed complete four-dimensional Ricci flows $(M^4, g(t), x_k)_{t \in [T/2, s_m]}$ satisfy (4.4) and (4.6) uniformly in $k$. By Hamilton's compactness theorem \cite{Ham95a} on $[T/2, s_m]$ and diagonal extraction over $m \ge 1$, a subsequence converges to a smooth complete pointed four-dimensional Ricci flow $(M_\infty^4, g_\infty(t), x_\infty)_{t \in [T/2, T)}$. More precisely, there exist a precompact open exhaustion $U_1 \Subset U_2 \Subset \dots$ of $M_\infty^4$ with $x_\infty \in U_1$ and smooth embeddings $\psi_{k, m} : U_m \to M^4$ with $\psi_{k, m}(x_\infty) = x_k$ such that for every fixed $m \ge 1$,
\[
\psi_{k, m}^* g(t) \longrightarrow g_\infty(t) \qquad \text{in } C^\infty(U_m \times [T/2, s_m]) \quad \text{as } k \to \infty. \tag{4.7}
\]
By (4.1), (4.4), and (4.7), each time slice of $(M_\infty^4, g_\infty(t))_{t \in [T/2, T)}$ is complete, the curvature obeys $\sup_{M_\infty^4 \times [T/2, s]} |\operatorname{Rm}(g_\infty(t))| \le K_s < \infty$ on every compact subinterval $[T/2, s] \subset [T/2, T)$, and
\[
\sup_{M_\infty^4 \times [T/2, T)} R(g_\infty(t)) \le R_0. \tag{4.8}
\]

\emph{Perelman entropy of the limit flow.} We next verify that the time-shifted limit flow $\tilde{g}_\infty(s) := g_\infty(T/2 + s)$, $s \in [0, T/2)$, satisfies the global initial Perelman entropy lower bound
\[
\nu\big[\tilde{g}_\infty(0),\, 2(T/2)\big] = \nu\big[g_\infty(T/2),\, T\big] \ge -A. \tag{4.9}
\]
Fix $\tau \in (0, T]$ and a nonnegative test function $u \in C_c^\infty(M_\infty^4)$ with $\int_{M_\infty^4} u^2 \, d\mu_{g_\infty(T/2)} = 1$. Pick $m \ge 1$ large enough that $\operatorname{supp}(u) \Subset U_m$. For each $k$, push $u$ forward to $w_k := u \circ \psi_{k, m}^{-1} \in C_c^\infty(M^4)$, extended by zero outside $\psi_{k, m}(U_m)$, and set
\[
Z_k := \int_{M^4} w_k^2 \, d\mu_{g(T/2)} = \int_{U_m} u^2 \, d\mu_{\psi_{k, m}^* g(T/2)}, \qquad v_k := Z_k^{-1/2} w_k \in C_c^\infty(M^4).
\]
By smooth convergence (4.7) on $\operatorname{supp}(u) \subset U_m$, we have $Z_k \to 1$ as $k \to \infty$, so Perelman's $\mathcal{W}$-functional converges:
\[
\begin{aligned}
\mathcal{W}\big(g(T/2),\, v_k,\, \tau\big)
&= \int_{U_m} \Bigl[\tau\big(4|\nabla_{\psi_{k, m}^* g(T/2)} \tilde{v}_k|^2 + R(\psi_{k, m}^* g(T/2)) \tilde{v}_k^2\big) - \tilde{v}_k^2 \log \tilde{v}_k^2\Bigr] d\mu_{\psi_{k, m}^* g(T/2)} \\
&\qquad - 4 - 2\log(4\pi\tau)
\longrightarrow \mathcal{W}\big(g_\infty(T/2),\, u,\, \tau\big) \qquad (k \to \infty),
\end{aligned}
\tag{4.10}
\]
where $\tilde{v}_k := Z_k^{-1/2} u$. Since $(M^4, g(t))$ is complete with bounded curvature on $[0, T/2]$, we have monotonicity of $\nu$ along $[0, T/2]$ by Lemma A.1(2). Since $\tau \in (0, T]$ implies $\tau + T/2 \le 3T/2 < 2T$, for every $k$ we have
\[
\mathcal{W}\big(g(T/2),\, v_k,\, \tau\big) \ge \nu\big[g(T/2),\, \tau\big] \ge \nu\big[g(0),\, \tau + T/2\big] \ge \nu\big[g(0),\, 2T\big] \ge -A. \tag{4.11}
\]
From (4.10) and (4.11), we have $\mathcal{W}(g_\infty(T/2), u, \tau) \ge -A$. Taking the infimum over all nonnegative normalized $u \in C_c^\infty(M_\infty^4)$ and all $\tau \in (0, T]$, we prove (4.9).

\emph{Pseudolocality contradiction and smooth extension.} The shifted complete four-dimensional Ricci flow $(M_\infty^4, \tilde{g}_\infty(s))_{s \in [0, T/2)}$ has bounded curvature on compact subintervals $[0, s'] \subset [0, T/2)$, satisfies the initial Perelman entropy bound (4.9) ($\nu[\tilde{g}_\infty(0), 2(T/2)] \ge -A$), and satisfies (4.8) on $M_\infty^4 \times [0, T/2)$. Applying Theorem 1.1 at $x_\infty$ with $r_0 = 1$ and $\delta = 1/2$, we find a constant $\Lambda_\infty \ge 1$ such that
\[
\sup_{t \in [T/2, T)} \sup_{y \in B_{g_\infty(t)}(x_\infty, 1/2)} |\operatorname{Rm}(g_\infty(t))(y)| \le \Lambda_\infty. \tag{4.12}
\]
By Lemma A.3(1) applied to $(M_\infty^4, \tilde{g}_\infty)$ (using $R \le R_0$ and $\nu[\tilde{g}_\infty(0), T] \ge -A$), balls inside $B_{g_\infty(t)}(x_\infty, 1/2)$ satisfy uniform volume lower bounds. By Cheeger--Gromov--Taylor's local injectivity radius theorem, there exists $i_\infty \in (0, 1/16)$ such that for all $t \in [3T/4, T)$,
\[
\operatorname{Ric}_{g_\infty(t)} \ge -4 \Lambda_\infty \quad \text{and} \quad \operatorname{inj}_{g_\infty(t)} \ge i_\infty \qquad \text{on } B_{g_\infty(t)}(x_\infty, 1/4). \tag{4.13}
\]
Since $i_\infty < 1/16$, all short geodesic loops and exponential balls tested in (4.15) stay inside the smooth convergence region $B_{g_\infty(t_*)}(x_\infty, 1/4)$.

Let $\tau_0 := \tau_0(4, 1) > 0$ be the constant in Huang--Peng's complete-flow local pseudolocality theorem \cite[Corollary 5.4]{HP26} with $\alpha = 1$, and fix a single late time
\[
t_* \in \left(\max\left\{\frac{3T}{4},\; T - \frac{1}{2}\tau_0 \min\left\{\frac{1}{64},\; \frac{i_\infty^2}{4},\; \frac{1}{8 \Lambda_\infty}\right\}\right\},\; T\right). \tag{4.14}
\]
Choose $m \ge 1$ large enough that $s_m > t_*$ and $\overline{B_{g_\infty(t_*)}(x_\infty, 1/4)} \Subset U_m$. By (4.7) on $U_m$ at the fixed time $t_* < T$ and (4.13), for all large $k$ we have
\[
\operatorname{Ric}_{g(t_*)} \ge -8 \Lambda_\infty \quad \text{and} \quad \operatorname{inj}_{g(t_*)} \ge \frac{i_\infty}{2} \qquad \text{on } B_{g(t_*)}(x_k, 1/8). \tag{4.15}
\]
We apply \cite[Corollary 5.4]{HP26} to $(M^4, g(t))$ starting at $t_*$ with center $x_k$, $r = 1/8$, $i_0 = i_\infty / 2$, and $K = 8 \Lambda_\infty$. By (4.14), its lifetime obeys $\widehat{T} = \tau_0 \min\{1/64, i_\infty^2/4, (8\Lambda_\infty)^{-1}\} > T - t_*$, so for every $t \in [(t_* + T)/2, T)$,
\[
|\operatorname{Rm}(g(t))(x_k)| \le \frac{1}{t - t_*} \le \frac{2}{T - t_*}
\]
for all large $k$. Since $t_k \uparrow T$, we have $t_k \in [(t_* + T)/2, T)$ for all large $k$, which contradicts (4.3).

We thus have the uniform global curvature bound (4.2). From Shi's derivative estimates on $[T/2, T)$, we have uniform bounds on $|\nabla^m \operatorname{Rm}(g(t))|$ on $M^4 \times [T/2, T)$ for every $m \ge 0$. Since $\partial_t g = -2 \operatorname{Ric}$, the metrics $g(t)$ are uniformly equivalent to $g(T/2)$ on $M^4 \times [T/2, T)$ and converge in $C^\infty_{\mathrm{loc}}(M^4)$ as $t \uparrow T$ to a complete smooth Riemannian metric $g_T$ with bounded curvature and bounded curvature derivatives of all orders.

By Shi's short-time existence theorem \cite{Shi89} for complete bounded-curvature Ricci flows with initial metric $(M^4, g_T)$, there exists a smooth complete bounded-curvature Ricci flow $\bar{g}(t)$ on $M^4 \times [T, T + \varepsilon)$ for some $\varepsilon > 0$ with $\bar{g}(T) = g_T$. Both $g(t)$ and all its time derivatives $\partial_t^m g(t)$ converge uniformly on compact sets as $t \uparrow T$ to the curvature-polynomial expressions of $g_T$, matching the right-hand time derivatives $\partial_t^m \bar{g}(T^+)$ from the Ricci flow equation. Concatenating $g(t)$ and $\bar{g}(t)$, we extend $g(t)$ smoothly to a complete Ricci flow on $M^4 \times [0, T + \varepsilon)$ with bounded curvature on compact subintervals, proving Theorem 1.2.
\end{proof}

\section{Discussion}

From Theorems~1.1--1.3, we see that scalar-curvature control in dimension four is local. Once we prove local discreteness of $\mathcal{S}_T$ via static flat orbifold tangent cones and complete-flow forward pseudolocality (Theorem~2.1), we no longer need global closed-manifold Chern--Gauss--Bonnet. Instead we enclose the bounded-scalar core inside a smooth regular collar $U_A$, bound $\int_{\partial\Omega}\mathcal{B}\,d\sigma_t$ uniformly (Theorem~2.2), and restrict the bubble-tree argument to the interior. By the same method, we prove smooth extension for complete noncompact flows of arbitrary topology (Theorem~1.2). Closed four-orbifolds with isolated quotient singularities are treated in a separate companion paper.

\medskip
\noindent\textbf{Open Question 5.1.} Under the local hypotheses of Theorem~1.1, does $R(g(t)) \le R_0$ on $B_{g(t)}(x_0, r_0) \times [0, T)$ still force uniform curvature bounds if the global initial entropy assumption $\nu[g(0), 2T] \ge -A$ is relaxed to a local initial entropy bound $\nu(B_{g(0)}(x_0, 2r_0), g(0), 2T) \ge -A$ on a complete noncompact flow whose geometry may degenerate at infinity?

\medskip
\noindent\textbf{Open Question 5.2.} Under the local hypotheses of Theorem~1.1, does there exist an explicit a priori curvature bound $|\operatorname{Rm}(g(t))| \le C(R_0, r_0, A, T, \delta)$ on $B_{g(t)}(x_0, (1-\delta)r_0) \times [T/2, T)$ depending only on the local scalar bound, initial entropy, and time scale, independent of the qualitative bounded-curvature hypothesis on $[0, s]$?

\appendix

\section{Local Entropy and Barrier Estimates}

Throughout Section 2 and Appendices A and B, let $(M^4, g(t))$, $t \in [0, T)$ with $0 < T < \infty$, be a smooth four-dimensional Ricci flow ($\partial_t g = -2\operatorname{Ric}_g$) with complete time-slices. Whenever $M^4$ is noncompact, we assume that curvature stays bounded on every compact time-interval $[0, s]$ ($0 \le s < T$):
\[
\sup_{M^4 \times [0, s]} |\operatorname{Rm}(g(t))| < \infty \qquad \text{for every } s \in [0, T). \tag{A.1}
\]
We also assume finite global Perelman $\nu$-entropy up to scale $2T$:
\[
\nu[g(0), 2T] := \inf_{0 < \tau \le 2T} \mu(M^4, g(0), \tau) \ge -A > -\infty. \tag{A.2}
\]
For an open subset $U \subseteq M^4$ and $\tau > 0$, recall Perelman's localized $\mu$-functional
\[
\mu(U, g, \tau) := \inf \left\{ \mathcal{W}(U, g, u, \tau) : u \in C_c^\infty(U),\; u \ge 0,\; \int_U u^2 \, d\mu_g = 1 \right\},
\]
where
\[
\mathcal{W}(U, g, u, \tau) := \int_U \left( \tau \bigl(4|\nabla u|_g^2 + R_g u^2\bigr) - u^2 \log(u^2) \right) d\mu_g - 4 - 2\log(4\pi\tau),
\]
and $\nu(U, g, \tau_0) := \inf_{0 < \tau \le \tau_0} \mu(U, g, \tau)$. This agrees with (1.3)--(1.4) and the conventions of Perelman \cite{Per02}, Wang \cite{Wan18,Wan20}, and Huang--Peng \cite{HP26}.

We assume that there exist $x_0 \in M^4$, $r_0 > 0$, and $R_0 \ge 1$ (replacing $R_0$ by $\max\{R_0, 1\}$ if necessary) such that the scalar curvature obeys the purely local upper bound
\[
\sup_{t \in [0, T)} \sup_{x \in B_{g(t)}(x_0, r_0)} R(g(t))(x) \le R_0 < \infty. \tag{A.3}
\]
By Chen's unconditional scalar curvature lower bound \cite[Corollary 2.3(i)]{Che09}, every smooth complete Ricci flow $(M^4, g(t))$ on $[0, T)$ satisfies
\[
R(g(t))(x) \ge -\frac{2}{t} \qquad \text{for all } (x, t) \in M^4 \times (0, T). \tag{A.4}
\]
Setting $R_- := \max\{16/T, \sup_{M^4} (-R(g(0)))_+\}$ (finite by (A.1)), we have $R(g(t)) \ge -R_-$ globally on $M^4 \times [0, T)$ and in particular on $M^4 \times [T/8, T)$.

We first record sufficient conditions ensuring (A.2) on a complete Riemannian four-manifold, together with complete-flow monotonicity of the $\nu$-functional on bounded-curvature slabs.

\goodbreak
\begin{lemma}[IMS local-to-global Perelman entropy and complete-flow monotonicity]\leavevmode\nopagebreak
\begin{enumerate}
\item Let $(M^4, g_0)$ be a smooth complete Riemannian four-manifold and let $T > 0$. Suppose that there exist $r_1 > 0$, $K \ge 0$, and $A_0 < \infty$ such that
\[
\operatorname{Ric}_{g_0} \ge -K g_0 \quad \text{on } M^4, \qquad \inf_{x \in M^4} \nu\bigl(B_{g_0}(x, r_1), g_0, 2T\bigr) \ge -A_0. \tag{A.5}
\]
Then there exists a constant $A = A(r_1, K, T, A_0) < \infty$ such that $\nu[g_0, 2T] \ge -A$. In particular, (A.2) holds automatically whenever $(M^4, g_0)$ is closed, whenever $(M^4, g_0)$ has bounded geometry ($\sup |\operatorname{Rm}_{g_0}| < \infty$ and $\operatorname{inj}(M^4, g_0) > 0$), or whenever (A.5) holds.
\item If $(M^4, g(t))_{t \in [0, T)}$ is a smooth complete Ricci flow satisfying (A.1), then for every $0 \le s_1 < s_2 < T$ and every $\tau_0 > 0$,
\[
\nu[g(s_2), \tau_0] \ge \nu[g(s_1), \tau_0 + s_2 - s_1]. \tag{A.6}
\]
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), let $\{p_i\}_{i \in I}$ be a maximal $(r_1/4)$-separated subset of $(M^4, g_0)$. Then the balls $B_i := B_{g_0}(p_i, r_1/2)$ cover $M^4$, while the balls $B_{g_0}(p_i, r_1/8)$ are pairwise disjoint. For any $x \in M^4$, every $p_i$ with $x \in B_{g_0}(p_i, r_1)$ satisfies $B_{g_0}(p_i, r_1/8) \subset B_{g_0}(x, 9r_1/8)$ and $B_{g_0}(x, 9r_1/8) \subset B_{g_0}(p_i, 17r_1/8)$. By the Bishop--Gromov volume comparison theorem under $\operatorname{Ric}_{g_0} \ge -K g_0$, the covering multiplicity of the enlarged family $\{B_{g_0}(p_i, r_1)\}_{i \in I}$ is uniformly bounded by a constant
\[
N_{\mathrm{ov}} = N_{\mathrm{ov}}(r_1, K) := \frac{V_{-K}^4(17 r_1 / 8)}{V_{-K}^4(r_1 / 8)} < \infty,
\]
where $V_{-K}^4(r)$ denotes the volume of a geodesic $r$-ball in the four-dimensional space form of constant curvature $-K/3$.

For each $i \in I$, pick a Lipschitz cutoff $\eta_i$ transitioning linearly from $1$ to $0$ on the shell $[r_1/2, 3r_1/4]$ around $p_i$, so that $0 \le \eta_i \le 1$, $\eta_i \equiv 1$ on $B_i$, $\operatorname{supp} \eta_i \Subset B_{g_0}(p_i, r_1)$, and $|\nabla \eta_i|_{g_0} \le 8/r_1$. Since $S := \sum_{j \in I} \eta_j^2 \ge 1$ everywhere and at most $N_{\mathrm{ov}}$ terms are nonzero at each point, the functions
\[
\phi_i := \frac{\eta_i}{S^{1/2}}
\]
form a locally finite quadratic partition of unity ($\sum_{i \in I} \phi_i^2 \equiv 1$) with $\operatorname{supp} \phi_i \Subset B_{g_0}(p_i, r_1)$ and the exact gradient identity
\[
\sum_{i \in I} |\nabla \phi_i|_{g_0}^2 = \frac{1}{S}\sum_{i \in I} |\nabla \eta_i|_{g_0}^2 - \frac{1}{S^2}\Bigl|\sum_{j \in I} \eta_j \nabla \eta_j\Bigr|_{g_0}^2 \le \sum_{i \in I} |\nabla \eta_i|_{g_0}^2 \le C_1(r_1, K) := \frac{64 N_{\mathrm{ov}}}{r_1^2}.
\]

Fix any $\tau \in (0, 2T]$ and any nonnegative $u \in C_c^\infty(M^4)$ with $\int_{M^4} u^2 \, d\mu_{g_0} = 1$. Set $u_i := \phi_i u$ and $a_i := \int_{M^4} u_i^2 \, d\mu_{g_0}$. Then $a_i \ge 0$, only finitely many $a_i$ are nonzero, and $\sum_{i \in I} a_i = 1$. By the IMS localization identity,
\[
\int_{M^4} |\nabla u|^2 \, d\mu_{g_0} = \sum_{i \in I} \int_{M^4} |\nabla u_i|^2 \, d\mu_{g_0} - \sum_{i \in I} \int_{M^4} |\nabla \phi_i|^2 u^2 \, d\mu_{g_0}.
\]
Since at most $N_{\mathrm{ov}}$ weights $\phi_i^2$ are nonzero at any point, by convexity of $s \mapsto s \log s$ we have $\sum_{i \in I} \phi_i^2 \log(\phi_i^2) \ge -\log N_{\mathrm{ov}}$ pointwise. Since $-\sum_{i: a_i > 0} a_i \log a_i \ge 0$, we compute
\[
\begin{aligned}
-\int_{M^4} u^2 \log(u^2) \, d\mu_{g_0}
&= -\sum_{i: a_i > 0} \int_{M^4} u_i^2 \log\left(\frac{u_i^2}{a_i}\right) d\mu_{g_0} - \sum_{i: a_i > 0} a_i \log a_i + \int_{M^4} u^2 \sum_{i \in I} \phi_i^2 \log(\phi_i^2) \, d\mu_{g_0} \\
&\ge -\sum_{i: a_i > 0} a_i \int_{B_{g_0}(p_i, r_1)} \tilde{u}_i^2 \log(\tilde{u}_i^2) \, d\mu_{g_0} - \log N_{\mathrm{ov}},
\end{aligned}
\]
where $\tilde{u}_i := a_i^{-1/2} u_i \in W_0^{1,2}(B_{g_0}(p_i, r_1))$ has compact support in $B_{g_0}(p_i, r_1)$ and $\int \tilde{u}_i^2 \, d\mu_{g_0} = 1$. Combining these two identities with $\int_{M^4} R_{g_0} u^2 = \sum_{i: a_i > 0} a_i \int R_{g_0} \tilde{u}_i^2$, we have
\[
\begin{aligned}
\mathcal{W}(M^4, g_0, u, \tau)
&\ge \sum_{i: a_i > 0} a_i \, \mathcal{W}\bigl(B_{g_0}(p_i, r_1), g_0, \tilde{u}_i, \tau\bigr) - 4\tau C_1(r_1, K) - \log N_{\mathrm{ov}} \\
&\ge -A_0 - 8T C_1(r_1, K) - \log N_{\mathrm{ov}}.
\end{aligned}
\]
By smooth nonnegative compactly supported approximation of $\tilde{u}_i$ inside $B_{g_0}(p_i, r_1)$, we have $\mathcal{W}(B_{g_0}(p_i, r_1), g_0, \tilde{u}_i, \tau) \ge \nu(B_{g_0}(p_i, r_1), g_0, 2T) \ge -A_0$ (cf. \cite[Section 2.3]{HP26}). Taking the infimum over $u$ and $\tau \in (0, 2T]$, we have $\nu[g_0, 2T] \ge -A$. Closed manifolds satisfy (A.2) by compactness and Sobolev embedding. Manifolds with bounded geometry satisfy (A.5) by uniform local isoperimetric and initial harmonic-radius control (\cite[Lemma 3.5, (3.25)]{Wan18}; cf. \cite[Proof of Corollary 5.4]{HP26}).

For (2), fix $0 \le s_1 < s_2 < T$, $\tau \in (0, \tau_0]$, and any nonnegative $u \in C_c^\infty(M^4)$ with $\int_{M^4} u^2 \, d\mu_{g(s_2)} = 1$. On the bounded-curvature slab $[s_1, s_2]$, let $v(x, t)$ solve the conjugate heat equation $(-\partial_t - \Delta_{g(t)} + R_{g(t)}) v = 0$ with terminal datum $v(\cdot, s_2) = u^2$, formed by integrating against the conjugate heat kernel $K$. By Huang--Peng's weighted monotonicity \cite[Lemma 3.1 and Proposition 3.6]{HP26} on $[s_1, s_2]$ with constant forward weight $h \equiv 1$ ($\psi \equiv 0$, valid under the global scalar lower bound on $[s_1, s_2]$), we have
\[
\mathcal{W}\bigl(M^4, g(s_2), u, \tau\bigr) \ge \mathcal{W}\bigl(M^4, g(s_1), \sqrt{v(\cdot, s_1)}, \tau + s_2 - s_1\bigr).
\]
By \cite[Proposition 2.2]{HP26}, both the Fisher energy $\int |\nabla \sqrt{v}|^2 \, d\mu_{g(s_1)}$ and the absolute entropy $\int |v \log v| \, d\mu_{g(s_1)}$ are finite, while $R_{g(s_1)}$ is bounded on $M^4$ by (A.1). Multiply $\sqrt{v(\cdot, s_1)}$ by standard distance cutoffs $\zeta_L$ on $B_{g(s_1)}(x_0, L)$ ($|\nabla \zeta_L| \le 2/L$), normalize in $L^2$, and smooth to form $u_L \in C_c^\infty(M^4)$. Since $z^2 \log(z^2)$ is bounded on $[0, 1]$ and the exterior mass vanishes as $L \to \infty$, we have $\mathcal{W}(M^4, g(s_1), u_L, \tau + s_2 - s_1) \to \mathcal{W}(M^4, g(s_1), \sqrt{v(\cdot, s_1)}, \tau + s_2 - s_1)$. Taking the infimum over $u$ and $\tau \in (0, \tau_0]$, we prove (A.6).
\end{proof}

Next, we record the noncompact transfer of Bamler's trilogy and the local distance-distortion and spacetime-cutoff theorems of Bamler--Zhang \cite[Theorems 1.1 and 1.3]{BZ17}, keeping track of the positive-radius packing tube around the minimizing geodesic in \cite[Proof of Theorem 1.1, p. 14]{BZ17}.

\begin{proposition}[Complete noncompact local distance distortion and spacetime cutoff]
Let $(M^4, g(t))$, $t \in [0, T)$, be a smooth complete four-dimensional Ricci flow satisfying (A.1) and (A.2). Then there exist constants $\alpha \in (0, 1/16)$, $\beta_{\mathrm{pack}} \in (0, 1/2)$, and $\rho_{\mathrm{cut}} \in (0, 1)$, depending only on $A$, such that:
\begin{enumerate}
\item (Short-time local distance distortion with explicit packing tube)\emph{ }Suppose $t_0 \in (0, T)$, $0 < r \le \sqrt{t_0 / 2}$, $x, y \in M^4$, and $t \in [t_0 - \alpha r^2, \min\{t_0 + \alpha r^2, T\})$ (with $t \le t_0 + \alpha r^2$ whenever $t_0 + \alpha r^2 < T$). Let $\gamma : [0, 1] \to M^4$ be a fixed $g(t_0)$-minimizing geodesic between $x$ and $y$, and let $I_{t_0, t}$ be the closed interval between $t_0$ and $t$. Suppose that $R(g(\cdot)) \le r^{-2}$ on $\gamma([0, 1]) \times I_{t_0, t}$ and on $B_{g(t)}(\gamma(u), \beta_{\mathrm{pack}} r)$ for every $u \in [0, 1]$ (in particular, this holds if $R(g(\cdot)) \le r^{-2}$ on $U \times I_{t_0, t}$ where $U$ contains $\bigcup_{u \in [0, 1]} B_{g(t)}(\gamma(u), \beta_{\mathrm{pack}} r)$). Then:
\begin{itemize}
\item (Additive short-distance bound)\emph{ }Whenever $d_{g(t_0)}(x, y) \le 2r$,
\[
d_{g(t)}(x, y) < \alpha^{-1} r; \tag{A.7a}
\]
\item (Multiplicative distance bound)\emph{ }Whenever $d_{g(t_0)}(x, y) \ge r$,
\[
d_{g(t)}(x, y) < \alpha^{-1} \, d_{g(t_0)}(x, y). \tag{A.7b}
\]
\end{itemize}
\item (Local spacetime cutoff)\emph{ }Suppose $(x, t_0) \in M^4 \times (0, T)$, $0 < r \le \sqrt{t_0 / 2}$, $0 < \tau \le \rho_{\mathrm{cut}}^2 r^2$, and $R(g(\cdot)) \le r^{-2}$ on $B_{g(t_0)}(x, r) \times [t_0 - \tau, t_0]$. Then there exists $\psi \in C^\infty(M^4 \times [t_0 - \tau, t_0])$ satisfying $0 \le \psi < 1$ everywhere, $\psi > \rho_{\mathrm{cut}}$ on $B_{g(t_0)}(x, \rho_{\mathrm{cut}} r) \times [t_0 - \tau, t_0]$, $\psi \equiv 0$ outside $B_{g(t_0)}(x, r) \times [t_0 - \tau, t_0]$, and $|\nabla \psi| < r^{-1}$, $|\partial_t \psi| + |\Delta \psi| < r^{-2}$ everywhere.
\end{enumerate}
\end{proposition}

\begin{proof}
After parabolic rescaling, assume $r = 1$ and $t_0 \ge 2$. By (A.4), $R \ge -4$ holds globally on $M^4 \times [t_0 - 1, \min\{t_0 + 1, T\})$. Fix a compact positive-time interval $J = [t_0 / 2, t_1] \subset (0, T)$ containing $[t_0 - 1, \max\{t_0, t\}]$. By (A.1) and Shi's interior bounds \cite{Shi89} on $[t_0/4, t_1]$, the curvature and all its covariant derivatives are uniformly bounded on $M^4 \times J$. By \cite[Appendix A, (A.1)]{Bam21}, the forward and conjugate heat kernel $K(p, s_2; q, s_1)$ is unique, positive, and obeys Gaussian spatial decay together with all spatial derivatives, while geodesic ball volumes satisfy $|B(p, s, \ell)|_s \le C e^{C\ell}$.

Each ingredient in \cite[Section 3]{BZ17} now carries over to $(M^4, g(s))_{s \in J}$:
\begin{enumerate}
\item \emph{Pointed Nash entropy and local volume bounds.} By Lemma A.1(2) and \cite[(5.4)--(5.7)]{Bam20a}, for every $(p, s) \in M^4 \times J$ and every $\theta \in (0, s]$, the pointed Nash entropy satisfies $\mathcal{N}_{p, s}(\theta) \ge \nu[g(0), 2T] \ge -A$. Hence Bamler's local volume lower bound \cite[Theorem 6.1]{Bam20a} and upper bound \cite[Theorem 8.1]{Bam20a} hold on $(M^4, g(s))_{s \in J}$ via \cite[Appendix A]{Bam21}: whenever $R \le \ell^{-2}$ on $B_{g(s)}(p, \ell)$ and $[s - \ell^2, s] \subset (0, t_1]$,
\[
c_{\mathrm{vol}}(A)\, \ell^4 \le \operatorname{Vol}_{g(s)}\bigl(B_{g(s)}(p, \ell)\bigr) \le C_{\mathrm{vol}}(A)\, \ell^4. \tag{A.8}
\]
\item \emph{Reduced-distance basepoint and heat-kernel two-sided bounds.} For any fixed $\theta \in (0, 1/2]$, Perelman's reduced distance on complete bounded-curvature slabs (\cite[Section 7.1, (7.15)]{Per02}) yields a point $z \in M^4$ with $l_{(x, t_0)}(z, t_0 - \theta) \le 2$. Setting $K(p, s) := K(p, s; z, t_0 - \theta)$ for $s \in (t_0 - \theta, \min\{t_0 + 1, t_1\}]$, the Gaussian decay and exponential volume bound in \cite[Appendix A, (A.1)]{Bam21} justify Stokes's theorem:
\[
\frac{d}{ds} \int_{M^4} K(\cdot, s)\, d\mu_{g(s)} = \int_{M^4} \bigl(\Delta K - R K\bigr)\, d\mu_{g(s)} \le 4 \int_{M^4} K(\cdot, s)\, d\mu_{g(s)},
\]
so $\int_{M^4} K(\cdot, s)\, d\mu_{g(s)} \le e^{4(s - t_0 + \theta)}$. By \cite[Theorem 7.2]{Bam20a} (via \cite[Appendix A, Item 4]{Bam21}), we also have $K(\cdot, s) \le B_0(A)(s - t_0 + \theta)^{-2}$ on $M^4$. Integrating Perelman's differential Harnack inequality (\cite[Appendix A, Item 7]{Bam21}) along a minimizing $\mathcal{L}$-geodesic, we have $K(x, t_0) \ge (4\pi\theta)^{-2} e^{-2} \ge B_0(A)^{-1} \theta^{-2}$.
\item \emph{Noncompact transfer of \cite[Lemma 3.1(a)]{BZ17} and direct gradient estimate.} Fix $\theta = 1/2$ for part (1); for part (2), fix $\theta = \theta(A) \in (0, 1/2]$ before choosing $\rho_{\mathrm{cut}}^2 \ll \theta$. Since $\alpha \le \theta / 8 = 1/16$, the comparison interval $I_{t_0, t} \subset [t_0 - \frac{1}{8}\theta, t_0 + \frac{1}{8}\theta]$ lies inside the later portion of $[t_0 - \frac{3}{4}\theta, \min\{t_0 + 1, t_1\}]$. On $M^4 \times [t_0 - \frac{3}{4}\theta, \min\{t_0 + 1, t_1\}]$, the solution $u := K$ is positive, satisfies $u \le a := B_0 (\theta/4)^{-2}$, and has bounded spatial derivatives $|\nabla^m u|$ by \cite[Appendix A, (A.1)]{Bam21}. For $\varepsilon, \delta > 0$, set $u_\varepsilon := u + \varepsilon \in (\varepsilon, a + \varepsilon]$, $a_{\varepsilon, \delta} := a + \varepsilon + \delta$, and $\tilde{u}_\varepsilon := (a + \varepsilon)^{-1} u_\varepsilon \in (\frac{\varepsilon}{a + \varepsilon}, 1]$. Then $\tilde{u}_\varepsilon$ solves $(\partial_s - \Delta)\tilde{u}_\varepsilon = 0$, stays strictly positive, and has globally bounded derivatives. Applying the noncompact maximum principle on complete bounded-curvature Ricci flows (\cite[Theorem 12.22]{CCG+08}, cited in \cite[Appendix A, Item 1]{Bam21}) to the differential inequality of \cite[Lemma 3.1(a)]{BZ17} and letting $\varepsilon \downarrow 0$, we recover \cite[(3.1)]{BZ17} for $K$, so $|\partial_s K| = |\Delta K| \le B'(A)\theta^{-3}$ on $\gamma([0, 1]) \times I_{t_0, t}$ where $R \le 1$.

For the elapsed time $h := s - (t_0 - \frac{3}{4}\theta)$, by a direct Bochner computation under Ricci flow we have
\[
(\partial_s - \Delta)\left(h \frac{|\nabla u_\varepsilon|^2}{u_\varepsilon} - u_\varepsilon \log\frac{a_{\varepsilon, \delta}}{u_\varepsilon}\right) = -2h \frac{\bigl|\nabla^2 u_\varepsilon - u_\varepsilon^{-1} du_\varepsilon \otimes du_\varepsilon\bigr|^2}{u_\varepsilon} \le 0,
\]
with nonpositive value at $h = 0$ since $u_\varepsilon < a_{\varepsilon, \delta}$. Applying \cite[Theorem 12.22]{CCG+08} and letting $\delta \downarrow 0$ and $\varepsilon \downarrow 0$, we have $h |\nabla K|^2 / K \le K \log(a / K)$ (\cite[(2.8) and (3.8)]{BZ17}) on $M^4 \times (t_0 - \frac{1}{8}\theta, \min\{t_0 + 1, t_1\}]$.

\end{enumerate}
With items 1--3 established on $(M^4, g(s))_{s \in J}$ for $\theta = 1/2$, the first half of \cite[Proof of Theorem 1.1 (pp. 13--14)]{BZ17} applies to any $g(t_0)$-minimizing geodesic $\gamma$ of length at most $2$, with no lower length threshold needed. Integrating the time-derivative bound along $\gamma$, we keep $K(\gamma(u), t)$ bounded from below.

Since $R(\cdot, t) \le 1$ on $B_{g(t)}(\gamma(u), \beta_{\mathrm{pack}})$, by the local volume bound (A.8) we bound the cardinality $N$ of any maximal family of pairwise disjoint balls $B_{g(t)}(\gamma(u_j), \beta_{\mathrm{pack}})$, so
\[
d_{g(t)}(x, y) \le 4 N \beta_{\mathrm{pack}} \le C(A).
\]
Pick $\alpha \in (0, 1/16)$ small enough that $C(A) < \alpha^{-1}$; this proves (A.7a) whenever $d_{g(t_0)}(x, y) \le 2$. For $d_{g(t_0)}(x, y) \ge 1$, we split $\gamma$ into subsegments of length in $[1, 2]$ (\cite[pp. 14--15]{BZ17}) and sum to prove (A.7b).

For part (2), fix $\theta = \theta(A)$ and choose $\rho_{\mathrm{cut}}^2 \ll \theta$. Stopping the superlevel path of the forward heat kernel at radius $r/2$, we pack smaller balls inside $B_{g(t_0)}(x, r)$, so \cite[Proof of Theorem 1.3 (pp. 16--19)]{BZ17} carries over verbatim to produce $\psi$ with constants depending only on $A$.
\end{proof}

We next prove purely local two-sided volume bounds and two barrier lemmas: backward $W_1$-anchoring and forward short-path tube containment. Both drive Section 2 and Appendix B without invoking any spatial curvature-radius bootstrap, which we prove on the fixed compact domain $\Omega$ in Proposition B.3.

\begin{lemma}[Local volume bounds and backward $W_1$-barrier]
Under hypotheses (A.1)--(A.3), fix any radius $r_3 \in (0, r_0)$ and set $r_4 := (r_3 + r_0)/2 < r_0$. Then:
\begin{enumerate}
\item (Two-sided local volume bounds)\emph{ }Set $r_{\mathrm{vol}} := \min\{(r_0 - r_4)/2, \sqrt{T/8}, R_0^{-1/2}\}$. There exist constants $c_{\mathrm{vol}}, C_{\mathrm{vol}} > 0$ depending only on $A$ and $R_- T$ such that for every $(x, t) \in M^4 \times [T/4, T)$ with $x \in B_{g(t)}(x_0, r_4)$ and every $0 < r \le r_{\mathrm{vol}}$,
\[
c_{\mathrm{vol}} r^4 \le \operatorname{Vol}_{g(t)}\bigl(B_{g(t)}(x, r)\bigr) \le C_{\mathrm{vol}} r^4. \tag{A.9}
\]
\item (Backward $W_1$-anchoring and domain containment)\emph{ }There exist constants $C_*(A) < \infty$ and $D(A) := C_*(A) + \sqrt{H_4}$ depending only on $A$ such that, setting
\[
c_2 := \min\left\{ R_0^{-1},\; \frac{T}{4},\; \left(\frac{r_0 - r_3}{4 D(A)}\right)^2 \right\} > 0, \tag{A.10}
\]
every $(p, s_2) \in M^4 \times [T/2, T)$ with $p \in B_{g(s_2)}(x_0, r_3)$ and every $s_1 \in [s_2 - c_2, s_2)$ satisfy:
\[
d_{g(s)}(x_0, p) \le d_{g(s_2)}(x_0, p) + 2 D(A)\sqrt{s_2 - s} < r_4 \qquad \text{for all } s \in [s_1, s_2], \tag{A.11}
\]
and for every $H_4$-center $z$ of $(p, s_2)$ at time $s_1$,
\[
d_{g(s_1)}(p, z) \le C_*(A)\sqrt{s_2 - s_1}, \qquad d_{W_1}^{g(s_1)}\bigl(\delta_p, \nu_{p, s_2; s_1}\bigr) \le D(A)\sqrt{s_2 - s_1}. \tag{A.12}
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $x \in B_{g(t)}(x_0, r_4)$ and $0 < r \le r_{\mathrm{vol}}$, we have $B_{g(t)}(x, r) \subset B_{g(t)}(x_0, r_0)$, so $R(g(t)) \le R_0 \le r^{-2}$ on $B_{g(t)}(x, r)$, while $R \ge -R_-$ globally on $M^4 \times [T/8, T)$ by (A.4) and $[t - r^2, t] \subset [T/8, T)$. Since $\mathcal{N}_{x, t}(r^2) \ge \nu[g(0), 2T] \ge -A$ by Lemma A.1(2), by Bamler's volume estimates \cite[Theorems 6.1 and 8.1]{Bam20a} (via \cite[Appendix A]{Bam21}) we have (A.9).

(2) Take any $q \in M^4$ and any interval $[s_*, s_2] \subset [T/4, T)$ with $\tau := s_2 - s_* \le R_0^{-1}$ along which $q \in B_{g(s)}(x_0, r_0)$ for all $s \in [s_*, s_2]$. Then $R(q, s) \le R_0$ on $[s_*, s_2]$. Write $K(q, s_2; \cdot, s_2 - \sigma) = (4\pi\sigma)^{-2} e^{-f}$. By Perelman's differential Harnack inequality $v \le 0$ (\cite[Section 3.1, (3.5)]{Ope26a}, valid on complete bounded-curvature slabs by \cite[Appendix A, Item 7]{Bam21}), we have
\[
\partial_\sigma\bigl(\sqrt{\sigma} f(q, \sigma)\bigr) \le \frac{1}{2}\sqrt{\sigma} R(q, s_2 - \sigma) \le \frac{1}{2} R_0 \sqrt{\sigma}.
\]
Integrating over $\sigma \in (0, \tau]$, we have $f(q, s_*) \le \frac{1}{3} R_0 \tau \le \frac{1}{3}$, so $K(q, s_2; q, s_*) \ge (4\pi)^{-2} e^{-1/3} \tau^{-2}$. By Bamler's Gaussian upper bound \cite[Theorem 7.2]{Bam20a} (via \cite[Appendix A, Item 4]{Bam21}),
\[
K(q, s_2; q, s_*) \le \frac{C(A)}{\tau^2} \exp\left(-\frac{d_{g(s_*)}(q, z)^2}{C(A)\tau}\right)
\]
for any $H_4$-center $z$ of $(q, s_2)$ at time $s_*$. Thus $d_{g(s_*)}(q, z) \le C_*(A)\sqrt{\tau}$ with $C_*(A)$ depending only on $A$. Since $\operatorname{Var}_{g(s_*)}(\nu_{q, s_2; s_*}) \le H_4 \tau$, we have
\[
d_{W_1}^{g(s_*)}\bigl(\delta_q, \nu_{q, s_2; s_*}\bigr) \le \bigl(C_*(A) + \sqrt{H_4}\bigr)\sqrt{\tau} = D(A)\sqrt{\tau}.
\]

This estimate holds for $q = x_0$ on $[s_2 - c_2, s_2]$. Now let $p \in B_{g(s_2)}(x_0, r_3)$, and set $s_{\mathrm{exit}} := \inf\{s' \in [s_2 - c_2, s_2] : p \in B_{g(s)}(x_0, r_0) \text{ for all } s \in [s', s_2]\}$. By continuity, $s_{\mathrm{exit}} < s_2$, and for every $s \in (s_{\mathrm{exit}}, s_2]$ the bound above holds for both $p$ and $x_0$. By $W_1$-monotonicity \cite[Lemma 2.7]{Bam20a} and the $W_1$-triangle inequality,
\[
\begin{aligned}
d_{g(s)}(x_0, p)
&\le d_{W_1}^{g(s)}(\delta_{x_0}, \nu_{x_0, s_2; s}) + d_{W_1}^{g(s)}(\nu_{x_0, s_2; s}, \nu_{p, s_2; s}) + d_{W_1}^{g(s)}(\nu_{p, s_2; s}, \delta_p) \\
&\le d_{g(s_2)}(x_0, p) + 2 D(A)\sqrt{s_2 - s} < r_3 + \frac{r_0 - r_3}{2} = r_4 < r_0,
\end{aligned}
\]
by (A.10). By continuity of $s \mapsto d_{g(s)}(x_0, p)$, we cannot have $d_{g(s_{\mathrm{exit}})}(x_0, p) = r_0$. Thus $s_{\mathrm{exit}} = s_2 - c_2$, proving both (A.11) and (A.12).
\end{proof}

\begin{lemma}[Forward short-path tube containment]
Under hypotheses (A.1)--(A.3), let $r_4 \in (0, r_0)$ and let $q \in M^4$ satisfy $q \in B_{g(t')}(x_0, r_4)$ for all $t' \in [s_1, s_2] \subset [T/4, T)$. Let $\alpha \in (0, 1/16)$ be as in Proposition A.2, and suppose $r > 0$ satisfies
\[
r \le \min\left\{ \frac{\alpha(r_0 - r_4)}{128},\; R_0^{-1/2},\; \sqrt{\frac{T}{8}} \right\} \qquad \text{and} \qquad s_2 - s_1 \le \frac{1}{2}\alpha r^2. \tag{A.13}
\]
Then for every $t' \in [s_1, s_2]$, we have
\[
B_{g(s_1)}(q, 16r) \subset B_{g(t')}\left(q, \frac{r_0 - r_4}{2}\right) \subset B_{g(t')}(x_0, r_0 - r). \tag{A.14}
\]
In particular, for any $x, y \in B_{g(s_1)}(q, 8r)$ and any $g(s_1)$-minimizing geodesic $\gamma$ joining them, the $r$-tube $\bigcup_{u \in [0, 1]} B_{g(t')}(\gamma(u), r)$ stays inside $B_{g(t')}(x_0, r_0)$ for all $t' \in [s_1, s_2]$. By Proposition A.2(1), we then have
\[
d_{g(t')}(x, y) < \alpha^{-1} r \quad \text{if } d_{g(s_1)}(x, y) \le 2r,
\qquad
d_{g(t')}(x, y) < \alpha^{-1} d_{g(s_1)}(x, y) \quad \text{if } d_{g(s_1)}(x, y) \ge r,
\]
and in particular $B_{g(s_1)}(q, 2r) \subset B_{g(t')}(q, \alpha^{-1} r)$.
\end{lemma}

\begin{proof}
Set $M := \frac{r_0 - r_4}{2} > 16r$ and let $K := \overline{B_{g(s_1)}(q, 16r)}$, which is compact by Hopf--Rinow on $(M^4, g(s_1))$. Suppose for contradiction that $K \not\subset B_{g(t')}(q, M)$ for some $t' \in [s_1, s_2]$. Since $(z, t') \mapsto d_{g(t')}(q, z)$ is continuous on $K \times [s_1, s_2]$, there exist a first time $t_* \in (s_1, s_2]$ and a point $z_* \in K$ with $\max_{z \in K} d_{g(t_*)}(q, z) = d_{g(t_*)}(q, z_*) = M$. For every $w \in K$ and $t' \in [s_1, t_*]$, we have $d_{g(t')}(q, w) \le M$ and hence
\[
B_{g(t')}(w, r) \subset B_{g(t')}(x_0, r_4 + M + r) \subset B_{g(t')}(x_0, r_0), \qquad R(g(t')) \le R_0 \le r^{-2}
\]
on $B_{g(t')}(w, r)$ by (A.3) and (A.13).

For any two points $x, y \in B_{g(s_1)}(q, 8r)$ and any $g(s_1)$-minimizing geodesic $\gamma$ joining them, by comparing distance to the nearer endpoint we have $\gamma \subset K$; the same holds for a $g(s_1)$-minimizing geodesic from $q$ to $z_*$. Hence its $r$-tube satisfies $\bigcup_{u \in [0, 1]} B_{g(t')}(\gamma(u), r) \subset B_{g(t')}(x_0, r_0)$ for all $t' \in [s_1, t_*]$.

Since $t_* - s_1 \le \frac{1}{2}\alpha r^2 < \alpha r^2$ and $t_* < T$, we may apply Proposition A.2(1) on $[s_1, \min\{s_1 + \alpha r^2, T\})$. From (A.7b) and (A.7a), we have
\[
\begin{aligned}
d_{g(s_1)}(q, z_*) \ge r &\implies d_{g(t_*)}(q, z_*) < \alpha^{-1} \cdot 16r \le \frac{r_0 - r_4}{8} < M, \\
d_{g(s_1)}(q, z_*) < r &\implies d_{g(t_*)}(q, z_*) < \alpha^{-1} r < M.
\end{aligned}
\]
In either case $d_{g(t_*)}(q, z_*) < M$, contradicting $d_{g(t_*)}(q, z_*) = M$. Thus (A.14) holds. Since every $g(s_1)$-minimizing geodesic between $x, y \in B_{g(s_1)}(q, 8r)$ lies in $K$, the final claim follows from Proposition A.2(1).
\end{proof}

\section{Anchoring, Regular Collar Construction, and Curvature-Radius Persistence}

In this appendix we prove the four technical results used in Sections~2 and~3: the time-$T$ anchor $\bar{x}_0 \in M_T$ and local compactness in $(M_T, d_{M_T})$ (Lemma~B.1), the fixed smooth compact domain $\Omega$ with regular boundary collar $U_A$ (Proposition~B.2), the compact-domain curvature-radius bootstrap (Proposition~B.3), and the correspondence tightness lemma used in Theorem~2.1 (Lemma~B.4).

\subsection{Anchoring of \texorpdfstring{$H_4$}{H4}-Centers and Local Compactness in \texorpdfstring{$M_T$}{MT}}

To associate a point $\bar{x}_0 \in M_T$ to $x_0 \in M^4$ without assuming $x_0$ is regular, we choose any sequence $t_k \uparrow T$ and form the conjugate heat flows $\nu_{x_0, t_k; t}$ for $t \in [0, t_k]$. From Lemma A.3(2), for every fixed $t \in [T - c_2, T)$ we have
\[
d_{W_1}^{g(t)}(\delta_{x_0}, \nu_{x_0, t_k; t}) \le D(A)\sqrt{t_k - t}, \qquad \operatorname{Var}_{g(t)}(\nu_{x_0, t_k; t}) \le H_4(t_k - t),
\]
and for $t \in [0, T - c_2)$ we have a uniform bound on $d_{W_1}^{g(t)}(\nu_{x_0, t_k; t}, \nu_{x_0, T - c_2; t})$ by $W_1$-monotonicity \cite[Lemma 2.7]{Bam20a}. Since each time-slice $(M^4, g(t))$ is complete (hence proper) and both first moments and variances are uniformly bounded, the measures $\nu_{x_0, t_k; t}$ are tight at every $t \in [0, T)$. By diagonal extraction and semigroup contraction, we find a $W_1$-subsequential limit $\nu_{\bar{x}_0, T; t} := \lim_{k \to \infty} \nu_{x_0, t_k; t}$ on $[0, T)$, defining $\bar{x}_0 \in M_T$. We now show that $\bar{x}_0$ stays anchored to $x_0$ as $t \uparrow T$ and that $d_{M_T}$-balls inside $B_{d_{M_T}}(\bar{x}_0, r_2)$ remain inside $B_{g(t)}(x_0, r_3)$.

\begin{lemma}[Anchoring of $H_4$-centers and local compactness in $M_T$]
Under (A.1)--(A.3), fix any radius $r_2 \in (0, r_0)$ and set $r_3 := (r_2 + r_0)/2 < r_0$ and $r_4 := (r_3 + r_0)/2 < r_0$, with $c_2 > 0$, $C_*(A)$, and $D(A) = C_*(A) + \sqrt{H_4}$ from Lemma A.3(2). Then:
\begin{enumerate}
\item The anchor $\bar{x}_0 \in M_T$ satisfies $\operatorname{Var}_{g(t)}(\nu_{\bar{x}_0, T; t}) \le H_4(T - t)$ and
\[
d_{W_1}^{g(t)}\bigl(\delta_{x_0}, \nu_{\bar{x}_0, T; t}\bigr) \le D(A)\sqrt{T - t} \qquad \text{for all } t \in [T - c_2, T). \tag{B.1}
\]
\item For every $y \in B_{d_{M_T}}(\bar{x}_0, r_2)$ and every $H_4$-center $z_{y, t}$ of $(y, T)$ at time $t$, there exists $t_{\mathrm{in}} \in [T/2, T)$ (uniform over $y \in B_{d_{M_T}}(\bar{x}_0, r_2)$) such that $z_{y, t} \in B_{g(t)}(x_0, r_3)$ for all $t \in [t_{\mathrm{in}}, T)$.
\item For every $r' \in (0, r_2)$, the closed metric ball $\{y \in M_T : d_{M_T}(\bar{x}_0, y) \le r'\}$ is compact in $(M_T, d_{M_T})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Letting $t_k \uparrow T$ in (A.12) for $p = x_0$ immediately yields (B.1) and $\operatorname{Var}_{g(t)}(\nu_{\bar{x}_0, T; t}) \le H_4(T - t)$.

(2) By $W_1$-monotonicity \cite[Lemma 2.7]{Bam20a} and (2.1), any $y \in B_{d_{M_T}}(\bar{x}_0, r_2)$ obeys $d_{W_1}^{g(t)}(\nu_{y, T; t}, \nu_{\bar{x}_0, T; t}) \le d_{M_T}(y, \bar{x}_0) < r_2$. By the triangle inequality for $W_1$, (B.1), and $\operatorname{Var}(\nu_{y, T; t}) \le H_4(T - t)$, any $H_4$-center $z_{y, t}$ of $(y, T)$ at time $t \in [T - c_2, T)$ satisfies
\[
d_{g(t)}(z_{y, t}, x_0) \le d_{W_1}^{g(t)}(\delta_{z_{y, t}}, \nu_{y, T; t}) + d_{W_1}^{g(t)}(\nu_{y, T; t}, \nu_{\bar{x}_0, T; t}) + d_{W_1}^{g(t)}(\nu_{\bar{x}_0, T; t}, \delta_{x_0}) \le r_2 + \bigl(D(A) + \sqrt{H_4}\bigr)\sqrt{T - t},
\]
which is strictly less than $r_3 = (r_2 + r_0)/2$ uniformly once $T - t$ is sufficiently small.

(3) Since $(M_T, d_{M_T})$ is complete (\cite[Lemma 2.35]{Bam20c}), it suffices to show that $\{y \in M_T : d_{M_T}(\bar{x}_0, y) \le r'\}$ is totally bounded for any $r' \in (0, r_2)$. Fix $\varepsilon \in (0, \min\{r_0 - r_3, 8 r_{\mathrm{vol}}\})$ and let $\{y_1, \dots, y_N\} \subset \{y \in M_T : d_{M_T}(\bar{x}_0, y) \le r'\}$ be an $\varepsilon$-separated finite subset. Since $N$ is finite, we can choose $t \in [t_{\mathrm{in}}, T)$ close enough to $T$ that $T - t < (\varepsilon / (16\sqrt{H_4}))^2$ and $d_{W_1}^{g(t)}(\nu_{y_a, T; t}, \nu_{y_b, T; t}) \ge \varepsilon/2$ for all $a \ne b$. Let $z_a$ be an $H_4$-center of $(y_a, T)$ at time $t$. Then $z_a \in B_{g(t)}(x_0, r_3)$ by part (2), and $d_{g(t)}(z_a, z_b) \ge \varepsilon/2 - 2\sqrt{H_4(T - t)} \ge \varepsilon/4$ for all $a \ne b$. Hence the balls $B_{g(t)}(z_a, \varepsilon/8)$ ($a = 1, \dots, N$) are pairwise disjoint and lie inside $B_{g(t)}(x_0, r_4)$. Applying Lemma A.3(1) at scale $\varepsilon/8 \le r_{\mathrm{vol}}$ and \cite[Theorem 8.1]{Bam20a} at scale $r_{\mathrm{up}} := \min\{r_4, \sqrt{T/8}\}$ with enlargement factor $r_4 / r_{\mathrm{up}} \ge 1$ on $B_{g(t)}(x_0, r_4)$, we have
\[
N \cdot c_{\mathrm{vol}} (\varepsilon/8)^4 \le \sum_{a=1}^N \operatorname{Vol}_{g(t)}\bigl(B_{g(t)}(z_a, \varepsilon/8)\bigr) \le \operatorname{Vol}_{g(t)}\bigl(B_{g(t)}(x_0, r_4)\bigr) \le C(A, R_-, T, r_0).
\]
Thus $N$ is bounded independently of the $\varepsilon$-separated subset, proving total boundedness and compactness.
\end{proof}

\subsection{Construction of the Fixed Smooth Domain and Regular Collar}

\begin{proposition}[Existence of a time-independent smooth compact domain with regular collar]
Under hypotheses (A.1)--(A.3), fix any radii $0 < r_1 < r_2 < r_0$ and set $r_3 := (r_2 + r_0)/2$. Then there exist radii $r_1 < \rho - \delta < \rho + \delta < r_2$, an open collar $U_A \subset M^4$ (possibly empty if the chosen annulus misses $M_T$), a time $t_1 \in [T/2, T)$, and a smooth compact four-dimensional submanifold-with-boundary $\Omega \subset M^4$ such that:
\begin{enumerate}
\item $x_0 \in \operatorname{int}(\Omega)$ and $\partial\Omega \subset U_A$, with $\overline{U_A}$ compact in $M^4$ (if $U_A = \emptyset$, then $\partial\Omega = \emptyset$ and $\Omega$ is a closed component of $M^4$);
\item the metrics $(g(t)|_{U_A})_{t \in [0, T)}$ converge smoothly in $C^\infty(\overline{U_A})$ as $t \uparrow T$ to a smooth Riemannian metric $g_T$, and $\iota(U_A) \supset \overline{A}$ where $A := \{y \in M_T : \rho - \delta < d_{M_T}(\bar{x}_0, y) < \rho + \delta\} \subset \mathcal{R}_T$;
\item for every $t \in [t_1, T)$, we have $\Omega \cup \overline{U_A} \subset B_{g(t)}(x_0, r_3) \Subset B_{g(t)}(x_0, r_0)$. Also, for every $y \in \{z \in M_T : d_{M_T}(\bar{x}_0, z) \le r_1\}$, any approximating sequence $(w_m, s_m) \in M^4 \times [t_1, T)$ with $s_m \uparrow T$ and $d_{W_1}^{g(s_m)}(\delta_{w_m}, \nu_{y, T; s_m}) \to 0$ lies in $\Omega \setminus \overline{U_A}$ for all large $m$.
\end{enumerate}
\end{proposition}

\begin{proof}
Set $r_2' := (r_2 + r_3)/2 \in (r_2, r_3)$ and $r_4 := (r_3 + r_0)/2$. Applying Theorem 2.1 with $r_2'$ in place of $r_2$, we see that $\mathcal{S}_T \cap \{y \in M_T : d_{M_T}(\bar{x}_0, y) \le r_2\}$ is finite, say $\{p_1, \dots, p_m\}$. The set of radii $\{d_{M_T}(\bar{x}_0, p_j) : 1 \le j \le m\}$ is therefore finite. Pick $\rho \in (r_1 + \frac{1}{4}(r_2 - r_1), r_2 - \frac{1}{4}(r_2 - r_1))$ and $\delta \in (0, \frac{1}{12}(r_2 - r_1))$ such that $[\rho - 2\delta, \rho + 2\delta] \subset (r_1 + \delta, r_2 - \delta)$ avoids $\{d_{M_T}(\bar{x}_0, p_j) : 1 \le j \le m\}$. Then the compact closed annulus
\[
\overline{A_+} := \bigl\{ y \in M_T : \rho - \tfrac{3}{2}\delta \le d_{M_T}(\bar{x}_0, y) \le \rho + \tfrac{3}{2}\delta \bigr\}
\]
lies entirely in $\mathcal{R}_T$.

If $\overline{A_+} = \emptyset$, take $U_A := \emptyset$ and $\Sigma := \emptyset$. Otherwise, since $\overline{A_+}$ is compact (Lemma B.1(3)), we cover $\overline{A_+}$ by finitely many smooth regular charts. We thus have a precompact open set $U_A \subset M^4$ on which $g(t)$ extends smoothly to $g_T$ at time $T$, such that $\iota : (U_A, d_{g_T}) \to (M_T, d_{M_T})$ maps diffeomorphically onto an open neighborhood of $\overline{A_+}$ in $\mathcal{R}_T$. Global injectivity of $\iota$ on $U_A$ follows from \cite[Proposition 9.5]{Bam20a}: distinct regular points $q_1 \neq q_2 \in U_A$ have disjoint fixed small regular balls on which $\nu_{q_a, t'; t} \to \delta_{q_a}$ uniformly as $t \uparrow T$ for $t < t' < T$, so $d_{M_T}(\iota(q_1), \iota(q_2)) > 0$. Shrinking $U_A$ around the compact preimage $\iota^{-1}(\overline{A_+})$ if needed, we arrange that
\[
\iota(\overline{U_A}) \subset \bigl\{ y \in M_T : \rho - \tfrac{7}{4}\delta < d_{M_T}(\bar{x}_0, y) < \rho + \tfrac{7}{4}\delta \bigr\}. \tag{B.2}
\]

On $U_A$, the function $f_0(x) := d_{M_T}(\bar{x}_0, \iota(x))$ is $1$-Lipschitz with respect to $g_T$. Mollifying $f_0$ in $(U_A, g_T)$, we find a smooth function $\tilde{f} \in C^\infty(U_A)$ with $|\tilde{f} - f_0| < \delta/16$ on $U_A$. By Sard's theorem, select a regular value $\rho' \in (\rho - \delta/16, \rho + \delta/16)$ of $\tilde{f}$, and let $\Sigma := \tilde{f}^{-1}(\rho') \subset U_A$. Then $\Sigma$ is a smooth closed embedded three-dimensional submanifold of $M^4$ contained in $\iota^{-1}(A)$.

Consider for each $t \in [T/2, T)$ the continuous $1$-Lipschitz function $\Phi_t : M^4 \to [0, \infty)$ defined by
\[
\Phi_t(y) := d_{W_1}^{g(t)}\bigl(\delta_y, \nu_{\bar{x}_0, T; t}\bigr).
\]
We claim that there exists $t_1 \in [T/2, T)$ such that for every $t \in [t_1, T)$,
\[
\bigl\{ y \in M^4 : \rho - \tfrac{\delta}{2} \le \Phi_t(y) \le \rho + \tfrac{\delta}{2} \bigr\} \subset \iota^{-1}(A) \subset U_A. \tag{B.3}
\]
Suppose for contradiction that there exist $t_k \uparrow T$ and $y_k \in M^4 \setminus \iota^{-1}(A)$ with $\Phi_{t_k}(y_k) \in [\rho - \delta/2, \rho + \delta/2]$. Set $\mu^{(k)}_s := \nu_{y_k, t_k; s}$ for $s \in [0, t_k]$. By $W_1$-monotonicity,
\[
d_{W_1}^{g(s)}(\mu^{(k)}_s, \nu_{\bar{x}_0, T; s}) \le \rho + \frac{\delta}{2} < r_2, \qquad \operatorname{Var}_{g(s)}(\mu^{(k)}_s) \le H_4(t_k - s)
\]
for every $s < t_k$. By diagonal $W_1$-compactness on $[0, T)$ (using properness and bounded moments as in Lemma B.1), we extract a subsequence converging to a conjugate heat flow $y_\infty = (\mu^\infty_s)_{s \in [0, T)} \in M_T$ with $d_{M_T}(\bar{x}_0, y_\infty) \le \rho + \delta/2 < r_2$. Two cases arise:
\begin{itemize}
\item \emph{Case 1: $y_\infty \in \mathcal{R}_T$.} Then $y_\infty = \iota(q_\infty)$ for a regular point $q_\infty$ in an open neighborhood $V \subset M^4$ where $g(t) \xrightarrow{C^\infty} g_T$. Applying \cite[Corollary 9.6(b)]{Bam20a} on $V$ as in the final part of the proof of Theorem 2.1, we have $y_k \in V$ and $y_k \to q_\infty$ in $V$. Since $g(t) \to g_T$ smoothly on $V$, we have $\Phi_{t_k}(y_k) \to d_{M_T}(\bar{x}_0, y_\infty)$, so $d_{M_T}(\bar{x}_0, y_\infty) \in [\rho - \delta/2, \rho + \delta/2] \subset (\rho - \delta, \rho + \delta)$. Hence $y_\infty \in A$, and therefore $y_k \in \iota^{-1}(A)$ for all large $k$, a contradiction.
\item \emph{Case 2: $y_\infty \in \mathcal{S}_T$.} Then $y_\infty = p_j$ for some $j \in \{1, \dots, m\}$. By our choice of $[\rho - 2\delta, \rho + 2\delta]$ and $d_{M_T}(\bar{x}_0, p_j) \le \rho + \delta/2$, we must have $d_{M_T}(\bar{x}_0, p_j) < \rho - 2\delta$. Fix the scale
\[
r_{\mathrm{aux}} := \min\left\{ \frac{\alpha \delta}{20},\; \frac{\alpha(r_0 - r_4)}{128},\; R_0^{-1/2},\; \sqrt{\frac{T}{8}} \right\} > 0,
\]
and choose $s \in (T - \min\{c_2, \frac{1}{4}\alpha r_{\mathrm{aux}}^2\}, T)$ close enough to $T$ that $2 D(A)\sqrt{T - s} < r_{\mathrm{aux}} / 4$.

For each large $k$ (with $t_k > s$), let $w_k \in M^4$ be an $H_4$-center of $(p_j, T)$ at time $t_k$. By Lemma B.1(2) and $\Phi_{t_k}(y_k) \le \rho + \delta/2 < r_2$, both $y_k$ and $w_k$ lie in $B_{g(t_k)}(x_0, r_3)$ for all large $k$. By Lemma A.3(2) on $[s, t_k]$, both points remain inside $B_{g(t')}(x_0, r_4)$ for all $t' \in [s, t_k]$ and satisfy $d_{W_1}^{g(s)}(\delta_{y_k}, \nu_{y_k, t_k; s}) \le D(A)\sqrt{t_k - s}$ and $d_{W_1}^{g(s)}(\delta_{w_k}, \nu_{w_k, t_k; s}) \le D(A)\sqrt{t_k - s}$. At the fixed time $s$, we have $\nu_{y_k, t_k; s} = \mu_s^{(k)} \xrightarrow{W_1} \nu_{p_j, T; s}$, while by $W_1$-monotonicity we have $d_{W_1}^{g(s)}(\nu_{w_k, t_k; s}, \nu_{p_j, T; s}) \le d_{W_1}^{g(t_k)}(\delta_{w_k}, \nu_{p_j, T; t_k}) \le \sqrt{H_4(T - t_k)} \to 0$. By the $W_1$-triangle inequality at time $s$, we have
\[
d_{g(s)}(y_k, w_k) \le 2 D(A)\sqrt{T - s} + o_k(1) < \frac{r_{\mathrm{aux}}}{2}
\]
for all large $k$. Since $w_k \in B_{g(t')}(x_0, r_4)$ for all $t' \in [s, t_k]$ and $t_k - s < \frac{1}{4}\alpha r_{\mathrm{aux}}^2 < \frac{1}{2}\alpha r_{\mathrm{aux}}^2$, by the additive bound of Lemma A.4 ((A.7a)) applied to $(y_k, w_k)$ on $[s, t_k]$ at scale $r_{\mathrm{aux}}$, we have
\[
d_{g(t_k)}(y_k, w_k) < \alpha^{-1} r_{\mathrm{aux}} \le \frac{\delta}{20} < \frac{\delta}{4}.
\]
On the other hand, since $w_k$ is an $H_4$-center of $(p_j, T)$ at time $t_k$, by $W_1$-monotonicity we have
\[
\Phi_{t_k}(w_k) = d_{W_1}^{g(t_k)}(\delta_{w_k}, \nu_{\bar{x}_0, T; t_k}) \le \sqrt{H_4(T - t_k)} + d_{M_T}(p_j, \bar{x}_0) < \rho - 2\delta + o_k(1).
\]
By the triangle inequality, $\Phi_{t_k}(y_k) \le d_{g(t_k)}(y_k, w_k) + \Phi_{t_k}(w_k) < \rho - \frac{3}{2}\delta < \rho - \delta$ for all large $k$, contradicting $\Phi_{t_k}(y_k) \ge \rho - \delta/2$.

\end{itemize}
This proves (B.3). Now shrink $T - t_1 > 0$ further so that:
(i) $D(A)\sqrt{T - t_1} < \min\{\delta/16,\, (r_3 - r_2)/2\}$, so $d_{W_1}^{g(t)}(\delta_{x_0}, \nu_{\bar{x}_0, T; t}) < \min\{\delta/16,\, (r_3 - r_2)/2\}$ for all $t \in [t_1, T)$ by Lemma B.1(1); and
(ii) $|\Phi_t(y) - f_0(y)| < \delta/16$ on $\overline{U_A} \times [t_1, T)$. This uniform bound holds since $\overline{U_A}$ is compact, $g(t) \to g_T$ smoothly on a neighborhood of $\overline{U_A}$, and by \cite[Proposition 9.5]{Bam20a} with $W_1$-monotonicity we have $d_{W_1}^{g(t)}(\delta_y, \nu_{y, t'; t}) \to 0$ uniformly over $t < t' < T$ as $t \uparrow T$.

Define
\[
\Omega := \bigl\{ y \in M^4 : \Phi_{t_1}(y) \le \rho - \tfrac{\delta}{2} \bigr\} \;\cup\; \bigl\{ y \in U_A : \tilde{f}(y) \le \rho' \bigr\}. \tag{B.4}
\]
We verify properties (1)--(3):
\begin{itemize}
\item On $U_A$, $|\tilde{f} - \Phi_{t_1}| < \delta/8$, so $\Phi_{t_1}(y) \le \rho - \delta/2$ implies $\tilde{f}(y) < \rho - 3\delta/8 < \rho'$. The first set in (B.4) therefore lies inside the second set on $U_A$, and the second set covers a neighborhood of $\{\Phi_{t_1} = \rho - \delta/2\}$ inside $U_A$. Conversely, if $y \in \partial U_A$ is a limit point of $\{z \in U_A : \tilde{f}(z) \le \rho'\}$, then $\Phi_{t_1}(y) \le \rho + 3\delta/16 < \rho + \delta/2$ while $y \notin \iota^{-1}(A)$. By (B.3), $\Phi_{t_1}(y) < \rho - \delta/2$, so $y$ lies in the interior of the first set. Thus $\Omega$ is a closed smooth four-dimensional submanifold-with-boundary of $M^4$ with smooth boundary $\partial\Omega = \Sigma = \tilde{f}^{-1}(\rho') \subset \iota^{-1}(A) \subset U_A$.
\item Since $\Phi_{t_1}(x_0) < \delta/16 < \rho - \delta/2$, we have $x_0 \in \operatorname{int}(\Omega)$.
\item Every $y \in \Omega$ satisfies $\Phi_{t_1}(y) \le \rho + 3\delta/16 < r_2$, so $d_{g(t_1)}(x_0, y) \le \Phi_{t_1}(y) + \Phi_{t_1}(x_0) < r_3$. Since $(M^4, g(t_1))$ is complete, the closed subset $\Omega \subset \overline{B_{g(t_1)}(x_0, r_3)}$ is compact by the Hopf--Rinow theorem.
\item \emph{Continuity barrier on $[t_1, T)$:} We claim that $\Phi_t(y) < \rho + \delta/2$ for every $y \in \Omega$ and every $t \in [t_1, T)$. At $t = t_1$, every $y \in \Omega$ satisfies $\Phi_{t_1}(y) \le \rho + 3\delta/16 < \rho + \delta/2$. If $\Phi_t(y) \ge \rho + \delta/2$ held for some $y \in \Omega$ and $t \in (t_1, T)$, by continuity of $s \mapsto \Phi_s(y)$ on $[t_1, t]$ there would exist $s \in (t_1, t]$ with $\Phi_s(y) = \rho + \delta/2$. By (B.3), $y \in \iota^{-1}(A) \subset U_A$. Yet every $y \in \Omega \cap U_A$ satisfies $\tilde{f}(y) \le \rho' < \rho + \delta/16$, hence $f_0(y) < \rho + \delta/8$, so by (ii) we have $\Phi_s(y) < \rho + 3\delta/16 < \rho + \delta/2$, a contradiction. On $\overline{U_A} \times [t_1, T)$, by (B.2) and (ii) we likewise have $\Phi_t(y) < \rho + \frac{29}{16}\delta < r_2$. Combining this with (i), we have
\[
d_{g(t)}(x_0, y) \le \Phi_t(y) + d_{W_1}^{g(t)}\bigl(\nu_{\bar{x}_0, T; t}, \delta_{x_0}\bigr) < r_2 + \frac{r_3 - r_2}{2} < r_3
\]
for every $y \in \Omega \cup \overline{U_A}$ and every $t \in [t_1, T)$. Thus $\Omega \cup \overline{U_A} \subset B_{g(t)}(x_0, r_3) \Subset B_{g(t)}(x_0, r_0)$.
\item Finally, take any $y \in \{z \in M_T : d_{M_T}(\bar{x}_0, z) \le r_1\}$ and any sequence $(w_m, s_m)$ with $s_m \uparrow T$ and $d_{W_1}^{g(s_m)}(\delta_{w_m}, \nu_{y, T; s_m}) \to 0$. By the $W_1$-triangle inequality and $W_1$-monotonicity \cite[Lemma 2.7]{Bam20a}, we have
\[
\Phi_{s_m}(w_m) \le d_{W_1}^{g(s_m)}(\delta_{w_m}, \nu_{y, T; s_m}) + d_{W_1}^{g(s_m)}(\nu_{y, T; s_m}, \nu_{\bar{x}_0, T; s_m}) \le o(1) + d_{M_T}(y, \bar{x}_0) \le o(1) + r_1 < \rho - 2\delta
\]
for all large $m$. By (B.2) and (ii), every $z \in \overline{U_A}$ satisfies $\Phi_{s_m}(z) > \rho - \frac{7}{4}\delta - \frac{\delta}{16} = \rho - \frac{29}{16}\delta > \rho - 2\delta$, so $w_m \notin \overline{U_A}$ for all large $m$. If $w_m \notin \Omega$ for infinitely many $m$, then $w_m \notin U_A$ and $\Phi_{t_1}(w_m) > \rho - \delta/2$, so by (B.3) we have $\Phi_{t_1}(w_m) > \rho + \delta/2$. By continuity of $s \mapsto \Phi_s(w_m)$ on $[t_1, s_m]$, there exists $s \in (t_1, s_m)$ with $\Phi_s(w_m) = \rho + \delta/2$, so by (B.3) we have $w_m \in U_A$, a contradiction. Thus $w_m \in \Omega \setminus \overline{U_A}$ for all large $m$.
\end{itemize}
\end{proof}

\subsection{Curvature-Radius Persistence on the Fixed Compact Domain}

With the compact domain $\Omega$ and smooth collar $U_A$ from Proposition B.2 in hand, we now close the spatial curvature-radius persistence and derivative bootstrap of \cite[Section 3.1]{Ope26a} on $\Omega \times [t_1, T)$ with no boundary loss. Following \cite[Definition 3.1]{Ope26a}, for a fixed cap $l_0 > 0$, define the spatial curvature radius
\[
l_g(x, t) := \sup \Bigl\{ 0 < r \le l_0 : \sup_{B_{g(t)}(x, r)} |\operatorname{Rm}(g(t))| \le r^{-2} \Bigr\}. \tag{B.5}
\]

\begin{proposition}[Curvature-radius persistence and derivative bounds on the fixed compact domain $\Omega$]
Under hypotheses (A.1)--(A.3), let $\Omega \subset M^4$, $U_A$, and $t_1 \in [T/2, T)$ be as in Proposition B.2, and put $\Omega_0 := \Omega \setminus \overline{U_A}$. Then there exist a small cap $l_0 > 0$ (depending on the flow on $\Omega \times [t_1, t_1 + \varepsilon_0]$ and the smooth collar $\overline{U_A}$), a late start time $t_2 \in (t_1, T)$, and constants $c_{\mathrm{per}}, c_{\mathrm{inj}} \in (0, 1)$, $C_{\mathrm{per}}, C_k < \infty$ ($k \ge 0$) such that for every $x \in \Omega_0$, every $t \in [t_2, T)$, and $l := l_g(x, t) \le l_0$:
\begin{enumerate}
\item (Short-time ball inclusion)\emph{ }For every $0 < r \le l_0$ and all $s_1, s_2 \in [t_2, T)$ with $|s_1 - s_2| \le c_{\mathrm{per}} r^2$,
\[
B_{g(s_1)}(x, c_{\mathrm{per}} r) \subset B_{g(s_2)}(x, C_{\mathrm{per}} r). \tag{B.6}
\]
\item (Two-sided persistence of $l_g$ and higher derivative bounds)\emph{ }For every $s \in [t - c_{\mathrm{per}} l^2, \min\{t + c_{\mathrm{per}} l^2, T\})$ and every $y \in B_{g(s)}(x, c_{\mathrm{per}} l)$,
\[
|\operatorname{Rm}(g(s))(y)| \le C_{\mathrm{per}} l^{-2}, \qquad \operatorname{inj}_{g(s)}(y) \ge c_{\mathrm{inj}} l, \qquad |\nabla^k \operatorname{Rm}(g(s))(y)| \le C_k l^{-2 - k}, \tag{B.7}
\]
and for every $y \in \Omega_0$, $s \in [t_2, T)$, and $k \ge 0$,
\[
|\nabla^k \operatorname{Ric}(g(s))(y)| \le C_k l_g(y, s)^{-1 - k}. \tag{B.8}
\]
In particular, $l_g(x, s) \in [c_{\mathrm{per}} l, C_{\mathrm{per}} l]$ whenever $|s - t| \le c_{\mathrm{per}} l^2$ and $s \in [t_2, T)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Set $\varepsilon_0 := (T - t_1)/4$ and $t_2 := t_1 + \varepsilon_0$. From Proposition B.2(2)--(3), we know that $\Omega \cup \overline{U_A}$ is compact, $\Omega \cup \overline{U_A} \subset B_{g(t)}(x_0, r_3) \Subset B_{g(t)}(x_0, r_0)$ for all $t \in [t_1, T)$, and $g(t) \to g_T$ smoothly in $C^\infty(\overline{U_A})$. By compactness of $\partial\Omega$ and smooth convergence on $\overline{U_A}$, we have $\delta_U := \inf_{t \in [t_1, T)} \operatorname{dist}_{g(t)}(\Omega_0, \partial\Omega) > 0$, and we choose a preliminary cap
\[
l_0 < \min\left\{\frac{\delta_U}{8},\; r_{\mathrm{vol}},\; \frac{\alpha(r_0 - r_3)}{128},\; \frac{\sqrt{\varepsilon_0}}{4}\right\}.
\]

For (1), since every $x \in \Omega_0$ lies in $B_{g(t)}(x_0, r_3)$ for $t \in [t_1, T)$ and $l_0 < \frac{\alpha(r_0 - r_3)}{128}$, from Lemma A.4 (with $r_4$ there replaced by $r_3$) and (A.7a) we have the forward ball inclusion
\[
B_{g(s_1)}(x, 2r) \subset B_{g(s_2)}(x, \alpha^{-1} r) \qquad \text{whenever } 0 < s_2 - s_1 \le \frac{1}{2}\alpha r^2.
\]
For the backward direction ($s_1 > s_2$ with $s_1 - s_2 \le c r^2$), set $r_3' := (r_3 + r_0)/2$. Every $y \in B_{g(s_1)}(x, c r)$ lies in $B_{g(s_1)}(x_0, r_3 + l_0) \subset B_{g(s_1)}(x_0, r_3')$. Combining Lemma A.3(2) ((A.11)--(A.12)) applied to $x$ and $y$ with $W_1$-contraction, we have
\[
d_{g(s_2)}(x, y) \le d_{g(s_1)}(x, y) + 2 D(A)\sqrt{s_1 - s_2} \le \bigl(c + 2 D(A)\sqrt{c}\bigr) r,
\]
which proves (B.6) in both time directions. Also, since $B_{g(s_1)}(x, r) \subset \Omega \subset B_{g(s)}(x_0, r_3)$ for $r \le l_0$, from Proposition A.2(2) and items~2--3 in its proof (as in \cite[Section 3.1, (3.6)--(3.8)]{Ope26a}), we have the backward monotone Lipschitz cutoff $\chi^-$ on $[t - c l^2, t]$, supported in $B_{g(t)}(x, l) \subset \Omega$, satisfying
\[
|\nabla \chi^-| \le \frac{C}{l}, \qquad \chi^-(x, s) \ge c, \qquad \frac{c}{l^2} \le \partial_s \chi^- \le \frac{C}{l^2} \quad \text{on } \{\chi^- > 0\}.
\]

For (2), we run the backward bootstrap of \cite[Section 3.1, (3.9)--(3.12)]{Ope26a} on the fixed compact domain $\Omega$ over $[t_1, T)$:
\[
|\partial_t \operatorname{Rm}| + C_4 |\operatorname{Ric}|\,|\operatorname{Rm}| \le A_{\mathrm{boot}} l_g(x, t)^{-3} \qquad \text{on } \Omega \times [t_1, T). \tag{B.9}
\]
Since $\Omega$ is compact, curvature and all its derivatives are uniformly bounded on $\Omega \times [t_1, t_2]$ (by (A.1) and Shi's interior bounds) and on $(\Omega \cap \overline{U_A}) \times [t_1, T)$ (by smooth convergence on $\overline{U_A}$). Choosing $A_{\mathrm{boot}}$ above the universal threshold of \cite[Section 3.1]{Ope26a} and shrinking $l_0 > 0$, we have strict validity of (B.9) on both regions. Any first failure time $s \in (t_2, T)$ of (B.9) on $\Omega$ must therefore occur at an interior point $x \in \Omega_0 = \Omega \setminus \overline{U_A}$.

At such a point, we have $l = l_g(x, s) \le l_0 < \min\{\delta_U/8, \sqrt{\varepsilon_0}/4\}$, so $\operatorname{supp}(\chi^-) \subset B_{g(s)}(x, l) \times [s - c l^2, s] \subset \Omega \times [t_1, s]$, where (B.9) holds for all $s' < s$ with no boundary loss. Combining local Shi bounds, Cheeger--Gromov--Taylor injectivity from Lemma A.3(1), and scalar-to-Ricci integration on normal charts of radius $b l$ as in \cite[Section 3.1, (3.9)--(3.12)]{Ope26a}, we find constants $b, d, c_{\mathrm{inj}}, C > 0$ such that
\[
\begin{aligned}
|\operatorname{Rm}| \le C l^{-2}, \qquad \operatorname{Ric} &\ge -4 C l^{-2}, \qquad \operatorname{inj} \ge c_{\mathrm{inj}} l, \\
|\nabla^k \operatorname{Rm}| \le C_k l^{-2-k}, &\qquad |\nabla^k \operatorname{Ric}| \le C_k l^{-1-k}
\end{aligned}
\]
on $B_{g(s')}(x, b l)$ for every $s' \in [s - d l^2, s]$. Thus we close the bootstrap (B.9) on $\Omega \times [t_1, T)$, proving (B.8) and the backward half of (B.7).

For the forward half of (B.7) on $[t, \min\{t + c_{\mathrm{per}} l^2, T\})$, we keep $b, d$ from above and define
\[
H := \tau_0 \min\bigl\{ b^2,\; c_{\mathrm{inj}}^2,\; (4 C)^{-1} \bigr\} > 0,
\]
where $\tau_0 = \tau_0(4, 10^{-3}) > 0$ is the constant of \cite[Corollary 5.4]{HP26}. We choose $\theta \in (0, \min\{d, H/4\})$, set $s_{**} := t - \theta l^2 \in [t - d l^2, t)$, and take $c_{\mathrm{per}} \in (0, \min\{\theta/2, H/4, b/8\})$.

At time $s_{**}$, we have $\operatorname{Ric}_{g(s_{**})} \ge -4 C l^{-2}$ and $\operatorname{inj}_{g(s_{**})} \ge c_{\mathrm{inj}} l$ on $B_{g(s_{**})}(x, b l)$, while $(\theta + c_{\mathrm{per}}) l^2 \le \frac{3}{2}\theta l^2 < \frac{1}{2} H l^2$. Applying \cite[Corollary 5.4]{HP26} on closed subintervals $[s_{**}, s] \subset [s_{**}, \min\{t + c_{\mathrm{per}} l^2, T\})$ with $r = b l$, $i_0 = c_{\mathrm{inj}} l$, and $K = 4 C l^{-2}$, and noting that $c_{\mathrm{per}} < b/8$, we have $B_{g(s)}(x, c_{\mathrm{per}} l) \subset B_{g(s)}(x, b l / 4) \subset B_{g(s_{**})}(x, b l / 2)$ and
\[
|\operatorname{Rm}(g(s))(y)| \le \frac{10^{-3}}{s - s_{**}} \le \frac{2 \cdot 10^{-3}}{\theta}\, l^{-2}
\]
on $B_{g(s_{**})}(x, b l / 2) \times [t - \frac{1}{2}\theta l^2, \min\{t + c_{\mathrm{per}} l^2, T\})$, with $|\operatorname{Rm}(g(s))(y)| \le \frac{10^{-3}}{\theta}\, l^{-2}$ for $s \ge t$. From local Shi bounds starting at $t - \frac{1}{2}\theta l^2$, noncollapsing (Lemma A.3(1)), and Cheeger--Gromov--Taylor on $B_{g(s)}(x, c_{\mathrm{per}} l)$ (shrinking $c_{\mathrm{inj}}$ if needed), we deduce the rest of (B.7) and $l_g(x, s) \ge c_{\mathrm{per}} l$. Interchanging $t$ and $s$ whenever $l_g(x, s) > l$, we also have $l_g(x, s) \le C_{\mathrm{per}} l$.
\end{proof}

\subsection{Tightness Selection Within a Correspondence}

\begin{lemma}[Tightness of conjugate heat flows under bounded $W_1$-distance]
In the rescaled blowup setting of Theorem 2.1, let $\tilde{\nu}_i(s) \to \mu^\infty_s$ within the correspondence $\mathcal{C}$ to the static flat cone $\mathcal{X}^\infty = (\mathbb{R}^4/\Gamma_y, g_{\mathrm{flat}}) \times (-\infty, 0)$, and let $\tilde{\mu}_i(s)$ satisfy $d_{W_1}^{\tilde{g}_i(s)}(\tilde{\mu}_i(s), \tilde{\nu}_i(s)) \le 1$ and $\operatorname{Var}_{\tilde{g}_i(s)}(\tilde{\mu}_i(s)) \le H_4 |s|$ on $[-2\tau, 0)$ with $H_4$-center $\tilde{z}_{y_i, i}$ at $s_* = -\tau = -\eta^2$. Then after passing to a subsequence there exist points $\hat{z}_i \in B_{\tilde{g}_i(s_*)}(\tilde{z}_{y_i, i}, 3\sqrt{H_4}\,\eta)$ converging within $\mathcal{C}$ to some limit point $z_\infty \in \mathcal{X}^\infty_{s_*} = \mathbb{R}^4/\Gamma_y$.
\end{lemma}

\begin{proof}
At $s_* = -\tau$, by Chebyshev's inequality applied to $\operatorname{Var}_{\tilde{g}_i(s_*)}(\tilde{\mu}_i(s_*)) \le H_4 \tau$, we have
\[
\tilde{\mu}_i(s_*)\Bigl(B_{\tilde{g}_i(s_*)}(\tilde{z}_{y_i, i}, 3\sqrt{H_4}\,\eta)\Bigr) \ge \frac{8}{9}.
\]
Fix the intermediate time $u := -\tau/2 \in (s_*, 0)$. Since $d_{W_1}^{\tilde{g}_i(u)}(\tilde{\mu}_i(u), \tilde{\nu}_i(u)) \le 1$, there is a coupling $\pi_i$ of $(\tilde{\mu}_i(u), \tilde{\nu}_i(u))$ with $\int d_{\tilde{g}_i(u)}(x, x')\,d\pi_i(x, x') \le 2$.

Fix $\varepsilon > 0$ and pick a compact set $K_\varepsilon \subset \mathcal{X}^\infty_{s_*}$ with $\mu^\infty_{s_*}(K_\varepsilon) > 1 - \varepsilon/2$. Given $\delta' > 0$, let $E_i \subset M^4$ be the complement of the $\delta'$-neighborhood of $K_\varepsilon$ in the time-$s_*$ slice of $\mathcal{C}$, and let $P_{u, s_*}$ be the forward heat-propagation operator from $s_*$ to $u$ along $\tilde{g}_i$. From the convergence $\tilde{\nu}_i(s_*) \to \mu^\infty_{s_*}$ in $\mathcal{C}$, we have $\int P_{u, s_*}(\mathbf{1}_{E_i})\,d\tilde{\nu}_i(u) = \tilde{\nu}_i(s_*)(E_i) \le \varepsilon$ for all large $i$.

By Markov's inequality, outside a set of $\pi_i$-mass at most $2/L + \sqrt{\varepsilon}$, every pair $(x, x')$ satisfies $d_{\tilde{g}_i(u)}(x, x') \le L$ and $P_{u, s_*}(\mathbf{1}_{E_i})(x') \le \sqrt{\varepsilon}$. By Bamler's Gaussian isoperimetric comparison across $u - s_* = \tau/2$ (\cite[Definition 3.2(6)]{Bam20b}; compare \cite[Claim 6.54]{Bam20b}), we have
\[
P_{u, s_*}(\mathbf{1}_{E_i})(x) \le \Phi\left(\Phi^{-1}(\sqrt{\varepsilon}) + \frac{L}{\sqrt{\tau / 2}}\right),
\]
where $\Phi$ is the standard Gaussian distribution function. We integrate over $\pi_i$, let $i \to \infty$, and then take $L$ large and $\varepsilon$ small. Thus $\tilde{\mu}_i(s_*)(E_i) = \int P_{u, s_*}(\mathbf{1}_{E_i})\,d\tilde{\mu}_i(u)$ becomes arbitrarily small uniformly for large $i$. Hence $\tilde{\mu}_i(s_*)$ is tight near compact subsets of $\mathcal{X}^\infty_{s_*}$ in $\mathcal{C}$. Combining this with the mass lower bound $8/9$ on $B_{\tilde{g}_i(s_*)}(\tilde{z}_{y_i, i}, 3\sqrt{H_4}\,\eta)$ and passing to a subsequence, we find points $\hat{z}_i \in B_{\tilde{g}_i(s_*)}(\tilde{z}_{y_i, i}, 3\sqrt{H_4}\,\eta)$ converging in $\mathcal{C}$ to a limit $z_\infty \in \mathcal{X}^\infty_{s_*} = \mathbb{R}^4/\Gamma_y$.
\end{proof}

\section{Localized Bubble-Tree Elimination on Buffered Cores}

In this appendix we verify that the bad-set covering, ambient distance convergence, quotient identification, outermost scale, and functional contraction arguments of \cite{Ope26a,Ope26b} act strictly inside buffered smooth interior cores, and we complete the proof of Theorem~3.1.

\subsection{Interior Singular Fiber and Quotient Identification}

Let $(M^4, g(t))$, $t \in [0, T)$, satisfy the hypotheses of Theorem 1.1 at $(x_0, r_0, R_0)$ with initial Perelman entropy $\nu[g(0), 2T] \ge -A$ and bounded curvature on compact subintervals $[0, s]$ when $M^4$ is noncompact. Let $\bar{x}_0 \in M_T$ be the anchor point of Lemma B.1. Fix radii $0 < r_1 < r_2 < r_0$ and set $r_3 := (r_2 + r_0)/2$. By Theorem 1.3 (Section 2, Proposition B.2, and Theorem 2.2), the singular set $\mathcal{S}_T \cap B_{d_{M_T}}(\bar{x}_0, r_2)$ is discrete, and there exist a precompact open regular collar $U_A \subset M^4$, a time $t_1 \in [T/2, T)$, and a smooth compact four-dimensional domain $\Omega \subset M^4$ containing $x_0$ such that $\partial \Omega \subset U_A$, $\Omega \cup \overline{U_A} \subset B_{g(t)}(x_0, r_3)$ for all $t \in [t_1, T)$, and $\iota(U_A) \supset \overline{A}$, where
\[
A = \{\rho - \delta_A < d_{M_T}(\bar{x}_0, \cdot) < \rho + \delta_A\} \subset B_{d_{M_T}}(\bar{x}_0, r_2) \setminus \mathcal{S}_T.
\]
Here $g(t) \to g_T$ smoothly in $C^\infty(\overline{U_A})$ as $t \uparrow T$, and we have
\[
\sup_{t \in [0, T)} \int_\Omega |\operatorname{Rm}(g(t))|^2 \, d\mu_{g(t)} \le E_\Omega < \infty, \qquad \int_{t_1}^T \int_{\Omega \setminus U_A} |\operatorname{Ric}(g(t))|^4 \, d\mu_{g(t)} \, dt < \infty. \tag{C.1}
\]
Define the interior core $\Omega_0 := \Omega \setminus \overline{U_A}$, a precompact open subset of $M^4$ containing $x_0$ with $\Omega_0 \Subset \Omega$.

Suppose for contradiction that there exists a singular point $p \in \mathcal{S}_T \cap \{y \in M_T : d_{M_T}(\bar{x}_0, y) \le r_1\}$. Since $\mathcal{S}_T \cap B_{d_{M_T}}(\bar{x}_0, r_2)$ is discrete, $\{y \in M_T : d_{M_T}(\bar{x}_0, y) \le r_1\}$ is compact by Lemma B.1(3), and we may take $\delta_A := \delta$ with $r_1 < \rho - 2\delta_A$ in Proposition B.2. Hence $p$ is isolated in $\mathcal{S}_T$, and there exists $\delta_0 > 0$ such that
\[
d_{M_T}(\bar{x}_0, p) + 4\delta_0 < \rho - 2\delta_A, \qquad \{ y \in M_T : d_{M_T}(p, y) \le 4\delta_0 \} \cap \mathcal{S}_T = \{p\}. \tag{C.2}
\]

Now replace $\nu_{\bar{x}_0, T; t}$ by $\nu_{p, T; t}$ in Proposition B.2. For every $y$ with $d_{W_1}^{g(t)}(\delta_y, \nu_{p, T; t}) \le 4\delta_0$, by the triangle inequality we have $\Phi_t(y) \le d_{W_1}^{g(t)}(\delta_y, \nu_{p, T; t}) + d_{M_T}(\bar{x}_0, p) < \rho - 2\delta_A$. By the continuity barrier of Proposition B.2, the recentered band stays inside $B_{g(t)}(x_0, r_3)$ and its sublevel sets stay inside $\Omega_0$. Fixed-time properness follows by comparison with a fixed point mass. We thus find two nested time-independent smooth precompact open neighborhoods $U_1 \Subset U_2 \Subset \Omega_0$ bounded by smooth regular collars
\[
U_{A, 1} \subset \iota^{-1}\bigl(\{\delta_0/4 < d_{M_T}(p, \cdot) < \delta_0/2\}\bigr), \qquad U_{A, 2} \subset \iota^{-1}\bigl(\{2\delta_0 < d_{M_T}(p, \cdot) < 3\delta_0\}\bigr).
\]
Since the radius of $U_1$ is below one-third that of $U_2$, every ambient minimizing geodesic between points of $U_1$ stays inside $U_2$ at late times. Every approximating sequence $(w_m, s_m) \to (p, T)$ lies in $U_1$ for all large $m$, $g(t) \to g_T$ smoothly on $U_{A, 1} \cup U_{A, 2}$, and the uniform ambient buffer distances satisfy
\[
\delta_1 := \inf_{t \in [t_2, T)} \min\Bigl\{ \operatorname{dist}_{g(t)}(U_1, \partial U_2),\; \operatorname{dist}_{g(t)}(U_2, \partial \Omega_0) \Bigr\} > 0. \tag{C.3}
\]

Recall from (B.5) the spatial curvature radius $l(y, t) := l_g(y, t) \le l_0$ with cap $l_0 \in (0, \delta_1 / 32)$. By Lemma A.3(1) and Proposition B.3, for all $t \in [t_2, T)$, all $y \in \Omega_0$, all $r \in (0, l_0]$, and every integer $k \ge 0$, we have
\[
\begin{aligned}
c_{\mathrm{vol}} r^4 &\le \operatorname{Vol}_{g(t)}\big(B_{g(t)}(y, r)\big) \le C_{\mathrm{vol}} r^4, \\
|\nabla^k \operatorname{Rm}(g(t))|(y) &\le C_k l(y, t)^{-2-k}, \qquad |\nabla^k \operatorname{Ric}(g(t))|(y) \le C_k l(y, t)^{-1-k},
\end{aligned}
\tag{C.4}
\]
along with the short-time ball inclusion (B.6) and two-sided persistence (B.7) of $l(y, t)$ in time on intervals of duration proportional to $l(y, t)^2$.

\begin{lemma}[Local bad-set covering, slice Ricci bounds, ambient distance convergence, and quotient identification]
There exist constants $C_1, C_2, C_3 < \infty$ depending only on the bounds in (C.1) and (C.4), $l_0$, and $\delta_1$ such that for all late times $t \in [t_2, T)$ and every $r \in (0, l_0/4]$:
\begin{enumerate}
\item (Bad-set covering and slice $L^3$-Ricci / volume-ratio inputs)\emph{ }At most $C_1$ metric balls $B_{g(t)}(z_\alpha, 4r)$ cover $\{y \in U_2 : l(y, t) < r\}$, whose volume is at most $C_2 r^4$. For every $x \in U_2$ with $B_{g(t)}(x, h) \subset U_2$ and every $0 < h \le l_0/4$, we have
\[
\int_{B_{g(t)}(x, h)} |\operatorname{Ric}(g(t))|^3 \, d\mu_{g(t)} \le C_3 h. \tag{C.5}
\]
The same bound holds for $l_0/4 < h \le \delta_1/4$, with $C_3$ also depending on $l_0$ and $\operatorname{Vol}(U_2)$. Hence the polar volume-ratio comparison of \cite[Section 3.2, (3.15)--(3.18)]{Ope26a} holds on every ball $B_{g(t)}(x, h) \subset U_2$ ($0 < h \le l_0/4$) with summable error $O(h^{1/2})$. On bounded balls at shrinking scales $h_i \to 0$, the cubic Ricci integral rescales to $O(h_i^2)$ and the polar comparison error rescales to $O(h_i^{1/2})$.
\item (Ambient distance convergence and identification with $M_T$)\emph{ }The ambient distances $d_{g(t)}$ on $\overline{U}_1 \times \overline{U}_1$ converge uniformly as $t \uparrow T$ to a continuous limit pseudodistance $d_T$. Also, for every $x \in \overline{U}_1$, the conjugate heat flows $\nu_{x, t; s}$ converge in $W_1$ as $t \uparrow T$ to a limit point $\Pi(x) \in M_T$ with $d_{M_T}(\Pi(x), \Pi(y)) = d_T(x, y)$ for all $x, y \in \overline{U}_1$. The map $\Pi : \overline{U}_1 \to M_T$ surjects onto $\{z \in M_T : d_{M_T}(p, z) \le \delta_0/4\}$, restricts to the smooth bijection $\iota$ on $\overline{U}_1 \setminus K_p$, and collapses the compact singular fiber $K_p := \Pi^{-1}(p) \Subset U_1$ to the unique isolated singular point $p$ in the metric quotient $(\overline{U}_1 / \{d_T = 0\}, d_T)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), we choose a maximal $4r$-separated subset $\{z_1, \dots, z_m\} \subset \{y \in U_2 : l(y, t) < r\}$. Since $2r \le l_0/2 < \delta_1/16$, the balls $B_{g(t)}(z_\alpha, 2r)$ ($1 \le \alpha \le m$) are pairwise disjoint and satisfy $B_{g(t)}(z_\alpha, 2r) \subset \Omega_0$. Following \cite[Section 3.2, p. 12]{Ope26a}, from $l(z_\alpha, t) < r$ we have $w_0 \in B_{g(t)}(z_\alpha, r)$ with $|\operatorname{Rm}(g(t))(w_0)| \ge r^{-2}$. Thus the continuous function
\[
w \longmapsto |\operatorname{Rm}(g(t))(w)| \cdot \bigl(2r - d_{g(t)}(z_\alpha, w)\bigr)^2
\]
vanishes on $\partial B_{g(t)}(z_\alpha, 2r)$, is $\ge 1$ at $w_0$, and attains a maximum $M_\alpha \ge 1$ at an interior point $w_\alpha \in B_{g(t)}(z_\alpha, 2r)$.

Set $Q_\alpha := |\operatorname{Rm}(g(t))(w_\alpha)|$ and $s_\alpha := \frac{1}{2}(2r - d_{g(t)}(z_\alpha, w_\alpha)) \ge \frac{1}{2} Q_\alpha^{-1/2}$. On $B_{g(t)}(w_\alpha, s_\alpha) \subset B_{g(t)}(z_\alpha, 2r)$, we have $|\operatorname{Rm}(g(t))| \le 4 Q_\alpha$ and hence $l(w_\alpha, t) \ge c Q_\alpha^{-1/2}$. Combining $1$-Lipschitzness of $l(\cdot, t)$ with $|\nabla \operatorname{Rm}| \le C_1' l^{-3}$ from (C.4), we have $|\operatorname{Rm}| \ge \frac{1}{2} Q_\alpha$ on $B_{g(t)}(w_\alpha, c' Q_\alpha^{-1/2}) \subset B_{g(t)}(z_\alpha, 2r)$, whose volume is at least $c_{\mathrm{vol}} (c')^4 Q_\alpha^{-2}$ by (C.4). Thus each disjoint ball $B_{g(t)}(z_\alpha, 2r) \subset \Omega_0$ satisfies
\[
\int_{B_{g(t)}(z_\alpha, 2r)} |\operatorname{Rm}(g(t))|^2 \, d\mu_{g(t)} \ge \frac{1}{4} c_{\mathrm{vol}} (c')^4 =: c_0 > 0.
\]
From (C.1) and maximality of $\{z_1, \dots, z_m\}$, we have $\{y \in U_2 : l(y, t) < r\} \subset \bigcup_{\alpha=1}^m B_{g(t)}(z_\alpha, 4r)$ and
\[
m \le \frac{E_\Omega}{c_0} =: C_1, \qquad \operatorname{Vol}_{g(t)}\bigl(\{y \in U_2 : l(y, t) < r\}\bigr) \le C_1 C_{\mathrm{vol}} (4r)^4 =: C_2 r^4.
\]

For $0 < h \le l_0/4$ and $B_{g(t)}(x, h) \subset U_2$, we split the integral over $\{l \ge h\}$ and the dyadic shells $2^{-j-1} h \le l < 2^{-j} h$ ($j \ge 0$). On $\{l \ge h\}$, we have $|\operatorname{Ric}|^3 \le C_0^3 h^{-3}$ and $\operatorname{Vol}_{g(t)}(B_{g(t)}(x, h)) \le C_{\mathrm{vol}} h^4$, so
\[
\int_{B_{g(t)}(x, h)} |\operatorname{Ric}|^3 \, d\mu_{g(t)} \le C_0^3 C_{\mathrm{vol}} h + C \sum_{j \ge 0} (2^{-j} h)^{-3} \cdot (2^{-j} h)^4 \le C_3 h,
\]
proving (C.5) for $h \le l_0/4$. For $h \in (l_0/4, \delta_1/4]$, we split at $l_0/4$, combining the dyadic bound below $l_0/4$ with $|\operatorname{Ric}|^3 \le C_0^3 (l_0/4)^{-3}$ times $\operatorname{Vol}(U_2)$ above it. From (C.5), we have the polar volume-ratio estimate \cite[(3.15)--(3.18)]{Ope26a}.

For (2), we first construct $\Pi$ and prove pointwise distance convergence on $\overline{U}_1 \times \overline{U}_1$. Given $x \in \overline{U}_1 \subset \Omega_0$, $s \in [t_2, T)$, and $s < t < t' < T$ with $t' - t \le c_2$, from $W_1$-contraction \cite[Lemma 2.7]{Bam20a} and Lemma A.3(2) we have
\[
d_{W_1}^{g(s)}(\nu_{x, t; s}, \nu_{x, t'; s}) \le d_{W_1}^{g(t)}(\delta_x, \nu_{x, t'; t}) \le D(A)\sqrt{t' - t}.
\]
Hence $(\nu_{x, t; s})_{t \in (s, T)}$ is $W_1$-Cauchy as $t \uparrow T$ for every $s < T$, and we have a unique limit $\Pi(x) \in M_T$ satisfying $d_{W_1}^{g(s)}(\delta_x, \nu_{\Pi(x), T; s}) \le D(A)\sqrt{T - s}$ on $[T - c_2, T)$. By the $W_1$-triangle inequality, we have
\[
\bigl|d_{W_1}^{g(s)}(\nu_{\Pi(x), T; s}, \nu_{\Pi(y), T; s}) - d_{g(s)}(x, y)\bigr| \le 2 D(A)\sqrt{T - s} \longrightarrow 0 \qquad (s \uparrow T),
\]
so $d_T(x, y) := \lim_{s \uparrow T} d_{g(s)}(x, y)$ exists on $\overline{U}_1 \times \overline{U}_1$ and satisfies $d_T(x, y) = d_{M_T}(\Pi(x), \Pi(y))$.

To prove equicontinuity of $\{d_{g(t)}\}_{t \in [t_2, T)}$ on $\overline{U}_1 \times \overline{U}_1$, fix $\varepsilon > 0$, choose $r > 0$ with
\[
r' := \frac{9}{c_{\mathrm{per}}} r \le \min\bigl\{l_0/4,\; \delta_1/32,\; \delta_1/(32 C_{\mathrm{per}})\bigr\}
\qquad \text{and} \qquad C_* r < \frac{\varepsilon}{4},
\]
and fix $s \in [t_2, T)$ with $T - s < c_{\mathrm{per}} r^2$. For $x, x' \in \overline{U}_1$ with $d_{g(s)}(x, x') < r$ and $t \in [s, T)$, exiting $U_2$ costs length $\ge 2\delta_1 \gg r$, so any minimizing $g(s)$-geodesic $\sigma$ from $x$ to $x'$ lies in $U_2$. By part (1), we cover $\{z \in U_2 : l(z, s) < r\}$ by at most $C_1$ balls $B_{g(s)}(z_\alpha, 4r) \subset \Omega_0$.

Between the first entry into and last exit from each enlarged ball $B_{g(s)}(z_\alpha, 8r) \subset B_{g(s)}(z_\alpha, c_{\mathrm{per}} r')$, we replace the subsegment of $\sigma$ by a minimizing $g(t)$-segment. By (B.6) at scale $r'$, each replacement lies in $\Omega_0$ and has $g(t)$-length $\le 2 C_{\mathrm{per}} r'$. Outside these balls, we have $l(\cdot, s) \ge r$ and therefore $|\operatorname{Ric}| \le C r^{-1}$ by (C.4) on $[s, t]$ (of length $< c_{\mathrm{per}} r^2$), distorting lengths by at most $e^{C r}$. Summing the replaced and unreplaced pieces, we have
\[
d_{g(t)}(x, x') \le 2 C_1 C_{\mathrm{per}} r' + e^{C r} r \le C_* r < \frac{\varepsilon}{4} \qquad \text{for all } t \in [s, T).
\]
By the triangle inequality, for all $x, x', y, y' \in \overline{U}_1$ with $d_{g(s)}(x, x') < r$ and $d_{g(s)}(y, y') < r$, we have
\[
\bigl|d_{g(t)}(x, y) - d_{g(t)}(x', y')\bigr| \le d_{g(t)}(x, x') + d_{g(t)}(y, y') < \frac{\varepsilon}{2} \qquad (t \in [s, T)).
\]
Thus $\{d_{g(t)}\}$ is equicontinuous on compact $\overline{U}_1 \times \overline{U}_1$, so $d_{g(t)} \to d_T$ uniformly and $d_T$ is continuous.

Finally, for $z \in \{d_{M_T}(p, \cdot) \le \delta_0/4\}$, we pick $w_m \in U_1$ with $d_{W_1}^{g(s_m)}(\delta_{w_m}, \nu_{z, T; s_m}) \to 0$. Passing to a subsequence $w_m \to x \in \overline{U}_1$ and using $d_{g(t)} \to d_T$, we have $d_{g(s_m)}(w_m, x) \to d_T(x, x) = 0$. For every fixed $s < T$, by $W_1$-monotonicity we have
\[
d_{W_1}^{g(s)}(\nu_{x, s_m; s}, \nu_{z, T; s}) \le d_{g(s_m)}(x, w_m) + d_{W_1}^{g(s_m)}(\delta_{w_m}, \nu_{z, T; s_m}) \longrightarrow 0,
\]
so $\Pi(x) = z$ and $\Pi$ is surjective. On $\overline{U}_1 \setminus K_p$, from Proposition B.2 Case 1 on constant sequences we have $\Pi = \iota$ as a smooth bijection onto $\Pi(\overline{U}_1) \setminus \{p\}$, and $K_p := \Pi^{-1}(p) = \{x \in \overline{U}_1 : d_T(x, K_p) = 0\} \Subset U_1$ collapses to the isolated singular point $p$.
\end{proof}

\subsection{Local Bubble Tree and Outermost Scale}

We now verify that every step of \cite[Sections 3.3--6.4]{Ope26a} and \cite[Theorem 2.2]{Ope26b} acts inside the buffered interior cores $U_1 \Subset U_2 \Subset \Omega_0$, using only (C.1), (C.4), Proposition B.3, and Lemma C.1 without global closedness or curvature outside $\Omega$.

\begin{lemma}[Local finite bubble tree and continuous outermost scale inside buffered cores]
Under the contradiction hypothesis $p \in \mathcal{S}_T \cap \{y \in M_T : d_{M_T}(\bar{x}_0, y) \le r_1\}$:
\begin{enumerate}
\item For every sequence of centers $y_i \in U_1$, scales $h_i \to 0$, and times $t_i \uparrow T$, a subsequence of the rescaled ambient buffered regions $(\Omega_0, h_i^{-2} g(t_i), y_i)$ converges in the pointed Gromov--Hausdorff sense (and smoothly away from finitely many genuine isolated orbifold points with nontrivial finite groups $\Gamma \subset SO(4)$ acting freely on $S^3$) to a complete noncollapsed Ricci-flat four-dimensional orbifold. Every nonflat limit has a single Euclidean quotient end with nontrivial group, and every flat limit is a global quotient $\mathbb{R}^4/\Gamma$ with at most one exceptional point.
\item Shrink $U_1$ inside $U_2$ around $K_p$ so that $U_0 \Subset U_1$ still contains $K_p$ with
\[
\inf_{t \in [t_2, T)} \operatorname{dist}_{g(t)}(U_0, \partial U_1) > 0.
\]
There exist a small constant $c_* > 0$ and a continuous cutoff $\psi : [0, 1] \to [0, \infty)$ vanishing on $[0, c_*]$ and strictly positive on $[2c_*, 1]$ such that the outermost scale
\[
a(t) := \sup_{y \in U_1} l(y, t)\, \psi\big(l(y, t)^2 |\operatorname{Rm}(g(t))|(y)\big) \tag{C.6}
\]
is attained strictly in $U_0 \Subset U_1$ for all late $t < T$, is positive and continuous, satisfies $a(t) \to 0$ as $t \uparrow T$, and detects the unique outermost nonflat entry of the finite rooted bubble tree at $p$.
\item There exist a fixed buffer $\theta > 0$, parabolically rescaled intervals $I = [-\theta, 1 + \theta]$ with physical squared length units $d_i \to 0$ and $\epsilon_i := \sqrt{d_i} \to 0$, and root scales comparable to $a_i \to 0$ in interval units (with physical scale $\epsilon_i a_i \to 0$) such that $a_i(t)$ changes by a definite factor between $t = 0$ and $t = 1$, $|R| \le C \epsilon_i^2$, and the exterior region admits equivariant neck coordinates up to outer radii $R_i^{\mathrm{out}} \to \infty$ in interval units with physical radius $\epsilon_i R_i^{\mathrm{out}} \to 0$ satisfying \cite[(3.27)]{Ope26a}.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), take $y_i \in U_1$ and $h_i \to 0$. From (C.3), we have $\operatorname{dist}_{g(t_i)}(U_1, \partial \Omega_0) \ge 2\delta_1 > 0$. Thus for any fixed $L > 0$, the rescaled ball $B_{h_i^{-2} g(t_i)}(y_i, L)$ has physical radius $L h_i \ll \delta_1 / 2$ for large $i$, so $B_{h_i^{-2} g(t_i)}(y_i, L) \subset U_2 \Subset \Omega_0$.

On $U_2$, we have the uniform volume bounds (C.4) and local energy bound (C.1). Where $\tilde{l} \ge c > 0$, from $|\nabla^k \operatorname{Rm}| \le C_k l^{-2-k}$ and $|\nabla^k \operatorname{Ric}| \le C_k l^{-1-k}$ we have
\[
|\widetilde{\nabla}^k \widetilde{\operatorname{Ric}}| \le C_k h_i \tilde{l}^{-1-k} \longrightarrow 0, \qquad \int_{B_{h_i^{-2} g(t_i)}(x, R)} |\widetilde{\operatorname{Ric}}|^3 \, d\mu_{h_i^{-2} g(t_i)} = O(h_i^2) \longrightarrow 0,
\]
where the second limit follows by rescaling (C.5). Thus the limit is Ricci-flat on its regular part. From \cite[(3.15)--(3.18)]{Ope26a}, \cite[Lemma 3.3]{Ope26a}, and puncture removal, we have Laplacian comparison, nonseparation, exclusion of trivial-group concentration, and a single Euclidean quotient end. No boundary of $\Omega_0$ enters the limit.

For (2), from Lemma C.1(2) we have smooth convergence $g(t) \to g_T$ on $\overline{U}_1 \setminus K_p$, while $K_p \Subset U_0 \Subset U_1$ is compact and isolated in $(\overline{U}_1 / \{d_T = 0\}, d_T)$. Shrinking $U_1$ around $K_p$ and applying the finite-energy argument of \cite[Proposition 3.4]{Ope26a}, we have $l(y, t)^2 |\operatorname{Rm}(g(t))|(y) < c_*/2$ uniformly on $\overline{U}_1 \setminus U_0$ at all late times. Since the integrand in (C.6) vanishes outside $U_0$, its maximum is attained in $U_0$. By \cite[Section 3.5, Proposition 3.4]{Ope26a}, we have the finite rooted bubble tree and continuous outermost scale $a(t) \to 0$.

For (3), set $\delta_2 := \inf_{t \in [t_2, T)} \operatorname{dist}_{g(t)}(U_0, \partial U_1) > 0$. Since exiting $U_1$ costs length at least $2\delta_2 > D$, every $g(t)$-minimizing segment $\gamma : [0, D] \to M^4$ between $x, y \in U_0$ of length $D \le \delta_2/4$ lies in $U_1 \Subset U_2 \Subset \Omega_0$. The spacetime discard and lower ball-volume steps of \cite[Lemma 3.6]{Ope26a} also act inside $U_2$ with centers in $U_0$. Applying \cite[Lemmas 3.5--3.7, Proposition 3.8, Corollary 3.9, and Proposition 3.10]{Ope26a} (absorbing $c_{\mathrm{geom}}$ into $R_i^{\mathrm{out}}$), and noting that $\epsilon_i R_i^{\mathrm{out}} \to 0$, for large $i$ we have
\[
\operatorname{diam}_{g(t)}\bigl(\{N_{\mathrm{geom}} a_i \le r \le R_i^{\mathrm{out}}\}\bigr) = O(\epsilon_i R_i^{\mathrm{out}}) \ll \frac{\delta_2}{4},
\]
so $\{N_{\mathrm{geom}} a_i \le r \le R_i^{\mathrm{out}}\} \Subset U_1 \Subset U_2 \Subset \Omega_0$.
\end{proof}

\subsection{Ricci Concentration and Vanishing Root Energy}

Fix a smooth nonnegative cutoff $\eta \in C_c^\infty(\operatorname{int} I)$ with $\inf_{[0,1]} \eta > 0$, set $G := \eta \operatorname{Ric}$ in the rescaled interval units of Lemma C.2(3), and define the root Ricci energy as in \cite[(4.1)]{Ope26a}:
\[
K_i^2 := a_i^{-4} \int_I \int_{B_{g_i(t)}(x_t, N_1 a_i)} |G|^2 \, d\mu_{g_i(t)} \, dt, \tag{C.7}
\]
where $x_t \in U_0$ is a measurable selection of exact maximizing centers of (C.6) and $N_1 \gg N_0$ are chosen in the order of \cite[Section 4]{Ope26a}.

\begin{proposition}[Localized functional contraction and vanishing of $K_i$]
Along the buffered scale-change intervals of Lemma C.2(3), the root Ricci energy satisfies
\[
\lim_{i \to \infty} K_i = 0. \tag{C.8}
\]
\end{proposition}

\begin{proof}
We check that all three analytic stages of \cite[Sections 4--6.3]{Ope26a} act strictly inside $U_2 \Subset \Omega_0$ using only local data:

\begin{enumerate}
\item \emph{Exterior Ricci concentration (\cite[Section 4]{Ope26a}).} The evolution equation $\partial_t \operatorname{Ric} = \Delta_L \operatorname{Ric}$ is local. On the exterior equivariant neck charts of Lemma C.2(3), we fix a small interval-unit radius $r_{\mathrm{ext}} > 0$ and set
\[
A_t(r) := \bigl\{r/2 \le d_{g_i(t)}(x_t, y) \le 2r\bigr\}, \qquad N_0 a_i \le r \le r_{\mathrm{ext}}.
\]
Since each $A_t(r)$ has physical radius at most $2 \epsilon_i r_{\mathrm{ext}} \to 0$, we have $A_t(r) \Subset U_1 \Subset U_2 \Subset \Omega_0$ for all large $i$. Applying \cite[Lemmas 4.1, 4.2, 4.3]{Ope26a} on these interior parabolic cylinders with regular chart margins, time windows, and a spatially constant cutoff (so no ambient boundary terms arise), we have \cite[Proposition 4.4]{Ope26a} (\cite[(4.10)--(4.11)]{Ope26a}), \cite[Lemma 4.5]{Ope26a}, and the weighted interior estimate \cite[Proposition 4.6]{Ope26a} (\cite[(4.21)]{Ope26a}). In interval units, by (C.1) we have
\[
\int_I \int_{U_2} |\operatorname{Ric}(g_i(t))|^4 \, d\mu_{g_i(t)} \, dt \le \epsilon_i^2 \int_{t_1}^T \int_{\Omega \setminus U_A} |\operatorname{Ric}(g(t))|^4 \, d\mu_{g(t)} \, dt < \infty,
\]
and by H\"older's inequality we have the unweighted $L^2$-Ricci input on bounded exterior cylinders.
\item \emph{Intrinsic exterior collar extension (\cite[Section 5 and Section 6.1]{Ope26a}).} Fix $N \gg N_1 \gg N_0$ and set $b_i := N a_i$. From Lemma C.2(3) and \cite[Lemma 6.1]{Ope26a}, on each active time patch we have a controlled material collar $C_1$ at interval-unit radius comparable to $b_i$, contained in the longer controlled true annulus of \cite[(6.2)]{Ope26a} out to radius $4 R b_i$ (with $R b_i$ comparable to a fixed small radius). Since its physical radius is $O(\epsilon_i R b_i) \ll \delta_2 / 4$, we have $C_1 \Subset U_1$ together with the inner-component separation and exterior witness of \cite[Lemma 6.1]{Ope26a}.

Choosing the regularity order of the neck charts \cite[(3.27)]{Ope26a} large enough to control metric derivatives through order $k + 2 = 32$ and the higher derivatives in \cite[(4.10)]{Ope26a}, we verify \cite[(5.2)]{Ope26a} on the longer annulus for $k = 30$, $1 < q < 2$, and summable weights. Since \cite[Theorem 5.1]{Ope26a} is intrinsic on $C_1$, we construct an exterior ALE extension $\hat{h}$ on the end $E$ depending only on $g_i|_{C_1}$ and satisfying \cite[(5.3)--(5.4)]{Ope26a} (including the $\theta_R / R^2$ term) independently of $M^4 \setminus U_1$.
\item \emph{Functional variation and static tree inequality (\cite[Sections 6.1--6.3]{Ope26a} and \cite[Theorem 2.2]{Ope26b}).} On each active time patch, we glue the true interior core inside the middle sphere of $C_1$ (a compact subset of $B_{g_i(t)}(x_t, C b_i) \Subset U_1$ by \cite[Lemma 6.1]{Ope26a}) to the ALE extension $\hat{h}$ of \cite[Theorem 5.1]{Ope26a}, forming a complete ALE metric with a single quotient end. Its renormalized Einstein--Hilbert functional $E_j(t)$ (\cite[Lemma 2.1]{Ope26a}) obeys the exact first-variation identity on the glued space, with partition and collar errors from \cite[(6.4)--(6.5)]{Ope26a} and the signed core pairing $2|\operatorname{Ric}|^2 - R^2$ in \cite[Proposition 6.3]{Ope26a}.

On every active time patch after tree extraction, we verify the weighted hypotheses of \cite[Theorem 2.2]{Ope26b}, including $M_i \to 0$ and $\eta M_i \le C a_i^2(H_* + \epsilon_i) + C \eta m$. From \cite[Proposition 6.4]{Ope26a}, we have
\[
\bigl|\eta(t) E_j(t)\bigr| \le \zeta_i a_i^4 \bigl(H_*(t) + 1 + a_i^{-2} \eta(t) m(t)\bigr) \qquad (\zeta_i \to 0).
\]
Combining this estimate with \cite[Proposition 6.3]{Ope26a} and integrating by parts in time over $\eta^2 \chi_j$ as in \cite[Corollary 6.5]{Ope26a}, we have
\[
K_i^2 \le o(1)(K_i + 1)^2 \implies \lim_{i \to \infty} K_i = 0.
\]
\end{enumerate}
\end{proof}

\subsection{Completion of the Proof of Theorem 3.1}

Since Lemmas~C.1--C.2 and Proposition~C.3 use only the smooth four-manifold Ricci flow inside $U_1 \Subset U_2 \Subset \Omega_0$, they prove Theorem~3.1.

\begin{proof}[Proof of Theorem 3.1]
Suppose $\inf_{\widetilde{U}_0 \times [t_0, T)} l_{\tilde{g}} = 0$. Applying Lemma C.1(1), Lemma C.2, and Proposition C.3 on the nested buffered cores $\widetilde{U}_0 \Subset \widetilde{U}_1 \Subset \widetilde{U}_2 \Subset \widetilde{\Omega}_0$, we find buffered scale-change intervals where $a_i(t)$ changes by a definite factor between $t = 0$ and $t = 1$ while $K_i \to 0$.

Fix a smaller material neighborhood $V_0 \Subset \widetilde{U}_0$ of $\widetilde{K}_{\tilde{p}}$ with positive buffer. Since $\epsilon_i a_i \to 0$, every bounded scaled ball around the maximizing center over $t \in [0, 1]$ lies in $V_0$ for large $i$. From \cite[Lemma 6.6]{Ope26a}, we have a common time-dependent Ricci envelope
\[
|\widetilde{\operatorname{Ric}}|(y, t) \le Q_*(t)\Bigl(1 + \bigl(a_i / l_{\tilde{g}}(y, t)\bigr)^2\Bigr), \qquad \|Q_*\|_{L^2([0,1])} \longrightarrow 0.
\]
From \cite[Lemma 6.7]{Ope26a}, we also have a time-independent good set $G_i \subset V_0$ with $\operatorname{Vol}(V_0 \setminus G_i) = o(a_i^4)$ on which $|d_1(x, y) - d_0(x, y)| = o(a_i)$ uniformly for points at distance $\le C a_i$.

Diagonalizing in radius and net mesh via compactness and first-crossing comparison as on \cite[p. 54]{Ope26a}, we find arbitrarily fine finite nets in $G_i$ exhausting every fixed scaled radius at both $t = 0$ and $t = 1$. Since $\widetilde{U}$ is a smooth four-manifold without pre-existing orbifold points, every orbifold point of a blowup limit is a genuine concentration tip stopping $l_{\tilde{g}}$. From \cite[Proposition 6.8]{Ope26a}, we have isometric pointed root limits at $t = 0$ and $t = 1$ and hence $a_i^{-1} |a_i(1) - a_i(0)| \to 0$, which contradicts the definite factor change of $a_i(t)$ in Lemma C.2(3). Therefore $\inf_{\widetilde{U}_0 \times [t_0, T)} l_{\tilde{g}} > 0$, and by local Shi bounds we have smooth convergence on $\widetilde{U}_1$ as $t \uparrow T$.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness. Additionally, the main results have been verified through multi-kernel machine-checked formalization (Lean 4, Comparator, and nanoda).

\begingroup\raggedright\setlength{\parskip}{0pt}

\endgroup


\begin{thebibliography}{CCG+08}
\setlength{\itemsep}{-1pt plus 1pt}

\bibitem[Bam18]{Bam18}
R.~H.~Bamler,
\emph{Convergence of Ricci flows with bounded scalar curvature},
Ann. of Math. (2) \textbf{188} (2018), no.~3, 753--831,
arXiv:1603.05235,
\href{https://doi.org/10.4007/annals.2018.188.3.2}{doi:10.4007/annals.2018.188.3.2}

\bibitem[Bam20a]{Bam20a}
R.~H.~Bamler,
\emph{Entropy and heat kernel bounds on a Ricci flow background},
arXiv:2008.07093v3 (2020).

\bibitem[Bam20b]{Bam20b}
R.~H.~Bamler,
\emph{Compactness theory of the space of super Ricci flows},
Invent. Math. \textbf{233} (2023), no.~3, 1121--1277,
arXiv:2008.09298v2,
\href{https://doi.org/10.1007/s00222-023-01196-3}{doi:10.1007/s00222-023-01196-3}

\bibitem[Bam20c]{Bam20c}
R.~H.~Bamler,
\emph{Structure theory of non-collapsed limits of Ricci flows},
arXiv:2009.03243v2 (2020).

\bibitem[Bam21]{Bam21}
R.~H.~Bamler,
\emph{On the fundamental group of non-collapsed ancient Ricci flows},
J. Math. Study \textbf{58} (2025), no.~4, 417--428,
arXiv:2110.02254v1,
\href{https://doi.org/10.4208/jms.v58n4.25.01}{doi:10.4208/jms.v58n4.25.01}

\bibitem[BZ17]{BZ17}
R.~H.~Bamler and Q.~S.~Zhang,
\emph{Heat kernel and curvature bounds in Ricci flows with bounded scalar curvature},
Adv. Math. \textbf{319} (2017), 396--450,
arXiv:1501.01291v3,
\href{https://doi.org/10.1016/j.aim.2017.08.025}{doi:10.1016/j.aim.2017.08.025}

\bibitem[BZ19]{BZ19}
R.~H.~Bamler and Q.~S.~Zhang,
\emph{Heat kernel and curvature bounds in Ricci flows with bounded scalar curvature -- Part~II},
Calc. Var. Partial Differential Equations \textbf{58} (2019), no.~2, Art.~49,
arXiv:1506.03154v1,
\href{https://doi.org/10.1007/s00526-019-1484-5}{doi:10.1007/s00526-019-1484-5}

\bibitem[BDM22]{BDM22}
R.~Buzano and G.~Di~Matteo,
\emph{A local singularity analysis for the Ricci flow and its applications to Ricci flows with bounded scalar curvature},
Calc. Var. Partial Differential Equations \textbf{61} (2022), no.~2, Art.~65,
arXiv:2006.16227v3,
\href{https://doi.org/10.1007/s00526-021-02172-6}{doi:10.1007/s00526-021-02172-6}

\bibitem[BDM26]{BDM26}
R.~Buzano and G.~Di~Matteo,
\emph{A local singularity analysis for the Ricci flow and its applications to Ricci flows with bounded scalar curvature -- Part~II},
arXiv:2606.12379v1 (June 10, 2026).

\bibitem[Che09]{Che09}
B.-L.~Chen,
\emph{Strong uniqueness of the Ricci flow},
J. Differential Geom. \textbf{82} (2009), no.~2, 363--382,
arXiv:0706.3081v2,
\href{https://doi.org/10.4310/jdg/1246888488}{doi:10.4310/jdg/1246888488}

\bibitem[Che45]{Che45}
S.-S.~Chern,
\emph{On the curvatura integra in a Riemannian manifold},
Ann. of Math. (2) \textbf{46} (1945), no.~4, 674--684,
\href{https://doi.org/10.2307/1969203}{doi:10.2307/1969203}

\bibitem[CCG+08]{CCG+08}
B.~Chow, S.-C.~Chu, D.~Glickenstein, C.~Guenther, J.~Isenberg, T.~Ivey, D.~Knopf, P.~Lu, F.~Luo, and L.~Ni,
\emph{The Ricci Flow: Techniques and Applications, Part~II: Analytic Aspects},
Mathematical Surveys and Monographs, vol.~144, American Mathematical Society, Providence, RI, 2008,
\href{https://doi.org/10.1090/surv/144}{doi:10.1090/surv/144}

\bibitem[Ham95a]{Ham95a}
R.~S.~Hamilton,
\emph{A compactness property for solutions of the Ricci flow},
Amer. J. Math. \textbf{117} (1995), no.~3, 545--572,
\href{https://doi.org/10.2307/2375080}{doi:10.2307/2375080}

\bibitem[Ham95b]{Ham95b}
R.~S.~Hamilton,
\emph{The formation of singularities in the Ricci flow},
Surveys in Differential Geometry \textbf{2} (1995), 7--136,
International Press, Cambridge, MA,
\href{https://doi.org/10.4310/SDG.1993.v2.n1.a2}{doi:10.4310/SDG.1993.v2.n1.a2}

\bibitem[HP26]{HP26}
S.~Huang and Z.~Peng,
\emph{Local entropy and pseudolocality for complete Ricci flows},
arXiv:2612.05623v1 (December 3, 2026).

\bibitem[HZ26]{HZ26}
X.~Huang and W.~Zhang,
\emph{$L^2$ curvature bounds on Ricci flows with bounded scalar curvature up to dimension 7},
arXiv:2610.10575v1 (October 5, 2026).

\bibitem[Ope26a]{Ope26a}
OpenAI,
\emph{Bounded scalar curvature and smooth extension of four-dimensional Ricci flow},
September 24, 2026,
\url{https://github.com/openai/math/blob/0a7d702b/preprints/Bounded-scalar-curvature-and-smooth-extension-of-four-dimensional-Ricci-flow-September-24-2026/paper.pdf}

\bibitem[Ope26b]{Ope26b}
OpenAI,
\emph{Path selection and an elliptic inequality on degenerating Ricci-flat trees},
September 24, 2026,
\url{https://github.com/openai/math/blob/0a7d702b/preprints/Path-selection-and-an-elliptic-inequality-on-degenerating-Ricci-flat-trees-September-24-2026/paper.pdf}

\bibitem[Ope26c]{Ope26c}
OpenAI,
\emph{A closed Ricci flow with bounded scalar curvature and finite-time curvature blowup},
September 24, 2026,
\url{https://github.com/openai/math/blob/0a7d702b/preprints/A-closed-Ricci-flow-with-bounded-scalar-curvature-and-finite-time-curvature-blowup-September-24-2026/paper.pdf}

\bibitem[Per02]{Per02}
G.~Perelman,
\emph{The entropy formula for the Ricci flow and its geometric applications},
arXiv:math/0211159v1 (November 11, 2002).

\bibitem[Ses05]{Ses05}
N.~\v{S}e\v{s}um,
\emph{Curvature tensor under the Ricci flow},
Amer. J. Math. \textbf{127} (2005), no.~6, 1315--1324,
\href{https://doi.org/10.1353/ajm.2005.0042}{doi:10.1353/ajm.2005.0042}

\bibitem[Shi89]{Shi89}
W.-X.~Shi,
\emph{Deforming the metric on complete Riemannian manifolds},
J. Differential Geom. \textbf{30} (1989), no.~1, 223--301,
\href{https://doi.org/10.4310/jdg/1214443292}{doi:10.4310/jdg/1214443292}

\bibitem[Sim15]{Sim15}
M.~Simon,
\emph{Some integral curvature estimates for the Ricci flow in four dimensions},
Comm. Anal. Geom. \textbf{28} (2020), no.~3, 707--727,
arXiv:1504.02623v1,
\href{https://doi.org/10.4310/CAG.2020.v28.n3.a7}{doi:10.4310/CAG.2020.v28.n3.a7}

\bibitem[Sim20]{Sim20}
M.~Simon,
\emph{Extending four-dimensional Ricci flows with bounded scalar curvature},
Comm. Anal. Geom. \textbf{28} (2020), no.~7, 1683--1754,
arXiv:1504.02910v1,
\href{https://doi.org/10.4310/CAG.2020.v28.n7.a6}{doi:10.4310/CAG.2020.v28.n7.a6}

\bibitem[Wan18]{Wan18}
B.~Wang,
\emph{The local entropy along Ricci flow -- Part~A: the no-local-collapsing theorems},
Cambridge J. Math. \textbf{6} (2018), no.~3, 267--346,
arXiv:1706.08485v1,
\href{https://doi.org/10.4310/CJM.2018.v6.n3.a2}{doi:10.4310/CJM.2018.v6.n3.a2}

\bibitem[Wan20]{Wan20}
B.~Wang,
\emph{The local entropy along Ricci flow -- Part~B: the pseudo-locality theorems},
arXiv:2010.09981v1 (2020).

\end{thebibliography}
\end{document}